\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{d3895f0c1e888ddc8e951b3c6321c386fb3443b0f69909535a36d0825ca2e68b}
\newcommand{\revB}{162a8d4ceeca982c7e43c351262b30f89d9f5896974a690b69020d735f666463}
\newcommand{\revC}{59d245ca99e7ad59b9e19218bbc4eeb7bf67fb546b40bf972a7c565d04e933d9}

\newcommand{\lettered}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{main.#1}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ind}[1]{\mathbf 1[#1]}

\newcommand{\tendsto}[1]{\xrightarrow{\;#1\;}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\rr}{rr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Perm}{Perm}
\DeclareMathOperator{\aug}{aug}
\DeclareMathOperator{\dg}{dg}

\newcommand{\Mat}[3]{M_{#1,#2}(#3)}
\newcommand{\ab}[1]{#1^{\mathrm{ab}}}
\newcommand{\push}[2]{{#1}_{*}#2}
\newcommand{\regarr}[2]{\mathrm{Reg}_{#1}(#2)}
\newcommand{\regr}[2]{R_{#1}(#2)}
\newcommand{\augr}[1]{a_{#1}}
\newcommand{\Mod}[2]{M_{#1}(#2)}
\newcommand{\Tw}[3]{T^{#1}_{#2}(#3)}
\newcommand{\Dom}[2]{\mathcal M_{#1}(#2)}
\newcommand{\cyc}[3]{#1^{#2,#3}}
\newcommand{\sgs}[2]{\Sigma_{#1}#2}
\newcommand{\dcl}[1]{\mathrm{cl}(#1)}
\newcommand{\ltwo}[1]{\ell^2(#1)}
\newcommand{\conv}[1]{\lambda_{#1}}
\newcommand{\proj}[1]{P_{#1}}
\newcommand{\vnr}[1]{v_{#1}}
\newcommand{\tauk}[1]{\tau_{#1}}
\newcommand{\dH}{d_{\mathrm H}}

\newcommand{\Laur}{\mathcal L}
\newcommand{\Toe}[2]{T_{#1}(#2)}
\newcommand{\Fsec}[1]{F_{#1}}

\newcommand{\Ult}[2]{\mathcal U_{#1}(#2)}
\newcommand{\Tx}[2]{T_{#1}#2}
\newcommand{\Mx}[2]{M_{#1}#2}
\newcommand{\rx}[2]{r_{#1}(#2)}
\newcommand{\orb}[2]{o_{#1}(#2)}
\newcommand{\fixc}[2]{f_{#1}(#2)}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\chr}{char}

\title{Hughes-free ranks, finite actions and greatest Sylvester matrix ranks}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Hughes-free ranks and greatest Sylvester ranks}

\hypersetup{
  pdftitle={Hughes-free ranks, finite actions and greatest Sylvester matrix ranks},
  pdfauthor={Yifeng Li},
  pdfsubject={Let G be a residually finite rationally solvable (RFRS) group and E a division ring. We prove that a crossed product E*G admits a Sylvester matrix rank if and only if it admits a Hughes-free division ring of fractions. In that case the Hughes-free rank dominates every Sylvester matrix rank. In particular, on every group ring E[G] the Hughes-free rank dominates every Sylvester matrix rank. Over subfields of C the von Neumann rank is greatest and does not increase under arbitrary group homomorphisms. We also prove approximation by finite actions. Let G have homomorphisms to finite groups such that, along a proper filter, the abelianizations of the images of every nontrivial finitely generated subgroup grow without bound. Then on a crossed product E*G with a Sylvester matrix rank a Hughes-free division ring exists, and the normalized twists of every Sylvester matrix rank along these homomorphisms converge to the Hughes-free rank. In characteristic p, eventual p-group images yield greatestness. For group rings we obtain, under a stabilizer condition on nonempty finite actions, uniform approximation over division coefficients and matrices of fixed shape and prescribed finite support. Further results concern asymptotically multiplicative matrix models and comparison of von Neumann ranks under augmentation domination. These results are formalised in Lean 4.},
  pdfkeywords={Sylvester matrix rank, Hughes-free division rings, locally indicable groups, crossed products, finite group actions, Lück approximation, universal division rings of fractions, sofic groups, von Neumann rank, RFRS groups, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $G$ be a residually finite rationally solvable (RFRS) group and $E$ a division ring. We prove
that a crossed product $E*G$ admits a Sylvester matrix rank if and only if it admits a Hughes-free
division ring of fractions. In that case the Hughes-free rank dominates every Sylvester matrix rank.
In particular, on every group ring $E[G]$ the Hughes-free rank dominates every Sylvester matrix
rank. Over subfields of $\C$ the von Neumann rank is greatest and does not increase under arbitrary
group homomorphisms.

We also prove approximation by finite actions. Let $G$ have homomorphisms to finite groups such
that, along a proper filter, the abelianizations of the images of every nontrivial finitely
generated subgroup grow without bound. Then on a crossed product $E*G$ with a Sylvester matrix rank a
Hughes-free division ring exists, and the normalized twists of every Sylvester matrix rank along
these homomorphisms converge to the Hughes-free rank. In characteristic $p$, eventual $p$-group images yield
greatestness. For group rings we obtain, under a stabilizer condition on nonempty finite actions,
uniform approximation over division coefficients and matrices of fixed shape and prescribed finite
support.

Further results concern asymptotically multiplicative matrix models and comparison of von Neumann
ranks under augmentation domination. These results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}


Let $R=E*G$ be a crossed product of a division ring $E$ by a group $G$ and $(D,\phi)$ a
Hughes-free pair for $R$ (\cref{def:hughes}).
Is $s(A)\le\rr_D(\phi A)$ for every Sylvester matrix rank $s$ on $R$ (\cref{def:sylvester}) and
every matrix $A$ over $R$, and is $\rr_L(\theta A)\le\rr_D(\phi A)$ for every ring homomorphism
$\theta$ from $R$ to a division ring $L$? For locally indicable $G$, Jaikin-Zapirain conjectures
that the Hughes-free division ring of $R$ exists and is a universal division ring of fractions
\cite[Conjecture~1\,(A), (B), p.~2]{JZ21}, and Jaikin-Zapirain and L\'opez-\'Alvarez ask whether
the von Neumann rank on $\Q[G]$ is universal among all Sylvester matrix rank functions and among the
regular, the $*$-regular and the division-ring ones \cite[Question~1, p.~43]{JLA20}.
\Cref{thm:rfrs} proves both inequalities in every characteristic for RFRS groups $G$, and
\cref{thm:B} proves them in characteristic $p$ under the growth and finite $p$-group hypotheses
below; in both the Hughes-free pair is a hypothesis.

\paragraph{RFRS groups.} A group $G$ is \emph{RFRS} if there are subgroups
$G=K_0\ge K_1\ge K_2\ge\cdots$, each normal and of finite index in $G$, with $\bigcap_iK_i=1$, such
that for every $i\in\N$
\begin{equation*}\label{eq:R}\tag{R}
g\in K_i,\quad a\in\N,\ a>0,\quad g^a\in[K_i,K_i]\quad\Longrightarrow\quad g\in K_{i+1}.
\end{equation*}
These are Agol's residually finite rationally solvable groups \cite[Definition~2.1, p.~2]{Agol08}.

For a finite $G$-set $X$ and a matrix $A$ over $R$, $\Tx XA$ is the twist of \cref{sec:defs}.

\needspace{20\baselineskip}
\begingroup\lettered{A}
\begin{theorem}\label{thm:rfrs}
Let $G$ be an RFRS group.
\begin{enumerate}[label=(\roman*)]
\item Let $R=E*G$ be a crossed product of a division ring $E$ by $G$, with $G$, $E$ and $R$ in arbitrary
universes. Then $R$ has a Sylvester matrix rank if and only if $R$ has a Hughes-free pair $(D,\phi)$
with $D$ in the universe of $R$.
\item Let $R=E*G$ be a crossed product of a division ring $E$ by $G$ and $(D,\phi)$ a Hughes-free pair
for $R$, with $G$, $E$, $R$ and $D$ in arbitrary universes. Then:
\begin{itemize}
\item $s(A)\le\rr_D(\phi A)$ for every Sylvester matrix rank $s$ on $R$, all $m,n\in\N$ and $A\in\Mat mnR$;
\item $\rr_L(\theta A)\le\rr_D(\phi A)$ for every division ring $L$ in any universe, every ring homomorphism $\theta\colon R\to L$, all $m,n\in\N$ and $A\in\Mat mnR$;
\item $s(e)=\rr_D(\phi e)$ for every Sylvester matrix rank $s$ on $R$, every $n\in\N$ and every $e\in\Mat nnR$ with $e^2=e$;
\item $s(\Tx XA)\le\card X\,\rr_D(\phi A)$ for every finite $G$-set $X$ in any universe, every Sylvester matrix rank $s$ on $R$, all $m,n\in\N$ and $A\in\Mat mnR$;
\item for every Hughes-free pair $(D',\phi')$ for $R$ with $D'$ in any universe there is exactly one ring isomorphism $f\colon D\to D'$ with $f\circ\phi=\phi'$.
\end{itemize}
\item Let $G$ lie in a universe $u$ and let $E$ be a division ring in a universe $v$. Then $E[G]$ has a
Hughes-free pair $(D,\phi)$ with $D$ in the universe $\max(u,v)$. For every Hughes-free pair
$(D,\phi)$ for $E[G]$ with $D$ in any universe:
\begin{itemize}
\item $s(A)\le\rr_D(\phi A)$ for every Sylvester matrix rank $s$ on $E[G]$, all $m,n\in\N$ and $A\in\Mat mn{E[G]}$;
\item $\rr_L(\theta A)\le\rr_D(\phi A)$ for every division ring $L$ in any universe, every ring homomorphism $\theta\colon E[G]\to L$, all $m,n\in\N$ and $A\in\Mat mn{E[G]}$;
\item $s(e)=\rr_D(\phi e)$ for every Sylvester matrix rank $s$ on $E[G]$, every $n\in\N$ and every $e\in\Mat nn{E[G]}$ with $e^2=e$;
\item $t(\push fA)\le\rr_D(\phi A)$ for every group $Q$ in any universe, every homomorphism $f\colon G\to Q$, every Sylvester matrix rank $t$ on $E[Q]$, all $m,n\in\N$ and $A\in\Mat mn{E[G]}$.
\end{itemize}
\end{enumerate}
\end{theorem}
\endgroup

Assertions (i) and (ii) hold for every group $G$ all of whose finitely generated subgroups are RFRS.
Since $A\mapsto\rr_D(\phi A)$ is a Sylvester matrix rank, (ii) and (iii) make it the greatest one
on $R$, respectively $E[G]$, and $D$ a universal division ring of fractions in the sense of the
rank criterion.
Jaikin-Zapirain proves that for residually (locally indicable and amenable) groups $G$ and every
division ring $E$ the Hughes-free division ring of $E[G]$ exists and is a universal division ring of
fractions \cite[Corollary~1.3, p.~3]{JZ21}, and applies this to RFRS groups \cite[p.~3]{JZ21}. Jaikin-Zapirain and
L\'opez-\'Alvarez prove, for locally indicable $G$, that the Hughes-free rank on $E*G$ is maximal
among the ranks of homomorphisms to division rings \cite[Theorem~8.1,
p.~43]{JLA20}, and, for an automorphism $\tau$ of a ring $S$, that the natural extension of a
$\tau$-compatible integer-valued Sylvester matrix rank on $S$ is universal among the Sylvester matrix
ranks on $S[t^{\pm1};\tau]$ extending it \cite[Lemma~8.3, p.~43]{JLA20}. For RFRS groups,
\cref{thm:rfrs} proves the universality assertion of \cite[Conjecture~1\,(B)]{JZ21} whenever the
Hughes-free division ring exists and characterizes existence by the existence of a Sylvester
matrix rank.

For a subfield $k\subseteq\C$ and a matrix $A$ over $k[G]$, $\tauk{k,G}(A)$ is the von Neumann rank
of $A$ read over $\C$ (\cref{def:vn}).

\begingroup\lettered{A.1}
\begin{corollary}\label{cor:rfrs-vn}
Let $G$ be an RFRS group and $k\subseteq\C$ a subfield. Then $s(A)\le\tauk{k,G}(A)$ for every
Sylvester matrix rank $s$ on $k[G]$, all $m,n\in\N$ and $A\in\Mat mn{k[G]}$, and
$\tauk{k,Q}(\push fA)\le\tauk{k,G}(A)$ for every group $Q$ in any universe, every homomorphism
$f\colon G\to Q$, all $m,n\in\N$ and $A\in\Mat mn{k[G]}$.
\end{corollary}
\endgroup

For $k=\Q$, \cref{cor:rfrs-vn} gives the comparisons asked in \cite[Question~1]{JLA20} for RFRS $G$.

\paragraph{Finite actions.} A finite quotient family $(Q_i,\pi_i)_{i\in I}$ of $G$ is \emph{growing}
along a filter $l$ on $I$ if $\card{\ab{\pi_i(H)}}\to\infty$ along $l$ for every nontrivial finitely
generated $H\le G$, condition \eqref{eq:G} of \cref{def:groups}. $\Tx\pi A$ is the twist by the left action on
$Q$ through $\pi\colon G\to Q$. On $E[G]$, $\rx XA=\rr_E(\Mx XA)/\card X$ for the
permutation array $\Mx XA$ (\cref{sec:defs}). A homomorphism
$\pi\colon G\to Q$ to a finite group also gives the normalized row rank $\regr Q{\push\pi A}$ of the
regular array of $\push\pi A$ for a matrix $A$ over $E[G]$ (\cref{def:rowrank}). For a field $K$ and
a descending chain of normal subgroups of finite index with trivial intersection, Jaikin-Zapirain
asks whether these ranks converge and conjectures convergence, independence and, for bounded orders of finite subgroups, limits
in $\operatorname{lcm}(G)^{-1}\Z$ \cite[Question~1.1 and Conjecture~1.2, p.~2]{JZ19}.
Jaikin-Zapirain and Souza add, for locally indicable groups, a universal embedding of $K[G]$ into a
division ring whose rank is the limit \cite[Conjecture~2, p.~496]{JS26}.

\begingroup\lettered{B}
\begin{theorem}\label{thm:A}
Let $G$ be a group.
\begin{enumerate}[label=(\roman*)]
\item Let $l$ be a proper filter on a set $I$, $(Q_i,\pi_i)_{i\in I}$ a finite quotient family of
$G$ growing along $l$, and $R=E*G$ a crossed product of a division ring $E$ by $G$, with $G$, $I$,
all $Q_i$, $E$ and $R$ in one universe $\mathcal U$. Then $G$ is locally indicable; for any two Hughes-free pairs
$(D_1,\phi_1)$, $(D_2,\phi_2)$ for $R$ with $D_1,D_2$ in $\mathcal U$ there is exactly one ring
isomorphism $f\colon D_1\to D_2$ with $f\circ\phi_1=\phi_2$; if $R$ has a Sylvester matrix rank,
then $R$ has a Hughes-free pair $(D,\phi)$ with $D$ in $\mathcal U$; and for every Sylvester matrix
rank $s$ on $R$, every Hughes-free pair $(D,\phi)$ for $R$ with $D$ in $\mathcal U$, all
$m,n\in\N$ and all $A\in\Mat mnR$,
\[
\frac{s(\Tx{\pi_i}A)}{\card{Q_i}}\tendsto l\rr_D(\phi A).
\]
\item Let $l$ be a proper filter on a set $I$ and $(Q_i,\pi_i)_{i\in I}$ a finite quotient family
of $G$ growing along $l$. For the group ring $E[G]$ the convergence in (i) holds for every division ring $E$, every
Hughes-free pair $(D,\phi)$ for $E[G]$ and every Sylvester matrix rank $s$ on $E[G]$, with $G$, $I$
and all $Q_i$ in one universe and $E$, $D$ in arbitrary universes.
\item Let $G$ be locally indicable, $R=E*G$ a crossed product of a division ring $E$ by $G$ with a
Hughes-free pair $(D,\phi)$, and $X$ a finite $G$-set, with $G$, $E$, $R$, $D$ and $X$ in one
universe. Then $\rr_D(\phi(\Tx XA))=\card X\,\rr_D(\phi A)$ for all $m,n\in\N$ and
$A\in\Mat mnR$.
\end{enumerate}
\end{theorem}
\endgroup

\begingroup\lettered{B.1}
\begin{corollary}\label{cor:regular}
Let $G$ be a group, $l$ a proper filter on a set $I$ and $(Q_i,\pi_i)_{i\in I}$ a finite quotient
family of $G$ growing along $l$, with $G$, $I$ and all $Q_i$ in one universe $\mathcal U$.
\begin{enumerate}[label=(\roman*)]
\item For every division ring $E$ and every Hughes-free pair $(D,\phi)$ for $E[G]$, with $E$ and $D$
in arbitrary universes, $\regr{Q_i}{\push{\pi_i}A}\tendsto l\rr_D(\phi A)$ for all $m,n\in\N$ and
$A\in\Mat mn{E[G]}$.
\item $G$ is locally indicable, and for every division ring $E$ in $\mathcal U$ the ring $E[G]$ has
a Hughes-free pair $(D,\phi)$ with $D$ in $\mathcal U$, and for any two Hughes-free pairs
$(D_1,\phi_1)$, $(D_2,\phi_2)$ for $E[G]$ with $D_1,D_2$ in $\mathcal U$ there is exactly one ring
isomorphism $f\colon D_1\to D_2$ with $f\circ\phi_1=\phi_2$.
\end{enumerate}
\end{corollary}
\endgroup

\paragraph{Comparison.} Any two finite quotient families of $G$ growing along proper filters, with
index sets and targets in the universe of $G$, give the same limit, a natural number, for every
matrix over $E[G]$ and every division ring $E$ in the universe of $G$. In particular, if
$(N_j)_{j\in\N}$ and $(N'_j)_{j\in\N}$ are sequences of normal subgroups of finite index with
$\card{\ab{(HN_j/N_j)}}\to\infty$ and $\card{\ab{(HN'_j/N'_j)}}\to\infty$ for every nontrivial
finitely generated $H\le G$, and $q_N\colon G\to G/N$ are the quotient maps, then $G$ is
torsion-free, $\bigcap_jN_j=\bigcap_jN'_j=1$, and for every $A\in\Mat mn{E[G]}$ there is $r\in\N$
with $\regr{G/N_j}{\push{q_{N_j}}A}\to r$ and $\regr{G/N'_j}{\push{q_{N'_j}}A}\to r$.
For descending residual chains satisfying \eqref{eq:G} this proves the restricted versions of the convergence, independence and value assertions of \cite[Question~1.1 and
Conjecture~1.2]{JZ19} and the first two assertions of \cite[Conjecture~2]{JS26}.
For locally indicable $G$,
existence of Hughes-free division rings for $K[G]$, $K\subseteq\C$, is \cite[Corollary~6.3,
p.~31]{JLA20}, and uniqueness for crossed products is \cite[Theorem~7.1, p.~21]{DHS04}, where it is
credited to Hughes \cite{Hug70}; for a free group $G$ acting on a division ring $E$, Rutkovskii proves
in Lean that the skew group ring $E*G$ has a Hughes-free division ring of fractions \cite{Rut26}.

\begingroup\lettered{C}
\begin{theorem}\label{thm:B}
Let $p$ be a prime, $l$ a proper filter on a set $I$ and $(Q_i,\pi_i)_{i\in I}$ a finite quotient
family of a group $G$ growing along $l$.
\begin{enumerate}[label=(\roman*)]
\item Let $R=E*G$ be a crossed product of a division ring $E$ with $\chr E=p$ by $G$, with $G$, $I$,
all $Q_i$, $E$ and $R$ in one universe $\mathcal U$, such that $\pi_i(G)$ is a $p$-group for
$l$-almost every $i$, and let $(D,\phi)$ be a Hughes-free pair for $R$ with $D$ in $\mathcal U$.
Then for all $m,n\in\N$ and $A\in\Mat mnR$, $s(A)\le\rr_D(\phi A)$ for every Sylvester matrix rank
$s$ on $R$, and $\rr_L(\theta A)\le\rr_D(\phi A)$ for every ring homomorphism $\theta\colon R\to L$
to a division ring $L$ in any universe.
\item Let $E$ be a division ring with $\chr E=p$, such that $\pi_i(G)$ is a $p$-group for
$l$-almost every $i$, and let $(D,\phi)$ be a Hughes-free pair for $E[G]$, with $G$, $I$ and all $Q_i$ in one
universe and $E$, $D$ in arbitrary universes. Then for all $m,n\in\N$ and $A\in\Mat mn{E[G]}$,
$s(A)\le\rr_D(\phi A)$ for every Sylvester matrix rank $s$ on $E[G]$, and
$\rr_L(\theta A)\le\rr_D(\phi A)$ for every ring homomorphism $\theta\colon E[G]\to L$ to a division
ring $L$ in any universe; $s(e)=\rr_D(\phi e)$ for every Sylvester matrix rank $s$ on $E[G]$, every
$n\in\N$ and every $e\in\Mat nn{E[G]}$ with $e^2=e$; and $\regr{G/N}{\push{q_N}A}\le\rr_D(\phi A)$
for every normal subgroup $N$ of finite index in $G$ with quotient map $q_N\colon G\to G/N$, all
$m,n\in\N$ and $A\in\Mat mn{E[G]}$.
\end{enumerate}
\end{theorem}
\endgroup

As after \cref{thm:rfrs}, $A\mapsto\rr_D(\phi A)$ is then the greatest Sylvester matrix rank and
$D$ a universal division ring of fractions.
\Cref{thm:B}(i) establishes the case of \cite[Conjecture~1\,(B), p.~2]{JZ21} for the crossed
products of its hypotheses, when a Hughes-free pair exists, and strengthens the comparison from
division-ring ranks to all Sylvester matrix ranks.

Let $G$ be a group, $l$ a filter on a set $I$ and $(X_i)_{i\in I}$ finite $G$-sets. The $X_i$
satisfy the \emph{abelian quotient condition} \eqref{eq:star} along $l$ if for every nontrivial finitely generated
subgroup $H\le G$ and every $a\in\N$, for $l$-almost every $i$, there are a subgroup $K\le H$ with
$[H,H]\le K$ and $a\le[H:K]$ (where $[H:K]=0$ if the index is infinite) and an $H$-invariant subset $Y\subseteq X_i$
such that
\begin{equation*}\label{eq:star}\tag{$*$}
\Stab_H(y)\le K\ \text{ for all }y\in Y\qquad\text{and}\qquad a\,(\card{X_i}-\card Y)\le\card{X_i}.
\end{equation*}
Equivariant maps to abelian quotients give \eqref{eq:star}: with $G$, $I$ and all $X_i$ in one
universe, it holds if for every nontrivial finitely generated $H\le G$ and $a\in\N$, for $l$-almost
every $i$, there are a surjective homomorphism $\beta$ from $H$ onto an abelian group $B$ in that
universe with $a\le\card B$ (where $\card B=0$ for infinite $B$) and a map $\theta\colon X_i\to B$
with $\theta(hx)=\beta(h)\theta(x)$ for all $h\in H$ and $x\in X_i$.

\needspace{16\baselineskip}
\begingroup\lettered{D}
\begin{theorem}\label{thm:C}
Let $G$ be a group, $l$ a filter on a set $I$ and $(X_i)_{i\in I}$ finite $G$-sets, with $G$, $I$
and all $X_i$ in one universe $\mathcal U$.
\begin{enumerate}[label=(\roman*)]
\item Let $E$ be a division ring in $\mathcal U$. If \eqref{eq:star} holds, $l$ is proper and every
$X_i$ is nonempty, then $G$ is locally indicable, $E[G]$ has a unique Hughes-free division ring in
$\mathcal U$ (existence in $\mathcal U$ and uniqueness of the isomorphism among pairs in
$\mathcal U$) and $\rx{X_i}A\tendsto l\rr_D(\phi A)$ for every Hughes-free pair $(D,\phi)$ for
$E[G]$ with $D$ in any universe, all $m,n\in\N$ and all $A\in\Mat mn{E[G]}$.
\item If \eqref{eq:star} holds and every $X_i$ is nonempty, then for every universe $\mathcal V$,
every finite $T\subseteq G$, all $m,n\in\N$ and every $\varepsilon>0$, for $l$-almost every $i$:
$\abs{\rx{X_i}A-\rr_D(\phi A)}\le\varepsilon$ for every division ring $E$ in $\mathcal U$, every
Hughes-free pair $(D,\phi)$ for $E[G]$ with $D$ in $\mathcal V$ and every $A\in\Mat mn{E[G]}$ whose
entries are supported in $T$.
\item If $G$ is locally indicable, every finitely generated subgroup of $G$ is separable and, for
every normal subgroup $N$ of finite index in $G$,
$\card{\{x\in X_i:\Stab_G(x)\le N\}}/\card{X_i}\tendsto l1$, where the quotient is $0$ when
$X_i=\emptyset$, then \eqref{eq:star} holds.
\item If $G$ is locally indicable, every finitely generated subgroup of $G$ is separable, and
$V_i\le G$ ($i\in I$) are subgroups of finite index such that for every normal subgroup $N$ of
finite index in $G$, $V_i\le N$ for $l$-almost every $i$, then the $G$-sets $G/V_i$ satisfy
\eqref{eq:star}.
\end{enumerate}
\end{theorem}
\endgroup

Part (ii) holds trivially for the improper filter.

\paragraph{Matrix models.} For a field $k$, a matrix model $(I,\omega,d,\sigma)$ of $G$ over $k$
has maps $\sigma_i\colon G\to\Mat{d_i}{d_i}k$ that are asymptotically multiplicative along the
ultrafilter $\omega$, condition \eqref{eq:M}, model arrays $\Mod iA=\sum_gA_g\otimes\sigma_i(g)$ and
twisted arrays $\Tw\phi iA$ over $D$ (\cref{def:models}).

\needspace{14\baselineskip}
\begingroup\lettered{E}
\begin{theorem}\label{thm:D}\label{prop:model-map}
Let $k$ be a field and $G$ a group.
\begin{enumerate}[label=(\roman*)]
\item For every matrix model $(I,\omega,d,\sigma)$ of $G$ over $k$ there is a Sylvester matrix rank
$r$ on $k[G]$ such that $\rk_k\Mod iA/d_i\tendsto\omega r(A)$ for all $m,n\in\N$ and
$A\in\Mat mn{k[G]}$.
\item If $G$ is locally indicable and $\phi\colon k[G]\to D$ is a Hughes-free ring homomorphism to
a division ring, then for every matrix model $(I,\omega,d,\sigma)$ of $G$ over $k$ and all
$m,n\in\N$ and $A\in\Mat mn{k[G]}$, $\rr_D\Tw\phi iA/d_i\tendsto\omega\rr_D(\phi A)$.
\item Under the hypotheses of (ii), $\augr k(A)\le\rr_D(\phi A)$ for all $m,n\in\N$ and
$A\in\Mat mn{k[G]}$ if and only if $\Dom kf$ (\cref{def:dominates}) holds for $f(A)=\rr_D(\phi A)$,
where $\augr k(A)=\rk_k(\aug A)$ is the rank of the augmentation of $A$.
\end{enumerate}
\end{theorem}
\endgroup

The limit in (ii) holds along every filter
$l$ on $I$ for maps $\sigma_i$ satisfying \eqref{eq:M} with $l$ in place of $\omega$; if moreover
$\augr k(B)\le\rr_D(\phi B)$ for every matrix $B$ over $k[G]$, then for every $\varepsilon>0$,
eventually along $l$, $\rk_k\Mod iA/d_i<\rr_D(\phi A)+\varepsilon$. For RFRS $G$ the last hypothesis
always holds (\cref{sec:rfrs}).

\needspace{12\baselineskip}
\begingroup\lettered{F}
\begin{theorem}\label{thm:E}
Let $G$ be a group and $k\subseteq\C$ a subfield with $\augr k(A)\le\tauk k(A)$ for all $m,n\in\N$
and $A\in\Mat mn{k[G]}$. Then $G$ is locally indicable, $\augr\C(B)\le\vnr G(B)$
for all $m,n$ and $B\in\Mat mn{\C[G]}$, $\Dom k{\tauk k}$ and $\Dom\C{\vnr G}$ hold, and for every
normal subgroup $N\le G$ such that $G/N$ satisfies \eqref{eq:S} or \eqref{eq:U} of \cref{def:tests}, with $q\colon G\to
G/N$ the quotient map, $\tauk{k,G/N}(\push qA)\le\tauk{k,G}(A)$ for all $m,n$ and
$A\in\Mat mn{k[G]}$.
\end{theorem}
\endgroup

Jaikin-Zapirain conjectures the last inequality of \cref{thm:E}, under its hypothesis, for every
quotient \cite[Conjecture~3, p.~18]{JZ21} and proves it for residually amenable quotients
\cite[Corollary~4.3, p.~18]{JZ21}. For RFRS $G$ the hypothesis of \cref{thm:E} holds, and
\cref{cor:rfrs-vn} gives the inequality for every homomorphism $f\colon G\to Q$. Jaikin-Zapirain observes, citing Strebel \cite[Proposition~1.9]{Str74},
that domination of the augmentation rank by the von Neumann rank implies local indicability
\cite[p.~3]{JZ21}. The class \eqref{eq:U} contains
the sofic groups.

\paragraph{The proofs.} \Cref{thm:rfrs,thm:A} rest on the recognition theorem (\cref{prop:hughes})
and the comparison of ranks sharing one character per subgroup (\cref{thm:common}). For
\cref{thm:rfrs}, binomial matrices bound the twists of a maximal rank along the chain
(\cref{sec:rfrs}). For \cref{thm:A}, masked windows make every limit rank locally cyclically
invariant (\cref{prop:uniform}); a covering estimate (\cref{prop:window-cover}) gives \cref{thm:C}
(\cref{sec:actions}). A unitriangular flag (\cref{prop:p-group}) and \cref{thm:A} give
\cref{thm:B} (\cref{sec:greatest}). \Cref{thm:D} is proved in \cref{sec:models}, and \cref{thm:E}
adds approximate multiplicativity (\cref{prop:unitary-lower}) to \cite[Lemma~2.6 and
\S10]{li2026maximal} (\cref{sec:analytic,sec:ascent}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib.
\Cref{thm:A,thm:C} are the results \texttt{R0558} and \texttt{R0560} of batch
\href{https://github.com/clareLab/math/tree/\revB/batches/B0205}{\texttt{B0205}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, and \cref{thm:B} is \texttt{R0559} with its
group-ring hypothesis extended from the targets to the images by \texttt{thm\_B\_groupRing\_range}.
\Cref{thm:rfrs,cor:rfrs-vn} are \texttt{R0598} and \texttt{R0599} of batch
\href{https://github.com/clareLab/math/tree/\revC/batches/B0220}{\texttt{B0220}} (commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}}) of
\cite{clarelab2027math}. \texttt{R0529} of batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0194}{\texttt{B0194}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) gives
\cref{cor:regular} in the common-universe setting, and \cref{thm:A} supplies its further universe
generality. \Cref{thm:D,thm:E} comprise \texttt{R0530} of \texttt{B0194} together with complex model
domination, obtained in \texttt{thm\_E}. The Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0073/lean}{\texttt{papers/P0073/lean}},
\href{https://github.com/yifen9/math/tree/main/papers/P0073/lean-actions}{\texttt{papers/P0073/lean-actions}}
and
\href{https://github.com/yifen9/math/tree/main/papers/P0073/lean-rfrs}{\texttt{papers/P0073/lean-rfrs}}
of \cite{li2026math} prove, from \texttt{B0194}, \texttt{B0205} and \texttt{B0220} respectively, the
statements whose rows in \cref{app:lean} name their files.

\section{Sylvester ranks, crossed products and cyclic tests}\label{sec:defs}


Rings and their homomorphisms are unital, $\N=\{0,1,2,\dots\}$, and $\Mat mnR$ consists of the
matrices over $R$ with rows $0,\dots,m-1$ and columns $0,\dots,n-1$. In the group
ring $R[G]$, $R$ commutes with $G$ and $x=\sum_gx(g)g$; we write $A=\sum_gA_gg$ for matrices over $R[G]$ and $\push\pi A=\sum_gA_g\pi(g)$ for a group
homomorphism $\pi$. Sylvester ranks on finite index sets are evaluated after bijections from initial segments.

\begin{definition}\label{def:rowrank}
For a division ring $D$ and finite sets $\iota,\kappa$, the \emph{row rank} $\rr_D(M)$ of
$M\in D^{\iota\times\kappa}$ is the dimension of the left $D$-span of its rows. For a finite group
$Q$, a division ring $E$ and $B\in\Mat mn{E[Q]}$, the \emph{regular array} $\regarr QB$ has rows
$\{0,\dots,m-1\}\times Q$, columns $\{0,\dots,n-1\}\times Q$ and entries
$\regarr QB_{(i,x),(j,y)}=B_{ij}(xy^{-1})$, and $\regr QB=\rr_E(\regarr QB)/\card Q$.
\end{definition}

\begin{definition}\label{def:groups}
A group $G$ is \emph{locally indicable} if every nontrivial finitely generated subgroup maps onto
$\Z$. A subgroup $K\le G$ is \emph{separable} if it is the intersection of the subgroups of finite
index containing it. A \emph{finite quotient family} $(Q_i,\pi_i)_{i\in I}$ consists of finite groups
$Q_i$ and homomorphisms $\pi_i\colon G\to Q_i$, with $G$, $I$ and all $Q_i$ in one universe; it is
\emph{growing} along a filter $l$ on $I$ if
\begin{equation*}\label{eq:G}\tag{G}
\card{\ab{\pi_i(H)}}\tendsto l\infty\quad\text{for every nontrivial finitely generated }H\le G.
\end{equation*}
\end{definition}

\begin{definition}\label{def:sylvester}
A \emph{Sylvester matrix rank} $r$ on a ring $R$ assigns to every $A\in\Mat mnR$ a real
$r(A)\ge0$ such that $r(0)=0$, $r(I_1)=1$, $r(AB)\le r(A)$, $r(AB)\le r(B)$,
$r(A\oplus B)=r(A)+r(B)$ and $r\left(\begin{smallmatrix}A&C\\0&B\end{smallmatrix}\right)\ge
r(A)+r(B)$ for all $A\in\Mat mnR$, $B\in\Mat stR$, $C\in\Mat mtR$ and all products defined. It is
\emph{faithful} if square matrices $A\in\Mat nnR$ with $r(A)=0$ vanish and those with $r(A)=n$ are
invertible.
\end{definition}

\begin{definition}\label{def:closure}
The \emph{division closure} $\dcl T$ of a subring $T$ of a ring $U$ is the intersection of all
subrings $S\supseteq T$ of $U$ such that $y\in S$ whenever $x\in S$ and $xy=yx=1$.
\end{definition}

For a crossed product $R=E*G$ of a division ring $E$ by $G$ we are given a ring map $\iota\colon E\to
R$ and units $u_g$ with $u_1=1$ such that each $x\in R$ has a unique finite expansion
$\sum_g\iota(x(g))u_g$ and $\alpha_g(a)=u_g\iota(a)u_g^{-1}$ and $\tau(g,h)=u_gu_hu_{gh}^{-1}$ lie in
$\iota(E)$. Then $x\mapsto x(h)$ is additive, $(au_g)(h)=a\,\ind{h=g}$ and $\iota$ is injective, so
we suppress it; $R$ has characteristic $p$ if $E$ has, $\supp x=\{g:x(g)\ne0\}$, and
\[
(au_g)(bu_h)=a\,\alpha_g(b)\,\tau(g,h)\,u_{gh},\qquad u_g^{-1}=\tau(g^{-1},g)^{-1}u_{g^{-1}},
\]
with $\tau(g,h)\ne0$ and $\alpha_g(b)\ne0$ for $b\ne0$. Hence the
\emph{homogeneous units} $au_g$, $a\ne0$, form a subgroup of the units on which the
\emph{degree} $au_g\mapsto g$ is a homomorphism, and $u_t^j=au_{t^j}$ with $a\ne0$ for $t\in G$,
$j\in\Z$. For $H\le G$, $R_H=\{x\in R:\supp x\subseteq H\}$ is a crossed product of $E$ by $H$ with
the units $u_h$, $h\in H$. For a ring
homomorphism $\phi\colon R\to U$ we put $V_H=\dcl{\phi(R_H)}$. On $E[G]$ we write $u_g=g$.

\begin{definition}\label{def:hughes}
Let $E,D$ be division rings and $\phi\colon E[G]\to D$ a ring homomorphism. For $K\subseteq G$ let
$D_K$ be the division subring generated by all $\phi(x)$ with $\supp x\subseteq K$. Then $\phi$, and
the pair $(D,\phi)$, are \emph{Hughes-free} if
$\phi$ is injective, $D_G=D$, and for every finitely generated $H\le G$, every surjective
homomorphism $\chi\colon H\to\Z$, every $t\in H$ with $\chi(t)=1$, every finite $J\subset\Z$ and
every $c\colon\Z\to D$ with $c_j\in D_{\ker\chi}$ for $j\in J$,
\[
\sum_{j\in J}c_j\,\phi(t^j)=0\quad\Longrightarrow\quad c_j=0\ \text{ for all }j\in J .
\]
For a crossed product $R=E*G$, a ring homomorphism $\phi\colon R\to D$ and the pair $(D,\phi)$ are
\emph{Hughes-free} if these conditions hold with $R$ in place of $E[G]$ and $\phi(u_t)^j$ in place of
$\phi(t^j)$. The group ring $E[G]$ has a \emph{unique Hughes-free division ring} if a Hughes-free
pair exists and for any two Hughes-free pairs $(D_1,\phi_1),(D_2,\phi_2)$ there is exactly one ring
isomorphism $f\colon D_1\to D_2$ with $f\circ\phi_1=\phi_2$.
\end{definition}

For a finite set $X$ and a map $f\colon G\to\Perm(X)$ let
$T^f\colon R\to M_X(R)$ send $z$ to the matrix with entries $T^f(z)_{x,y}=\sum_{f(g)y=x}z(g)\,u_g$, and
for a matrix $A$ over $R$ let $T^fA$ be the flattening of the entrywise image, with rows $(i,x)$ and
columns $(j,y)$. For a finite left $G$-set $X$ with action $\rho$ put $\Tx XA=T^\rho A$; for the left
action on $Q$ through $\pi\colon G\to Q$ we write $T_\pi$ for $T_Q$, and $(f\times
f')(g)=f(g)\times f'(g)$. On $E[G]$ let $\Mx XA=\sum_gA_g\otimes P_g$ with $P_g(x,y)=\ind{gy=x}$, put
$\rx XA=\rr_E(\Mx XA)/\card X$ for $X\ne\varnothing$ and $\rx\varnothing A=0$. For $H\le G$, a
homomorphism $\chi\colon H\to\Z$ and $N\ge1$ let $c_{\chi,N}(g)$ be the translation $c\mapsto
c+\chi(g)$ of $\Z/N$ if $g\in H$ and the identity if $g\notin H$, and $T_{\chi,N}=T^{c_{\chi,N}}$.

For a finite nonempty set $C$ and a Sylvester matrix rank $p$ on a ring $U$, a matrix $X$ over
$M_C(U)$ flattens to $\flat X$ over $U$ with entries $\flat X_{(i,c),(j,c')}=X_{ij}(c,c')$, and the
\emph{amplified rank} $p^C(X)=p(\flat X)/\card C$ is a Sylvester matrix rank, faithful when $p$ is.

For a ring homomorphism $\psi\colon R\to E^{X\times X}$, $E$ a division ring and $X$ finite and
nonempty, $A\mapsto\rr_E(\psi(A))/\card X$, with $\psi(A)$ flattened, is a Sylvester matrix rank; for $ag\mapsto aP_g$ and the regular representation
$z\mapsto(z(xy^{-1}))_{x,y\in Q}$ of $E[Q]$ this makes $r_X$, $X\ne\varnothing$, and
$A\mapsto\regr Q{\push\pi A}$ Sylvester matrix ranks on $E[G]$.

\begin{lemma}\label{lem:crossed-twist}
Let $R=E*G$ be a crossed product, $X,Y$ finite sets and $f\colon G\to\Perm(X)$,
$f'\colon G\to\Perm(Y)$ maps.
\begin{enumerate}[label=(\roman*)]
\item $T^f$ is additive. If $H\le G$ and $f(gh)=f(g)f(h)$ for all $g,h\in H$, then
$T^f(zz')=T^f(z)T^f(z')$ for all $z,z'\in R_H$, and $T^f(1)=1$ if $f(1)=1$. For a homomorphism
$\rho\colon G\to\Perm(X)$, $T^\rho\colon R\to M_X(R)$ is a ring homomorphism.
\item If $X\ne\varnothing$, $\rho\colon G\to\Perm(X)$ is a homomorphism and $s$ is a Sylvester matrix
rank on $R$, then $A\mapsto s(T^\rho A)/\card X$ is a Sylvester matrix rank on $R$.
\item For every matrix $A$ over $R$, $T^{f'}(T^fA)$ is $T^{f\times f'}A$ after the reindexing
$((i,x),y)\mapsto(i,(x,y))$ of rows and columns.
\item For $H\le G$, the restriction $f_H$ of $f$ to $H$ and every matrix $A$ over $R_H$, the matrix
$T^{f_H}A$ formed in the crossed product $R_H$ equals $T^fA$.
\end{enumerate}
\end{lemma}

\begin{proof}
On homogeneous elements the product formula gives
\[
T^f(au_g)=\bigl(\ind{f(g)y=x}\,au_g\bigr)_{x,y},\qquad
T^f(au_g)\,T^f(bu_h)=\bigl(\ind{f(g)f(h)y=x}\,a\,\alpha_g(b)\,\tau(g,h)\,u_{gh}\bigr)_{x,y}.
\]
If $f(gh)=f(g)f(h)$, the right side is $T^f((au_g)(bu_h))$, and $T^f(u_1)=1$ if $f(1)=1$; this is
(i). (ii) pulls $s^X$ back along $T^\rho$, and (iii), (iv) follow by comparing entries.
\end{proof}

\begin{definition}\label{def:cyclic}
Let $E$ be a division ring, $H\le G$ and $\chi\colon H\to\Z$ a homomorphism. For finite $T\subseteq
H$ and $A\colon H\to\Mat mnE$ put $\sgs TA=\sum_{g\in T}A_gg\in\Mat mn{E[G]}$. For a finite group
$C$ in the smallest universe, a homomorphism $b\colon\Z\to C$ and bijections
$e\colon\{0,\dots,m'-1\}\to\{0,\dots,m-1\}\times C$ and $f\colon\{0,\dots,n'-1\}\to\{0,\dots,n-1\}\times
C$, the \emph{cyclic expansion} $\cyc A\chi b\in\Mat{m'}{n'}{E[G]}$ has entries
\[
(\cyc A\chi b)_{p,q}=\sum_{g\in T,\ b(\chi g)c'=c}A_g(i,j)\,g\qquad
(e(p)=(i,c),\ f(q)=(j,c')).
\]
A Sylvester matrix rank $r$ on $E[G]$ is \emph{cyclically invariant along} $\chi$ if for all such
data
\begin{equation*}\label{eq:I}
r(\cyc A\chi b)=\card C\,r(\sgs TA).\tag{I}
\end{equation*}
A Sylvester matrix rank $r$ on a crossed product $R=E*G$ is \emph{cyclically invariant in the sense
of $(I_*)$ along} $\chi$ if
\begin{equation*}
r(T_{\chi,N}A)=N\,r(A)\quad\text{for all }N\ge1,\ m,n\in\N\text{ and }A\in\Mat mn{R_H}.
\tag{$I_*$}
\end{equation*}
In either sense $r$ is \emph{locally cyclically invariant} if every nontrivial finitely generated
$H\le G$ has a surjective $\chi\colon H\to\Z$ along which it is cyclically invariant.
\end{definition}

A statement said to hold \emph{in either setting} concerns a crossed product $R=E*G$ with the tests
$(I_*)$ and the group ring $R=E[G]$ with the tests \eqref{eq:I}; its proof is written for the first, and on $E[G]$ the Laurent sections
use only the tests \eqref{eq:I} for the reductions $\Z\to\Z/N$.

\section{Recognition by cyclic tests}\label{sec:descent}\label{sec:hughes}


The group-ring recognition argument, including the realization by positive primitive relations, the
integral-average criterion and descent on the coefficients of rational expressions, was developed in
\cite[Lemmas~3.2--3.3 and Proposition~3.4(a)]{li2026maximal}. We give its crossed-product
version. Jaikin-Zapirain and L\'opez-\'Alvarez prove that an epic
division $E*G$-ring is Hughes-free if and only if, for every
nontrivial finitely generated $H\le G$ and every decomposition $H=N\rtimes C$ with $C$ infinite cyclic
the rank on $E*H$ is the natural extension of its restriction to $E*N$ \cite[Lemma~3.10, p.~19]{JLA20},
and that over a subfield $K\subseteq\C$, for $N$ normal in a nontrivial finitely generated $H$ with
$H/N\cong\Z$, the von Neumann rank on $K[H]$ is the natural extension of that on $K[N]$
\cite[Proposition~3.11, p.~19]{JLA20}.

For a Sylvester matrix rank $p$ on a ring $U$ and $x\in U$, $p(x)$ is the rank of the one-by-one
matrix $(x)$, and $p(x)=1$ for a unit $x$. For $\phi\colon R\to U$, the Sylvester matrix rank $A\mapsto p(\phi A)$ on $R$ is
\emph{induced} by $\phi$.

\begin{lemma}\label{lem:comparison}
\begin{enumerate}[label=(\roman*)]
\item If Sylvester matrix ranks $r,s$ on a ring $R$ satisfy $r(A)\le s(A)$ for all matrices $A$ with
entries in a subring $T$, then also for all matrices with entries in $\dcl T$.
\item Let $\phi\colon R\to U$ and $\psi\colon R\to S$ be ring homomorphisms and $p,q$ Sylvester matrix
ranks on $U,S$ with $p(\phi A)=q(\psi A)$ for all matrices $A$ over $R$, where $y\in S$ vanishes if
$q(y)=0$ and is a unit if $q(y)=1$. Then exactly one ring homomorphism $f\colon\dcl{\phi(R)}\to S$
satisfies $f(\phi(a))=\psi(a)$ for all $a\in R$; it satisfies $p(A)=q(fA)$ for all matrices $A$ over
$\dcl{\phi(R)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $WW'=W'W=1$ with $W$ of size $l$, invertible shears turn
$\left(\begin{smallmatrix}A&B\\C&W\end{smallmatrix}\right)$ into $(A-BW'C)\oplus W$, so every Sylvester
matrix rank $\mu$ on $R$ gives it the value $\mu(A-BW'C)+l$. Call $T'\subseteq R$
\emph{linearizable} if for every matrix $A$ over $T'$ there are $k\in\N$ and $B$ over $T$ with
$\mu(B)=\mu(A)+k$ for all $\mu$. With this Schur step the linearization in the proof of
\cite[Lemma~3.3]{li2026maximal} shows that the $x$ with $T'\cup\{x\}$ linearizable for every
linearizable $T'\supseteq T$ form an inverse-closed subring containing $T$; hence every matrix $A$
over $\dcl T$ has such $B$ and $k$, and $r(A)\le s(A)$.

For (ii), (i) in both directions for the ranks induced on $U\times S$ by the projections gives
$p(X)=q(Y)$ whenever all $(X_{ij},Y_{ij})$ lie in $\Gamma=\dcl{(\phi\times\psi)(R)}$. The $x\in U$
with a \emph{partner} $y$, $(x,y)\in\Gamma$, form a
subring containing $\phi(R)$; if $x$ has a partner $y$ and $xz=zx=1$, then $q(y)=p(x)=1$, so $y$ is a
unit and $(z,y^{-1})\in\Gamma$. Partners are unique, as $(0,y-z)\in\Gamma$ forces $q(y-z)=0$. So
the required $f$ maps $x$ to its partner, and it is unique, as two such maps agree on an inverse-closed subring containing $\phi(R)$.
\end{proof}

If in \cref{lem:comparison}(ii) $U=D$ is a division ring generated as a division ring by $\phi(R)$
and $p=\rr_D$, the elements with partners form a
division subring, as a nonzero $x$ has $\rr_D(x)=1$, so exactly one ring homomorphism $f\colon D\to S$
satisfies $f\circ\phi=\psi$. Consequently, for ring homomorphisms $\phi\colon R\to D$,
$\psi\colon R\to D'$ to division rings generated as division rings by $\phi(R)$ and $\psi(R)$,
$\rr_D(\phi A)=\rr_{D'}(\psi A)$ for all matrices $A$ over $R$ if and only if exactly one ring
isomorphism $f\colon D\to D'$ satisfies $f\circ\phi=\psi$: for $q=\rr_{D'}$ this $f$ is injective with
image a division subring containing $\psi(R)$, and isomorphisms preserve row ranks.

Fix a crossed product $R=E*G$, a ring homomorphism $\phi\colon R\to U$, $H\le G$ and a homomorphism
$\chi\colon H\to\Z$. A function $X\colon\Z\to U$ \emph{vanishes below} $c$ if $X_i=0$ for $i<c$, and
$x\delta_c$ has value $x$ at $c$ and $0$ elsewhere.

\begin{definition}\label{def:laurent}
The \emph{Laurent evaluation} $\Laur_\chi\subseteq U\times U^{\Z}$ is the smallest set such that:
\begin{enumerate}[label=(\roman*)]
\item $(\phi(au_g),\phi(au_g)\delta_{\chi(g)})\in\Laur_\chi$ for $g\in H$ and $a\in E$;
\item if $(x,X),(y,Y)\in\Laur_\chi$ then $(x+y,X+Y)\in\Laur_\chi$;
\item if $(x,X),(y,Y)\in\Laur_\chi$, $a,b\in\N$, $X$ vanishes below $-a$ and $Y$ below $-b$, then
$(xy,Z)\in\Laur_\chi$, where $Z_d=\sum_{k=-b}^{d+a}X_{d-k}Y_k$ for $d\in\Z$;
\item if $(x,X)\in\Laur_\chi$, $xy=yx=1$, $a,b\in\N$, $X$ vanishes below $-a$, $Y$ vanishes below $-b$
and $\sum_{k=-b}^{d+a}X_{d-k}Y_k$ is $1$ for $d=0$ and $0$ for $d\ne0$, then $(y,Y)\in\Laur_\chi$.
\end{enumerate}
\end{definition}

By induction every $X$ with $(x,X)\in\Laur_\chi$ vanishes below $-a$ for some $a\in\N$. For $N\ge0$
put $\Toe NX=(X_{i-j})_{0\le i,j<N}$, including the empty matrix when $N=0$. For $N\ge1$ identify the
index set of this matrix with $\Z/N$ by reduction.

\begin{lemma}\label{lem:laurent}
Let $p$ be a Sylvester matrix rank on $U$.
\begin{enumerate}[label=(\roman*)]
\item If $a,b\in\N$, $X$ vanishes below $-a$, $Y$ below $-b$, and $Z_d=\sum_{k=-b}^{d+a}X_{d-k}Y_k$,
then $p(\Toe NZ-\Toe NX\,\Toe NY)\le\min(N,a+b)$ for every $N\in\N$.
\item If $X$ vanishes below $d\in\Z$ and $N\ge\abs d$, then $(N-\abs d)\,p(X_d)\le p(\Toe NX)$.
\item In either setting let $p$ be faithful and $A\mapsto p(\phi A)$ cyclically invariant along
$\chi$. For every $N\ge1$ there is a ring homomorphism $\Fsec N\colon V_H\to M_{\Z/N}(U)$ such that
$\Fsec N(\phi(au_g))$, for $g\in H$ and $a\in E$, has the entry $\phi(au_g)$ at $(c,c')$ if
$c'+\chi(g)=c$ and $0$ otherwise, $p(\Toe N{x\delta_{\chi(g)}}-\Fsec N(x))\le\min(N,\abs{\chi(g)})$ for
$x=\phi(au_g)$, and $p(\Fsec N(x))=N\,p(x)$ for $x\in V_H$. For $(x,X)\in\Laur_\chi$,
$x\in V_H$ and $p(\Toe NX-\Fsec N(x))$ is bounded independently of $N\ge1$; $x=0$ if and only if
$X=0$; if $X$ vanishes below $d\in\Z$, then $p(X_d)\le p(x)$, and $x$ is a unit if $X_d$ is; and if $x$
is neither $0$ nor a unit, then $X_d$ is not a unit for the least $d$ with $X_d\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i), (ii) These concern matrices over $U$ alone and are proved in the proof of
\cite[Proposition~3.4(a)]{li2026maximal}: the difference in (i) is supported in the last $\min(a,N)$
rows and the first $\min(b,N)$ columns, and $\Toe NX$ in (ii) contains a triangular matrix of size
$N-\abs d$ with diagonal $X_d$.

(iii) By \cref{lem:crossed-twist}(i),(iv), $c_{\chi,N}$ being multiplicative on
$H$, $\gamma_N(z)=\phi(T_{\chi,N}(z))$, entrywise, is a ring homomorphism $R_H\to M_{\Z/N}(U)$ with the
stated values. The flattening of $\gamma_N(A)$ is $\phi(T_{\chi,N}A)$ (on $E[G]$, a reindexing of
$\phi(\cyc A\chi b)$ for $C=\Z/N$ and $b$ the reduction), so the amplified rank has $p^{\Z/N}(\gamma_NA)=p(\phi A)$ by cyclic invariance. As $p^{\Z/N}$ is faithful,
\cref{lem:comparison}(ii) extends $\gamma_N$ to $\Fsec N$ on $V_H$ with $p(A)=p^{\Z/N}(\Fsec NA)$; in
size one, $p(\Fsec N(x))=N\,p(x)$.

As in \cite[proof of Proposition~3.4(a)]{li2026maximal},
induction on $\Laur_\chi$ gives $x\in V_H$ and $p(\Toe NX-\Fsec N(x))\le K$ for some $K$ and all
$N\ge1$: monomials differ in at most $\min(N,\abs{\chi(g)})$ columns, sums add bounds, products and
inverses add $a+b$ by (i), and inverses stay in $V_H$. If $X$ vanishes below $d$, (ii) gives
$(N-\abs d)\,p(X_d)\le K+N\,p(x)$ for $N\ge\max(1,\abs d)$, so $p(X_d)\le p(x)$, and $x$ is a unit if
$X_d$ is, by faithfulness in size one. If $X=0$, then $N\,p(x)\le K$ for all $N$, so $x=0$; at the
least $d$ with $X_d\ne0$, $x=0$ would force $X_d=0$, and $x$ not a unit forces $X_d$ not a unit.
\end{proof}

A \emph{weight} is a finite multiset of
ordinals of the smallest universe, ordered by the Dershowitz--Manna order: $b\prec a$ if $b=c+b'$, $a=c+a'$, $a'\ne0$ and each element of $b'$ lies
below some element of $a'$; this order is transitive and well founded, as proved in Mathlib
(\texttt{Multiset.IsDershowitzMannaLT.trans}, \texttt{Multiset.wellFounded\_isDershowitzMannaLT}). The
entries of the predecessors of $a$ are bounded by a bound of those of $a$, so they form a small set, and
\[
\mathrm{ht}(a)=\sup_{b\prec a}\bigl(\mathrm{ht}(b)+1\bigr),\qquad\dg(a)=\mathrm{ht}(a)+1
\]
define ordinals of the smallest universe.

\emph{Words} and \emph{sums}, together called \emph{expressions}, are defined inductively by the four
rules of the table; each carries a head $g\in G$, a recorded set $S\subseteq G$, a weight $a$ and a
value $x\in U$, written $(g,S,a,x)$. The inputs are: for a monomial, a homogeneous unit $v$ (on $E[G]$, $v=cg$ with $c\ne0$); for a
prefix, a sum $(1,S,c,x)$, a two-sided inverse $y$ of $x$ and a word $(g,T,w,z)$; for a term, a word
$(g,S,w,x)$; for an addition, sums $(g,S,c,x)$ and $(h,T,d,y)$.
\begin{center}
\setlength{\tabcolsep}{9pt}
\begin{tabular}{@{}llllll@{}}
rule&kind&head&recorded set&weight&value\\\hline
monomial&word&$\deg v$&$\varnothing$&$0$&$\phi(v)$\\
prefix&word&$g$&$S\cup T$&$\{\dg(c)\}+w$&$yz$\\
term&sum&$g$&$S\cup\{g\}$&$\{\dg(w)\}$&$x$\\
addition&sum&$g$&$S\cup T$&$c+d$&$x+y$
\end{tabular}
\end{center}
For a property $P$ of weights the \emph{$P$-span} is the additive closure of $0$ and the values of
the words whose weights satisfy $P$; for an ordinal $i$, $W_i$ is the span for the property that all
elements are below $i$.

\begin{lemma}\label{lem:normal-form}
Let $\phi\colon R\to U$ be a ring homomorphism.
\begin{enumerate}[label=(\roman*)]
\item For weights $a,b,c$ and ordinals $i$:
\begin{enumerate}[label=(W\arabic*),leftmargin=*]
\item $b\prec a$ implies $\mathrm{ht}(b)<\mathrm{ht}(a)$;
\item $b\prec a$ implies $b+c\prec a+c$ and $c+b\prec c+a$;
\item $a\prec a+b$ if $b\ne0$;
\item $b\prec\{i\}$ if and only if all elements of $b$ are below $i$;
\item $i<\dg(a)$ if $i\in a$.
\end{enumerate}
\item Recorded sets are finite, the head of a sum lies in its recorded set, and the weight of a sum is
nonzero.
\item For every expression $(g,S,a,x)$ and homogeneous units $l,l'$ there is an expression of the
same kind $(\deg l\,g\deg l',T,a,\phi(l)x\phi(l'))$ for some $T$, in particular one
$(1,T,a,x\phi(u_g)^{-1})$. Words of weights $w,v$ and values $x,z$ give a word of weight
$w+v$ and value $xz$. If the value $x$ of a sum of weight $a$ has a two-sided inverse $y$, then $y$
is the value of a word of weight $\{\dg(a)\}$.
\item If $P(a)$ and $P'(b)$ imply $P''(a+b)$, then products of elements of the $P$-span and the $P'$-span
lie in the $P''$-span. Every element of the $P$-span is $0$ or the value of a sum whose weight consists
of ordinals $\dg(w)$ with $P(w)$. Each $W_i$ is a subring of $U$ containing the value of every sum of
weight $a$ with $\dg(a)\le i$.
\item Every nonzero element of $\dcl{\phi(R)}$ is the value of a sum.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) These are facts on weights alone:
(W1) as $\mathrm{ht}(a)$ is a supremum over the predecessors of $a$; (W2)--(W4) from the definition of
$\prec$; (W5) as $i\mapsto\mathrm{ht}(\{i\})$ is strictly increasing by (W4) and (W1), so
$i\le\mathrm{ht}(\{i\})\le\mathrm{ht}(a)<\dg(a)$ for $i\in a$ by (W3) and (W1).

(ii) By induction on the expression.

(iii) By induction, multiplying an expression $(h,S,a,x)$ to $\phi(l)x\phi(l')$ keeps its kind and
weight: a monomial $\phi(v)$ goes to $\phi(lvl')$, a prefix $yz$ to
$(\phi(l)y\phi(l)^{-1})(\phi(l)z\phi(l'))$, and terms and additions pass it on; $l=1$, $l'=u_g^{-1}$
is the normalization. Products of words follow by induction on the first word. If the value $x$ of a
sum of weight $a$ and head $g$ has the inverse $y$, then $x\phi(u_g)^{-1}$ has head $1$ and inverse
$\phi(u_g)y$, and prefixing the word $\phi(u_1)$ of weight $0$ and multiplying by the monomial
$\phi(u_g^{-1})$ gives a word of weight $\{\dg(a)\}$ and value $y$.

(iv), (v) As in \cite[proof of Proposition~3.4(a)]{li2026maximal}: products follow from
distributivity and (iii); the term and addition rules give the form of the elements of the $P$-span,
and conversely, by induction on a sum and (W5), a sum of weight $a$ with $\dg(a)\le i$ has its value
in $W_i$, a subring as it contains $\pm1=\phi(\pm u_1)$. The span of all words is likewise a subring
containing $\phi(R)$ and, by (iii) and (iv), every two-sided inverse of its elements, so it contains
$\dcl{\phi(R)}$, whose nonzero elements are values of sums by (iv).
\end{proof}

For $H\le G$ and $\chi\colon H\to\Z$ as above, fix $f\colon G\to\Z$ with $f=\chi$ on $H$. An element
of $U$ is a \emph{lower sum below} a weight $c$ if for some $b\prec c$ it is $0$ with $b=0$ or the
value of a sum of weight $b$, and a \emph{lower word below} $w$ if it lies in the span for
$\{v:v\prec w\}$. An expression $(g,S,a,x)$ is \emph{bounded} by $X\colon\Z\to U$ if for each
$d\in\Z$ either $X_d$ is a lower sum below $a$ (for a sum), respectively a lower word below $a$ (for
a word), or $f(g)=d$, $X=x\delta_d$, and $f=0$ on $S$ if $d=0$.

\begin{lemma}\label{lem:coefficient-descent}
In either setting let $p$ be a faithful Sylvester matrix rank on $U$ such that the rank
$r(A)=p(\phi A)$ induced by $\phi$ is cyclically invariant along $\chi$, and let $o$ be an ordinal. If
the value of every sum of weight $b$ with $\dg(b)<o$ is $0$ or a unit, then every expression
$(g,S,a,x)$ with $g\in H$, $S\subseteq H$ and $\dg(a)\le o$ is bounded by some $X$ with
$(x,X)\in\Laur_\chi$.
\end{lemma}

\begin{proof}
\emph{Laurent inverses.} If $X$ vanishes below $e$ and $X_e$ is a unit $u$, the series $Y$ vanishing
below $-e$ with $Y_{-e}=u^{-1}$ and
\[
Y_{-e+n}=-u^{-1}\sum_{k=1}^nX_{e+k}Y_{-e+n-k}\qquad(n\ge1),
\]
satisfies
$\sum_{k=-\abs e}^{d+\abs e}X_{d-k}Y_k=1$ for $d=0$ and $0$ otherwise, and its coefficients lie in
every subring containing all $X_i$ and $u^{-1}$. If $(x,X)\in\Laur_\chi$ and $xy=yx=1$, the inverse
rule with $a=b=\abs e$ gives $(y,Y)\in\Laur_\chi$.

\emph{Induction.} We induct on the expression. The hypotheses pass to the inputs: $\dg\le o$ by
(W1), (W3), (W5); $g\in H$ and $S\subseteq H$ as recorded sets grow along the rules and contain the
heads of sums by \cref{lem:normal-form}(ii), the first input of a prefix having head $1$. A monomial
$\phi(au_g)$ is bounded by $\phi(au_g)\delta_{f(g)}$, in $\Laur_\chi$ by \cref{def:laurent}(i). A
term keeps $X$, as a nonzero lower word below $w$ is by \cref{lem:normal-form}(iv), (W1) and (W4) the
value of a sum of weight $\prec\{\dg(w)\}$, $0$ is lower below $\{\dg(w)\}$, and $f(g)=d=0$ covers
the new element $g$. An addition is bounded by the sum of the two bounds, in $\Laur_\chi$ by
\cref{def:laurent}(ii), adding the alternatives as in \cite[proof of
Proposition~3.4(a)]{li2026maximal} with (W2).

\emph{Prefixes.} Let $yz$ be the prefix of the sum $(1,S,c,x)$ and the word $(g,T,w,z)$, bounded by
$X$ and $Z$ with $(x,X),(z,Z)\in\Laur_\chi$. Then $X\ne0$, as otherwise $x=0$ by \cref{lem:laurent}(iii) and $1=xy=0$. Suppose first that every $X_i$ is a lower sum below $c$. The least $e$ with
$X_e\ne0$ gives the value $X_e$ of a sum of weight $b\prec c$, with $\dg(b)<\dg(c)$ by (W1); since
$\dg(c)$ occurs in $\{\dg(c)\}+w$, (W5) gives $\dg(c)<\dg(\{\dg(c)\}+w)\le o$, so $X_e$ is a unit $u$.
By \cref{lem:normal-form}(iii), (iv), all $X_i$, being $0$ or values of sums of weights $b_i\prec c$,
and $u^{-1}$, the value of a word of weight $\{\dg(b)\}$, lie in the subring $W_{\dg(c)}$, hence so
do the $Y_i$ of the recursion, which by (W4) are lower words below $\{\dg(c)\}$. With $(y,Y)\in\Laur_\chi$ from the inverse rule, every product $Y_{d-k}Z_k$ with
$Z_k$ a lower word below $w$ or $Z_k=z$ is a lower word below $\{\dg(c)\}+w$ by (W2) and
\cref{lem:normal-form}(iv), so the product series of \cref{def:laurent}(iii) bounds $yz$.

Otherwise some $X_i$ is exceptional: $i=f(1)=0$, $X=x\delta_0$ and $f=0$ on $S$. The inverse rule
with $a=b=0$ and the product rule give $(y,y\delta_0),(yz,(yZ_d)_d)\in\Laur_\chi$, and $y$ is the
value of a word of weight $\{\dg(c)\}$ by \cref{lem:normal-form}(iii). For each $d$, if $Z_d$ is a
lower word below $w$, then $yZ_d$ is a lower word below $\{\dg(c)\}+w$. Otherwise $d=f(g)$ and
$Z=z\delta_d$, so the product is $yz\delta_d$. If $d=0$, the two exceptional alternatives give $f=0$
on $S$ and on $T$, respectively.
\end{proof}

\begin{proposition}\label{prop:division}
\begin{enumerate}[label=(\roman*)]
\item In either setting let $p$ be a faithful Sylvester matrix rank on $U$ such that the rank
$r(A)=p(\phi A)$ induced by $\phi\colon R\to U$ is locally cyclically invariant. Then every nonzero
element of $\dcl{\phi(R)}$ is a unit, and $r(A)\in\Z$ for every matrix $A$ over $R$.
\item Every Sylvester matrix rank $s$ on a division ring $D$ satisfies $s(A)=\rr_D(A)$ for every matrix
$A$ over $D$.
\end{enumerate}
\end{proposition}

\begin{proof}
(ii) For $l=\rr_D(A)$ a basis of the row span factors $A=BC$, $B\in\Mat mlD$, with
$B'B=I_l=CC'$ for some $B',C'$. So $s(A)\le s(B)\le l=s(B'AC')\le s(A)$.

(i) Let $x\ne0$ be the value of a sum of head $1$, recorded set $S$ and weight $a$, the nonzero
values of sums of weight $b$ with $\dg(b)<\dg(a)$ being units, and $H=\langle S\rangle$. If $H=1$,
all heads are $1$ and by induction $x=\phi(t)$ with $0\ne t\in E$, a unit. Otherwise $H$ is finitely
generated by \cref{lem:normal-form}(ii) and nontrivial; take a surjective $\chi\colon H\to\Z$ along
which $r$ is cyclically invariant, $f=\chi$ on $H$ and $f=0$ elsewhere, and $X$ from
\cref{lem:coefficient-descent} with $o=\dg(a)$. If $x$ were not a unit, \cref{lem:laurent}(iii)
would give $X\ne0$ and $X_e$ not a unit at the least $e$ with $X_e\ne0$; but a lower sum $X_e\ne0$
below $a$ is a unit by assumption and (W1), and an exceptional $X_e$ forces $f=0$ on $S$, hence
$\chi=0$ on $H$. By induction on $\dg(a)$ and the normalization of \cref{lem:normal-form}(iii),
every nonzero value of a sum, hence by \cref{lem:normal-form}(v) every nonzero element of
$\dcl{\phi(R)}$, is a unit. So $\dcl{\phi(R)}$ is a division ring $D$, nonzero as $p(1)\ne p(0)$, and
$r(A)=p(\phi A)=\rr_D(\phi A)\in\Z$ by (ii).
\end{proof}


Yin states, for Sylvester matrix ranks $r\le s$ on $E*G$ such that $r$ is a natural extension along
some character of every finitely generated subgroup with infinite abelianization, and $r$ and $s$
agree and $r$ is integral on those with finite abelianization, that $r=s$ and that $r$ is integral
\cite[lines~16--35]{Yin814}. The comparison below works with finite cyclic tests.

\begin{theorem}\label{thm:common}
In either setting let $p$ and $q$ be faithful Sylvester matrix ranks on rings $U$ and $V$, and
$\phi\colon R\to U$, $\psi\colon R\to V$ ring homomorphisms. Suppose that every nontrivial finitely
generated $H\le G$ has a surjective homomorphism $\chi\colon H\to\Z$ along which both $A\mapsto
p(\phi A)$ and $A\mapsto q(\psi A)$ are cyclically invariant. Then $p(\phi A)=q(\psi A)$ for all
$m,n\in\N$ and $A\in\Mat mnR$.
\end{theorem}

\begin{proof}
Sylvester matrix ranks $r,s$ on a ring with $r(B)+s(B)\in2\Z$ for every matrix $B$ coincide, by the
column induction of \cite[Lemma~3.3(b)]{li2026maximal}. On $U\times V$ the mean $\bar p$ of the ranks
$A\mapsto p(A')$ and $A\mapsto q(A'')$ of the coordinate matrices is a Sylvester matrix rank, faithful
as both lie between $0$ and the size and the inverses of $A',A''$ pair to one of $A$. The rank
induced by $(\phi,\psi)$ is the mean of the two given ones, cyclically invariant along each common
character by linearity, hence integral by \cref{prop:division}, and the first sentence applies.
\end{proof}

Yin compares two division ranks that need not be comparable beforehand through their convex
combinations $(1-t)r_1+tr_2$ in a uniqueness argument \cite[lines~8 and 68--80]{Yin1467}.

\begin{lemma}\label{lem:realization}
Let $s$ be a Sylvester matrix rank on a ring $R$ in a universe $w$. There are a ring $U$ in the
universe $w+1$, a ring homomorphism $\phi\colon R\to U$ and a Sylvester matrix rank $p$ on $U$ with
$p(\phi A)=s(A)$ for all $m,n\in\N$ and $A\in\Mat mnR$, such that every matrix $X$ over $U$ with
$p(X)=0$ vanishes and every $X\in\Mat nnU$ with $p(X)=n$ is invertible.
\end{lemma}

This is \cite[Lemma~3.2]{li2026maximal} without its last assertion, on corner inverses.

\begin{theorem}\label{prop:hughes}\label{prop:converse}\label{lem:recognition}
Let $G$ be a group and $E$ a division ring.
\begin{enumerate}[label=(\roman*)]
\item Let $(D,\phi)$ be a Hughes-free pair for $E[G]$, $H\le G$ finitely generated and
$\chi\colon H\to\Z$ surjective. For every finite group $C$, homomorphism $b\colon\Z\to C$, finite
$T\subseteq H$ and $A\colon H\to\Mat mnE$, the matrix $A^\sharp$ over $D$ with rows
$\{0,\dots,m-1\}\times C$, columns $\{0,\dots,n-1\}\times C$ and entries
$A^\sharp_{(i,c),(j,c')}=\sum_{g\in T,\ b(\chi g)c'=c}\phi(A_g(i,j)\,g)$ satisfies
$\rr_D(A^\sharp)=\card C\,\rr_D(\phi(\sgs TA))$. In particular $A\mapsto\rr_D(\phi A)$ is cyclically
invariant along $\chi$. For a Hughes-free pair $(D,\phi)$ for a crossed product $R=E*G$,
$A\mapsto\rr_D(\phi A)$ is cyclically invariant in the sense of $(I_*)$ along $\chi$.
\item In either setting, if $p$ is a faithful Sylvester matrix rank on a ring $U$ and
$\phi\colon R\to U$ is a ring homomorphism such that $A\mapsto p(\phi A)$ is locally cyclically
invariant, then $\phi$ is injective.
\item In either setting, for $p$, $U$ and $\phi$ as in (ii) with $\phi$ injective, there are a
division ring $D$ in the universe of $U$ and a Hughes-free ring homomorphism $\theta\colon R\to D$
with $p(\phi A)=\rr_D(\theta A)$ for all $m,n\in\N$ and $A\in\Mat mnR$.
\item If $G$ lies in a universe $u$, $E$ in a universe $v$ and $r$ is a locally cyclically invariant
Sylvester matrix rank on $E[G]$, then there are a division ring $D$ in the universe $\max(u,v)+1$
and a Hughes-free $\psi\colon E[G]\to D$ with $r(A)=\rr_D(\psi A)$ for all $m,n\in\N$ and
$A\in\Mat mn{E[G]}$.
\item Let a crossed product $R=E*G$ lie in a universe $w$ and $r$ be a Sylvester matrix rank on $R$
that is locally cyclically invariant in the sense of $(I_*)$. Then $R$ has a Hughes-free pair
$(D,\psi)$ with $D$ in the universe $w$, and $r(A)=\rr_D(\psi A)$ for every Hughes-free pair
$(D,\psi)$ for $R$ with $D$ in any universe, all $m,n\in\N$ and $A\in\Mat mnR$.
\item In either setting, for $p$, $U$ and $\phi$ as in (ii), $A\mapsto p(\phi A)$ is cyclically
invariant along every homomorphism $\psi\colon H\to\Z$, for every subgroup $H\le G$.
\item If $G$ is locally indicable, then in either setting any two Hughes-free pairs $(D_1,\phi_1)$,
$(D_2,\phi_2)$ for $R$ satisfy $\rr_{D_1}(\phi_1A)=\rr_{D_2}(\phi_2A)$ for all $m,n\in\N$ and
$A\in\Mat mnR$, and there is exactly one ring isomorphism $f\colon D_1\to D_2$ with
$f\circ\phi_1=\phi_2$, for a crossed product under the further condition that $G$, $E$, $R$, $D_1$ and
$D_2$ lie in one universe.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Fix $t\in H$ with $\chi(t)=1$, put $v_x=\phi(u_t)^x$ for $x\in\Z$ and $L=D_{\ker\chi}$; by the
Hughes condition the $v_x$ are left independent over $L$. \emph{Two bounds.} Suppose
$M\in D^{\iota\times\kappa}$ with finite $\iota,\kappa$ and $W$ over $L$, with rows $\iota\times S$ and
columns $\kappa\times S'$ for finite $S,S'\subset\Z$, satisfy $\sum_{y\in S'}W_{(i,x),(j,y)}v_y=v_xM_{ij}$.
Then $\card S\,\rr_D(M)\le\rr_L(W)\le\card{S'}\,\rr_D(M)$: recombining against the $v_y$, an
$L$-relation $\lambda$ among the rows $(a,x)$, $x\in S$, over $D$-independent rows $M_a$ gives
$\sum_a(\sum_x\lambda_{a,x}v_x)M_a=0$, so $\lambda=0$ by both independences; and for pivot columns $T_0$ of $M$, $\card{T_0}=\rr_D(M)$,
a combination of rows of $W$ vanishing on $T_0\times S'$ gives one of rows of $M$ vanishing on $T_0$,
hence everywhere, so by independence of the $v_y$ it vanishes itself, and the coordinates
$T_0\times S'$ separate the row space of $W$.

\emph{Windows.} Let $A$ have its supports in a finite $T\subseteq H$, let $\delta>0$, $c_0\in\N$ with
$\abs{\chi(g)}\le c_0$ on $T$, $k\ge\max(1,2c_0/\delta)$ an integer, $S=\{0,\dots,k-1\}$ and
$S'=\{-c_0,\dots,k-1+c_0\}$, so that $\card{S'}\le(1+\delta)\card S$ and $S+\chi(T)\subseteq S'$. The matrix $W$ with
rows $(i,x)$, $x\in S$, columns $(j,y)$, $y\in S'$, and entries
\[
W_{(i,x),(j,y)}=\sum_{g\in T,\ y=x+\chi(g)}\phi\bigl(u_t^x\,(A_g(i,j)u_g)\,u_t^{-y}\bigr)
\]
is over $L$, as each nonzero summand is homogeneous of degree $t^xgt^{-y}\in\ker\chi$, and
$\phi(u_t^x(au_g)u_t^{-y})v_y=v_x\phi(au_g)$ gives the identity for $M=\phi A$. For $C$ and $b$, the
matrix $W'$ that carries $W_{(i,x),(j,y)}$ at $((i,c),x),((j,c'),y)$ when $b(y)c'=b(x)c$ and $0$
otherwise satisfies the identity for $A^\sharp$, since for $y=x+\chi(g)$ the conditions $b(y)c'=b(x)c$
and $b(\chi(g))c'=c$ agree. The bijections $((i,c),x)\mapsto((i,x),b(x)c)$ and
$((j,c'),y)\mapsto((j,y),b(y)c')$ make $W'$ the block sum of $\card C$ copies of $W$. With
$a=\rr_D(\phi A)$ the four bounds give $\rr_D(A^\sharp)\le(1+\delta)\card C\,a$ and
$\card C\,a\le(1+\delta)\rr_D(A^\sharp)$; let $\delta\to0$. On $E[G]$ the cyclic expansion
$\phi(\cyc A\chi b)$ is a reindexing of $A^\sharp$. For a crossed product the same computation with
$C=\Z/N$, written additively, and $b$ the reduction has $\phi(T_{\chi,N}A)$ in place of $A^\sharp$.

(ii) As $p(0)=0\ne1=p(I_1)$, $U\ne0$. We show $\sum_{g\in T}\phi(c_gu_g)\ne0$ for finite nonempty
$T\subseteq G$ and all $c_g\ne0$, by induction on $\card T$. Fix $a\in T$. By the product formula of
\cref{sec:defs}, $c_gu_gu_a^{-1}=c'_gu_{ga^{-1}}$ with
$c'_g=c_g\,\alpha_g(\tau(a^{-1},a)^{-1})\,\tau(g,a^{-1})\ne0$ ($c'_g=c_g$ on $E[G]$). Let
$H=\langle ga^{-1}:g\in T\rangle$. If $H=1$, then $T=\{a\}$ and $\phi(c_au_a)$ is a unit, hence
nonzero. Otherwise take a surjective $\chi\colon H\to\Z$ along which $A\mapsto p(\phi A)$ is
cyclically invariant, and suppose the sum vanishes. By the monomial and sum rules of
\cref{def:laurent}, $(0,X)\in\Laur_\chi$ for $0=\sum_{g\in T}\phi(c'_gu_{ga^{-1}})$ and
$X_d=\sum_{\chi(ga^{-1})=d}\phi(c'_gu_{ga^{-1}})$, so $X=0$ by \cref{lem:laurent}(iii). Then
$S=\{g\in T:\chi(ga^{-1})=0\}$ contains $a$, is a proper subset of $T$ as $\chi$ is onto, and
$\sum_{g\in S}\phi(c_gu_g)=X_0\phi(u_a)=0$, against the induction hypothesis.

(vi) Fix $H$, $\psi$ and $M\ge1$. By \cref{lem:crossed-twist}(i), $F(z)=\phi(T_{\psi,M}(z))$ is a ring
homomorphism $R_H\to M_{\Z/M}(U)$, and $p^{\Z/M}$ is faithful. For a nontrivial finitely generated
$K\le H$ with the character $\chi$ of the hypothesis and $A$ over $R_K$, \cref{lem:crossed-twist}(iii),
applied twice, and (iv) make the flattening of $F(T_{\chi,N}A)$ a reindexing of
$\phi(T_{\chi,N}(T_{\psi,M}A))$, and $T_{\psi,M}A$ is over $R_K$; so $p^{\Z/M}\circ F$ is cyclically
invariant along $\chi$, and \cref{thm:common} over $R_H$ gives
$p(\phi A)=p^{\Z/M}(FA)=p(\phi(T_{\psi,M}A))/M$ for every matrix $A$ over $R_H$.

(iii) As $p(0)\ne p(I_1)$, $U\ne0$, and \cref{prop:division} makes $D=\dcl{\phi(R)}$ a division ring
on which $p$ is $\rr_D$; with $\theta$ the corestriction of $\phi$, $p(\phi A)=\rr_D(\theta A)$ and
$\theta(R)$ generates $D$. For independence let $H,\chi,t,J,c$ be as in \cref{def:hughes} with
$\sum_{j\in J}c_j\theta(u_t)^j=0$, take $N\ge1$ with reduction modulo $N$ injective on $J$ and
$F(z)=\theta(T_{\chi,N}(z))$ on $R_H$. By (vi) for $\rr_D$ and $\theta$ and \cref{lem:comparison}(i) in both directions,
$\rr_D(x)=\rr_D(Y)/N$ for all $(x,Y)$ in the division closure $\Gamma$ of the image of $z\mapsto(\theta z,Fz)$. As
$T_{\chi,N}(z)=zI_N$ for $\supp z\subseteq\ker\chi$, the $d$ with $(d,dI_N)\in\Gamma$ form a division
subring containing $D_{\ker\chi}$; and $u_t^j=a_ju_{t^j}$ with $a_j\ne0$, so $F(u_t^j)$ has the entry
$\theta(u_t)^j$ at the positions $(c'+j,c')$ and $0$ elsewhere. Hence
$(0,Y)=\sum_j(c_j,c_jI_N)(\theta(u_t)^j,F(u_t^j))\in\Gamma$, so $Y=0$, and its entries
$c_j\theta(u_t)^j$ in column $0$, in distinct rows, give $c_j=0$.

(iv) Take $(U,\phi,p)$ from \cref{lem:realization} for $r$ and $w=\max(u,v)$, so that $r(A)=p(\phi A)$
and $p$ is faithful. By (ii) $\phi$ is injective, and (iii) gives $(D,\psi)$ in the universe of $U$.

(v) \Cref{lem:realization} gives $U$ in the universe $w+1$, $\alpha\colon R\to U$ and a faithful $p$
with $p(\alpha A)=r(A)$, locally cyclically invariant along the characters of $r$, and (ii), (iii)
give a Hughes-free pair $(D',\theta)$. As $\theta(R)$ generates $D'$, $\card{D'}\le\max(\card
R,\aleph_0)$, and transport of structure along a bijection onto a set $D$ in the universe $w$ gives
a ring isomorphism $e\colon D'\to D$ and the Hughes-free pair $(D,e\circ\theta)$. For every Hughes-free pair $(D,\psi)$ for $R$, \cref{thm:common} for
$(p,\alpha)$ and $(\rr_D,\psi)$, cyclically invariant along the characters of $r$ by (i), gives
$r(A)=\rr_D(\psi A)$.

(vii) Every nontrivial finitely generated $H\le G$ has a surjection $\chi\colon H\to\Z$, along which
both $A\mapsto\rr_{D_k}(\phi_kA)$ are cyclically invariant by (i). Row ranks are faithful Sylvester
matrix ranks, so \cref{thm:common} equates them. Each $D_k$ is generated as a division ring by
$\phi_k(R)$, and the paragraph after \cref{lem:comparison} gives the unique isomorphism.
\end{proof}

\begin{corollary}\label{cor:coefficient-change}
Let $G$ be a locally indicable group, $i\colon E\to F$ a homomorphism of division rings, $i_*A$ the
matrix over $F[G]$ obtained from a matrix $A$ over $E[G]$ by applying $i$ to every coefficient, and
$\phi\colon E[G]\to D$, $\psi\colon F[G]\to L$ Hughes-free. Then $\rr_D(\phi A)=\rr_L(\psi(i_*A))$
for all $m,n\in\N$ and $A\in\Mat mn{E[G]}$.
\end{corollary}

\begin{proof}
By \cref{prop:hughes}(i), $\rr_D\circ\phi$, $\rr_L\circ\psi$ and hence, as $i_*$ commutes with
$\sgs T{}$ and cyclic expansion, $A\mapsto\rr_L(\psi(i_*A))$ satisfy \eqref{eq:I} along every
surjective $\chi\colon H\to\Z$ on finitely generated $H$; local indicability and
\cref{thm:common} give the equality.
\end{proof}

\section{Finite-action comparison and convergence}\label{sec:windows}\label{sec:actions}


For group homomorphisms $p\colon H\to B$ and $\chi\colon H\to\Z$, finite $F\subseteq H$ and
$\delta\in\R$, a \emph{local height} for $(p,\chi,F,\delta)$ consists of finite sets
$S\subseteq U\subseteq B$ with $S\ne\varnothing$ and $\card U\le(1+\delta)\card S$ and a function
$b\colon B\to\Z$ such that $p(g)x\in U$ and $b(p(g)x)=\chi(g)+b(x)$ for all $g\in F$ and $x\in S$.

\begin{lemma}\label{lem:windows}
Let $(Q_i,\pi_i)_{i\in I}$ be a finite quotient family of $G$, $\omega$ an ultrafilter on $I$ and
$H\le G$ a finitely generated subgroup with $\card{\ab{\pi_i(H)}}\tendsto\omega\infty$. There is a
surjective homomorphism $\chi\colon H\to\Z$ such that for every finite $F\subseteq H$ and every real
$\delta>0$, $(\pi_i|_H,\chi,F,\delta)$ has a local height for $\omega$-almost every $i$.
\end{lemma}

\begin{proof}
Let $p_i\colon H\to B_i=\ab{\pi_i(H)}$. \emph{Abelian limit.} With $p_i$ also for the induced map on $\ab H$, put
$N=\{x\in\ab H:p_i(x)=1\text{ for $\omega$-almost every }i\}$. If $\ab H/N$ were finite, the finitely generated $N$ would lie in the
kernel of almost every $p_i$, bounding $\card{B_i}$. So $L=\ab H/N$, with quotient map
$q\colon H\to L$, is infinite, finitely generated, and maps onto $\Z$ by some $\lambda$. As $\omega$ is
an ultrafilter, for every finite $T\subseteq H$, for almost every $i$, $p_i(x)=p_i(y)\iff q(x)=q(y)$
for all $x,y\in T$.

\emph{A window in $B_i$.} Put $\chi=\lambda q$ and fix $F,\delta$. Let $P_r\subseteq L$ be the set of
products $\prod_{s\in q(F)}s^{e_s}$ with $0\le e_s<r$. For $r\ge1$, $0<\card{P_r}\le
r^{\card{q(F)}}$ and $P_r\cup sP_r\subseteq P_{r+1}$ for $s\in q(F)$; and $\card{P_{r+1}}\le
(1+\delta)\card{P_r}$ for some $r\ge1$, since otherwise $(1+\delta)^r\le(1+\delta)r^{\card{q(F)}}$
for all $r\ge1$. Let $\tilde q$ be a section of $q$ and $T=\tilde q(P_{r+1})\cup\{g\tilde q(y):g\in F,\ y\in
P_r\}$. For almost every $i$ the abelian limit on $T$ makes $f=p_i\tilde q$ injective on $P_{r+1}$ with
$p_i(g)f(y)=p_i(g\tilde q(y))=f(q(g)y)$ for $g\in F$, $y\in P_r$. With $b_1(f(y))=\lambda(y)$ on
$P_{r+1}$ and $b_1=0$ elsewhere, $(f(P_r),f(P_{r+1}),b_1)$ is a local height for
$(p_i,\chi,F,\delta)$.

\emph{Cosets.} Let $K=\pi_i(H)$, fix a representative $o(x)$ of each coset $x^{-1}K$ and let $\theta(x)\in B_i$ be the class of $xo(x)\in K$. As
$(kx)^{-1}K=x^{-1}K$ for $k\in K$, $\theta(\pi_i(g)x)=p_i(g)\theta(x)$ for $g\in H$, so left
multiplications by elements of $K$ permute the fibres of $\theta$ transitively and
$\card{\theta^{-1}(X)}=\nu\card X$ for some $\nu>0$. Hence
$(\theta^{-1}f(P_r),\theta^{-1}f(P_{r+1}),b_1\theta)$ is a local height for
$(\pi_i|_H,\chi,F,\delta)$.
\end{proof}

\begin{lemma}\label{lem:masked-window}
Let $s$ be a Sylvester matrix rank on a ring $R$, $M$ a matrix over $R$ with finite row set $\alpha$
and column set $\beta$, and for $X\subseteq\alpha$ or $X\subseteq\beta$ let $P_X$ be the diagonal matrix with $1$
at the indices in $X$ and $0$ elsewhere; write $M_X=P_XM$ and $M^X=MP_X$.
\begin{enumerate}[label=(\roman*)]
\item For $X,Y\subseteq\alpha$, respectively $X,Y\subseteq\beta$,
$s(M_{X\cup Y})+s(M_{X\cap Y})\le s(M_X)+s(M_Y)$ and $s(M^{X\cup Y})+s(M^{X\cap Y})\le
s(M^X)+s(M^Y)$.
\item If $S\subseteq\alpha$, $U\subseteq\beta$ and $M_{ab}=0$ for $a\in S$, $b\notin U$, then
$s(M_S)+s(M^{\beta\setminus U})\le s(M)$.
\item If $f$ is a real function on the finite subsets of a set with $f(\varnothing)=0$ and
$f(X\cup Y)+f(X\cap Y)\le f(X)+f(Y)$, and a finite family $(B_j)_j$ of sets contains each point
exactly $k$ times, then $k\,f(V)\le\sum_jf(V\cap B_j)$ for every $V$.
\item Let $Q$ be a finite group, $\alpha=\mu\times Q$, $\beta=\nu\times Q$,
$M_{(i,xg),(j,yg)}=M_{(i,x),(j,y)}$ for all $i,j,x,y,g$, and $S,U\subseteq Q$ with
$M_{(i,x),(j,y)}=0$ whenever $x\in S$ and $y\notin U$. Then $w=s(M_{\mu\times S})$ satisfies
$\card S\,s(M)\le\card Q\,w\le\card U\,s(M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) With $D=Y\setminus X$,
\[
\begin{pmatrix}M_{X\cup Y}&M_D\\0&M_{X\cap Y}\end{pmatrix}
=\begin{pmatrix}1&P_D\\-P_Y&1-P_D\end{pmatrix}
\begin{pmatrix}M_X&0\\0&M_Y\end{pmatrix}
\begin{pmatrix}1&0\\1&1\end{pmatrix},
\]
since $P_X+P_D=P_{X\cup Y}$, $P_DP_Y=P_D$ and $P_Y-P_D=P_{X\cap Y}$; the triangular axiom, the two
product axioms and the block sum axiom give the row inequality. For columns,
\[
\begin{pmatrix}M^{X\cup Y}&0\\M^D&M^{X\cap Y}\end{pmatrix}
=\begin{pmatrix}1&1\\0&1\end{pmatrix}
\begin{pmatrix}M^X&0\\0&M^Y\end{pmatrix}
\begin{pmatrix}1&-P_Y\\P_D&1-P_D\end{pmatrix},
\]
and a lower block triangular matrix is upper after reversing the block orders. (ii) As $P_SMP_{\beta\setminus U}=0$, the matrix with block rows $P_SM$ and
$P_{\alpha\setminus S}M$ times $(P_U\ P_{\beta\setminus U})$ is block lower triangular with diagonal
blocks $M_S$ and $M^{\beta\setminus U}$, and its rank is at most $s(M)$. (iii) Add the points of $V$
one at a time: submodularity for $V'$ and $(V'\cup\{x\})\cap B_j$ shows that $f(V'\cap B_j)$ grows by
at least $\ind{x\in B_j}(f(V'\cup\{x\})-f(V'))$. (iv) Let $f(X)=s(M_{\mu\times X})$ and
$h(X)=s(M^{\nu\times X})$. Both are submodular by (i), vanish at $\varnothing$, equal $s(M)$ at $Q$
and are invariant under $X\mapsto Xg$, which permutes rows and columns and fixes $M$. The translates
$Sg$ contain each point $\card S$ times, so (iii) gives $\card S\,s(M)\le\card Q\,w$, and likewise
$\card{Q\setminus U}\,s(M)\le\card Q\,h(Q\setminus U)$. By (ii) for $\mu\times S$ and $\nu\times U$,
$w+h(Q\setminus U)\le s(M)$, whence $\card Q\,w\le\card U\,s(M)$.
\end{proof}

\begin{proposition}\label{prop:uniform}
\begin{enumerate}[label=(\roman*)]
\item Let $R=E*G$ be a crossed product, $s$ a Sylvester matrix rank on $R$, $H\le G$,
$\pi\colon G\to Q$ a homomorphism to a finite group with left action $\rho$ on $Q$ through $\pi$,
$\chi\colon H\to\Z$ a homomorphism, $N\ge1$, $\delta\in\R$, $A\in\Mat mn{R_H}$, and $F\subseteq H$
finite with $g^{-1}\in F$ for every $g$ in the support of an entry of $A$. If $(\pi|_H,\chi,F,\delta)$
has a local height, then $W=\Tx\pi A$ and $W'=T^{c_{\chi,N}\times\rho}A$ satisfy
$N\,s(W)\le(1+\delta)\,s(W')$ and $s(W')\le(1+\delta)\,N\,s(W)$, and if $\delta>0$, then
$\abs{s(W')/(N\card Q)-s(W)/\card Q}\le\frac\delta{1+\delta}\min(m,n)$. If $R=E[G]$, $H=G$,
$F=\{g^{-1}:g\in\supp A_{ij}\text{ for some }i,j\}$, $(\pi,\chi,F,\delta)$ has a local height and
$t\colon\Z\to C$ is any homomorphism to a finite group in place of the reduction $\Z\to\Z/N$, then $a=s(\Tx\pi A)/\card Q$ and
$a'=s(\Tx{(\pi,t\chi)}A)/(\card Q\card C)$ satisfy $a\le(1+\delta)a'$, $a'\le(1+\delta)a$, and
$\abs{a'-a}\le\frac\delta{1+\delta}\min(m,n)$ if $\delta>0$, and the regular ranks
$r=\regr Q{\push\pi A}$ and $r'=\regr{Q\times C}{\push{(\pi,t\chi)}A}$ satisfy
$\abs{r'-r}\le\frac\delta{1+\delta}\min(m,n)$ if $\delta>0$.
\item Let $R=E*G$ be a crossed product, $s$ a Sylvester matrix rank on $R$, $(Q_i,\pi_i)_{i\in I}$ a
finite quotient family of $G$ and $\omega$ an ultrafilter on $I$. There is a Sylvester matrix rank
$r$ on $R$ with $s(\Tx{\pi_i}A)/\card{Q_i}\tendsto\omega r(A)$ for all matrices $A$ over $R$. If the
family is growing along $\omega$, every such $r$ is locally cyclically invariant in the sense of
$(I_*)$, and for $R=E[G]$ also in the sense of \eqref{eq:I}. If the family is growing along a proper
filter, $G$ is locally indicable.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $(S,U,b)$ be the local height, $M=W$, $M'=W'$ and $t\colon\Z\to C=\Z/N$ the reduction, and in
the group-ring clause $M,M'$ the twists $\Tx\pi A$, $\Tx{(\pi,t\chi)}A$ or the regular arrays of
$\push\pi A$, $\push{(\pi,t\chi)}A$ with $s=\rr_E$; all are invariant under right translation of the
group labels. A coefficient at $g$ enters $M$ at $((i,x),(j,y))$ with $\pi(g)y=x$ and $M'$ at
$((i,x,c),(j,y,c'))$ with moreover $c=t(\chi(g))\,c'$, which for $x\in S$ reads
$t(-b(x))\,c=t(-b(y))\,c'$ with $y\in U$, by the local height at $g^{-1}\in F$. So $M$, $M'$ vanish
at rows over $S$, $S\times C$ and columns outside $U$, $U\times C$, and relabelling $c\mapsto
t(-b(x))c$, $c'\mapsto t(-b(y))c'$ turns the rows of $M'$ over $S\times C$ into $\card C$ copies of those
of $M$ over $S$. With $w$ the rank of $M$ masked to the rows over $S$, \cref{lem:masked-window}(iv)
and the block sum axiom give
\[
\card S\,s(M)\le\card Q\,w\le\card U\,s(M),\qquad\card S\,s(M')\le\card C\card Q\,w\le\card U\,s(M').
\]
Cancelling $\card S$ by $\card U\le(1+\delta)\card S$ gives the multiplicative bounds, and as the
normalized values $x=s(M)/\card Q$, $x'=s(M')/(\card C\card Q)$ lie in $[0,\min(m,n)]$, the bound $x'-x\le x'-x'/(1+\delta)=\frac\delta{1+\delta}x'$ and its symmetric counterpart give the
additive ones.

(ii) By \cref{lem:crossed-twist}(ii) the normalized twists are Sylvester matrix ranks with values in
$[0,\min(m,n)]$ on $m\times n$ matrices, and the axioms are closed conditions, so their limits along
$\omega$ exist and form one. Let the family grow along $\omega$, $H\le G$ be nontrivial and finitely
generated, $\chi$ as in \cref{lem:windows}, $N\ge1$, $A$ over $R_H$, $\delta>0$, and $F$ the inverses
of the elements of the supports of $A$. By \cref{lem:crossed-twist}(iii), $\Tx{\pi_i}(T_{\chi,N}A)$ is
$T^{c_{\chi,N}\times\rho_i}A$ after reindexing, so (i) gives $N\,s(\Tx{\pi_i}A)\le(1+\delta)\,
s(\Tx{\pi_i}(T_{\chi,N}A))\le(1+\delta)^2N\,s(\Tx{\pi_i}A)$ for $\omega$-almost every $i$, and in the
limit $r(T_{\chi,N}A)=N\,r(A)$.

For $R=E[G]$ and $C,b,T,A$ as in \cref{def:cyclic}, $\Tx{\pi_i}(\cyc A\chi b)$ is a reindexing of
$\Tx{(\pi_i|_H,b\chi)}(\sgs TA)$, and by \cref{lem:crossed-twist}(iv) the twists over $E[H]$ and $E[G]$ agree. For $\varepsilon>0$, with $n$
the number of columns of $\sgs TA$, put $\delta=\varepsilon/(\card C(n+1))$; the group-ring clause of
(i) over $E[H]$ bounds the difference of $s(\Tx{\pi_i}\cyc A\chi b)/\card{Q_i}$ and $\card
C\,s(\Tx{\pi_i}\sgs TA)/\card{Q_i}$ by $\card C\,\delta n<\varepsilon$ for $\omega$-almost every $i$, so
$r(\cyc A\chi b)=\card C\,r(\sgs TA)$. A family growing along a proper filter grows along an
ultrafilter refining it, and \cref{lem:windows} gives every nontrivial finitely generated $H\le G$ a
surjection onto $\Z$.
\end{proof}

The rank ultraproduct $\mathcal M$ of (ii) below is the construction for regular rings described in
\cite[Section~5.7, pp.~19--20]{JZ19}.

\begin{lemma}\label{lem:ultraproduct}
Let $G$ be a group, $\omega$ an ultrafilter on a set $I$ and, for $i\in I$, $E_i$ and $F_i$ division
rings, $Q_i$ a nonempty finite set and $\psi_i\colon E_i[G]\to F_i^{Q_i\times Q_i}$ a ring homomorphism.
\begin{enumerate}[label=(\roman*)]
\item The quotient $E_\omega$ of $\prod_iE_i$ by the ideal of the $x$ with $x_i=0$ for $\omega$-almost
every $i$ is a division ring; write $[x_i]$ for the class of $x$.
\item Let $\Pi=\prod_iF_i^{Q_i\times Q_i}$; a matrix $X$ over $\Pi$ has at $i$ the flattening $X_i$.
There is a Sylvester matrix rank $p_0$ on $\Pi$ with $\rr_{F_i}(X_i)/\card{Q_i}\tendsto\omega p_0(X)$
for every matrix $X$ over $\Pi$; the $x\in\Pi$ with $p_0(x)=0$ form an ideal $N$, and
$\mathcal M=\Ult\omega Q=\Pi/N$ has the Sylvester matrix rank $p$ with $p(\bar X)=p_0(X)$ for the
image $\bar X$ of $X$. Here $p(Y)=0$ only for $Y=0$, every $Y\in\Mat mn{\mathcal M}$ has $Y'$ with
$YY'Y=Y$, and $Y\in\Mat nn{\mathcal M}$ is invertible if and only if $p(Y)=n$.
\item For every division ring $E$ and ring homomorphism $c\colon E\to E_\omega$ there is a ring
homomorphism $\Psi\colon E[G]\to\mathcal M$ with $\Psi(ag)=\overline{(\psi_i(a_ig))_i}$ for all $g\in G$
and all $a\in E$, $(a_i)\in\prod_iE_i$ with $c(a)=[a_i]$.
\item Let $c$ be the identity of $E_\omega$, $T\subseteq G$ finite and $A_i\in\Mat mn{E_i[G]}$ with all
entries supported in $T$, and put $A_\omega=\sum_{g\in T}[A_{i,g}]\,g$, where $[A_{i,g}]$ has the
entries $[(A_i)_{jk}(g)]$. Then $\rr_{F_i}(\psi_i(A_i))/\card{Q_i}\tendsto\omega p(\Psi A_\omega)$, the
rank on the left being that of the flattening.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $x$ does not vanish at $\omega$-almost every $i$, then $x_i\ne0$ for $\omega$-almost every $i$,
as $\omega$ is an ultrafilter, and the coordinatewise inverse there, and $0$ elsewhere, inverts
$[x_i]$; $[0]\ne[1]$ as $\omega$ is proper.

(ii) The ranks $X\mapsto\rr_{F_i}(X_i)/\card{Q_i}$ are induced by the projections
and have an ultralimit Sylvester matrix rank $p_0$, subadditive since $X+Y$ factors through $X\oplus
Y$. By cutting out and expanding into entries, $p_0(X)=0$ if and only if all entries of $X$ lie in
$N$, so $N$ is an ideal, and by subadditivity $p_0$ descends to $p$, zero only on $0$. Inner inverses
exist at each $i$ by splitting image and kernel. If $XY=0$ with inner size $n$, then
$\left(\begin{smallmatrix}I_n\\X\end{smallmatrix}\right)(Y\ \ I_n)=\left(\begin{smallmatrix}Y&I_n\\0&X
\end{smallmatrix}\right)$ gives $p(X)+p(Y)\le n$; for $p(Y)=n$, applied to $(I-YY')Y=0=Y(I-Y'Y)$ it
gives $YY'=Y'Y=I$, while $n=p(I_n)\le p(Y)\le n$ for invertible $Y$.

(iii) As $\psi_i(x_i1)$ vanishes where $x_i=0$, $x\mapsto\overline{(\psi_i(x_i1))_i}$ descends to a
ring homomorphism $\kappa\colon E_\omega\to\mathcal M$, and $g\mapsto\overline{(\psi_i(g))_i}$ is a
group homomorphism into the units of $\mathcal M$ commuting with $\kappa$; the universal property of
the group ring gives $\Psi$ with $\Psi(ag)=\kappa(c(a))\,\overline{(\psi_i(g))_i}$, the asserted formula
for every choice of representatives.

(iv) By additivity and (iii), with representatives chosen separately for each coefficient, the entry
$(j,k)$ of $\Psi A_\omega$ is the class of $(\psi_i((A_i)_{jk}))_i$, as the supports lie in $T$; apply
(ii).
\end{proof}

\begin{proof}[Proof of \cref{thm:A}]
(i) By \cref{prop:uniform}(ii), $G$ is locally indicable, and \cref{prop:hughes}(vii) gives
uniqueness. For the existence and convergence assertions, let $s$ be a Sylvester matrix rank on $R$
and $\omega$ an ultrafilter on $I$ refining $l$, which exists as $l$ is proper; \eqref{eq:G} passes
to $\omega$. By \cref{prop:uniform}(ii) there is a Sylvester matrix rank $r_\omega$ on $R$, locally
cyclically invariant in the sense of $(I_*)$, with $s(\Tx{\pi_i}A)/\card{Q_i}\tendsto\omega
r_\omega(A)$ for all $A$. By \cref{prop:hughes}(v), $R$ has a Hughes-free pair with division ring in
$\mathcal U$, and $r_\omega(A)=\rr_D(\phi A)$ for every Hughes-free pair $(D,\phi)$ for $R$, for every
ultrafilter $\omega$ refining $l$. So $s(\Tx{\pi_i}A)/\card{Q_i}\tendsto l\rr_D(\phi A)$: otherwise the
indices where the value leaves a neighbourhood of $\rr_D(\phi A)$ meet every member of $l$ and lie in
an ultrafilter refining $l$.

(ii) The argument of (i) runs with \eqref{eq:I}: along every ultrafilter refining $l$ the limit rank
$r$ of \cref{prop:uniform}(ii) is locally cyclically invariant, and \cref{thm:common} for a
realization of $r$ (\cref{lem:realization}) and for $\rr_D$ and $\phi$, invariant by
\cref{prop:hughes}(i), gives $r(A)=\rr_D(\phi A)$; no transport between universes is used, so $E$ and
$D$ may lie in arbitrary universes.

(iii) If $X=\varnothing$, both sides vanish. Otherwise let $\phi'\colon R\to M_X(D)$ be $\phi$
applied entrywise after $T^\rho$, a ring homomorphism by \cref{lem:crossed-twist}(i), and
$p=\rr_D^X$, faithful. For a nontrivial finitely generated $H\le G$, a surjection
$\chi\colon H\to\Z$ given by local indicability and $A$ over $R_H$, \cref{lem:crossed-twist}(iii), applied twice, makes the
flattening of $\phi'(T_{\chi,N}A)$ a reindexing of $\phi(T_{\chi,N}(\Tx XA))$, and $\Tx XA$ is over
$R_H$, so \cref{prop:hughes}(i) makes $A\mapsto p(\phi'A)$ cyclically invariant along $\chi$. Then
\cref{thm:common} gives $\rr_D(\phi(\Tx XA))/\card X=p(\phi'A)=\rr_D(\phi A)$.
\end{proof}

\begin{proof}[Proof of \cref{cor:regular}]
Let $\varepsilon\colon E[G]\to E$, $\varepsilon(ag)=a$, be the augmentation, a ring homomorphism, so that $s_\varepsilon(A)=\rr_E(\varepsilon A)$ is a Sylvester matrix
rank on $E[G]$. For every homomorphism $\pi\colon G\to Q$ to a finite group, with the left action on
$Q$ through $\pi$, all $m,n\in\N$ and all $A\in\Mat mn{E[G]}$,
\[
\frac{s_\varepsilon(\Tx\pi A)}{\card Q}=\rx QA=\regr Q{\push\pi A}.
\]
Indeed, $\varepsilon$ maps the entry $((i,x),(j,y))$ of $\Tx\pi A$ to $\sum_{\pi(g)y=x}A_g(i,j)$, the
entry $((i,x),(j,y))$ of $\regarr Q{\push\pi A}$ and of $\Mx QA$ up to the indexing. Part
(i) is \cref{thm:A}(ii) with $s=s_\varepsilon$. For (ii) apply \cref{thm:A}(i) to $R=E[G]$: it gives
local indicability and the uniqueness, and, as $E[G]$ has the Sylvester matrix rank $s_\varepsilon$,
the existence.
\end{proof}

Chen proves, for an infinite finitely generated RFRS group $G$ (defined before \cref{thm:rfrs}), a
field $F$, a matrix $A$ over $F[G]$ and $\eta>0$, that one finite transitive $G$-set $X$ serves every
unital $F$-algebra $S$ with a Sylvester matrix rank $q$, an idempotent $e$ and a representation
$u\colon G\to(eSe)^\times$ admitting pairwise orthogonal idempotents $e_x$ ($x\in X$) with
$\sum_xe_x=e$ and $u_ge_xu_g^{-1}=e_{gx}$: the rank of the image of $A$ differs from $q(e)$ times the
Hughes-free rank of $A$ by at most $\eta q(e)$ \cite[Lemma~3.3, p.~7]{Chen26}. Jaikin-Zapirain and
L\'opez-\'Alvarez prove marked approximation for virtually locally indicable groups over subfields of
$\C$ \cite[Theorem~1.5, p.~4]{JLA20}, and Jaikin-Zapirain proves that for marked limits of locally
indicable groups with Hughes-free division rings the Hughes-free ranks converge
\cite[Theorem~1.2, p.~3]{JZ21}.


For $H\le G$ a $G$-set is an $H$-set by restriction, and for $A$ over $E[H]\subseteq E[G]$ the array $\Mx XA$ is the same for
both actions.

\begin{lemma}\label{lem:selection}
Let $G$ be a group, $I$ a set and $(X_i)_{i\in I}$ nonempty finite $G$-sets.
\begin{enumerate}[label=(\roman*)]
\item If the $X_i$ satisfy \eqref{eq:star} along a filter $l$ on $I$, then for every nontrivial
finitely generated $H\le G$ there are subgroups $K_i\le H$ with $[H,H]\le K_i$ and $[H:K_i]$ finite,
so that $H/K_i$ is a finite abelian group, and $H$-invariant subsets $Y_i\subseteq X_i$ with
$\Stab_H(y)\le K_i$ for all $y\in Y_i$ ($i\in I$) such that for every $a\in\N$, for $l$-almost every
$i$, $a\le[H:K_i]$ and $a(\card{X_i}-\card{Y_i})\le\card{X_i}$.
\item Let $G$, $I$ and all $X_i$ lie in one universe $\mathcal U$, let $\omega$ be an ultrafilter on
$I$ along which the $X_i$ satisfy \eqref{eq:star}, and let $H\le G$ be a nontrivial finitely generated
subgroup. There is a surjective homomorphism $\chi\colon H\to\Z$ such that for every finite
$F\subseteq H$ and all real $\delta,\eta>0$, for $\omega$-almost every $i$ there are a finite group $B$
in $\mathcal U$, a homomorphism $p\colon H\to B$, an $H$-invariant subset $Y\subseteq X_i$ and a map
$\theta\colon X_i\to B$ such that $(p,\chi,F,\delta)$ has a local height, $\theta(hy)=p(h)\theta(y)$
for all $h\in H$ and $y\in Y$, and $(\card{X_i}-\card Y)/\card{X_i}\le\eta$.
\item If $G$, $I$ and all $X_i$ lie in one universe and the $X_i$ satisfy \eqref{eq:star} along a
proper filter on $I$, then $G$ is locally indicable.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Call $a\in\N$ admissible at $i$ if some $K$ and $Y$ satisfy the conditions of \eqref{eq:star}
for $H$, $a$ and $X_i$. Then $1$ is admissible ($K=H$, $Y=\varnothing$), and every admissible $a$ is
at most $\card{X_i}$, since $a>\card{X_i}$ forces $Y=X_i$ and $[H:K]$ divides the size of an
$H$-orbit. Witnesses $K_i,Y_i$ of the largest admissible $a_i$ satisfy (i), as by \eqref{eq:star}
every $a$ is admissible, hence at most $a_i$, at $l$-almost every $i$.

(ii) With $K_i,Y_i$ from (i) for $\omega$, the projection $p_i$ of $H$ onto the quotient $B_i$ of
$\ab H$ by the image of $K_i$ is a surjection with kernel $K_i$ onto a finite abelian group in
$\mathcal U$ with $\card{B_i}\tendsto\omega\infty$. The abelian limit and the window of the proof of
\cref{lem:windows}, which use only such surjections, give $\chi$ with local heights at
$\omega$-almost every $i$, and an integer $a>1/\eta$ in (i) bounds $(\card{X_i}-\card{Y_i})/\card{X_i}$
by $\eta$. For $\theta$ choose a point $o$ in each $H$-orbit and for each $y$ some $r(y)\in H$ with
$r(y)o=y$, and put $\theta(y)=p_i(r(y))$; it is equivariant on $Y_i$ because the stabilizers of points
of $Y_i$ lie in $K_i=\ker p_i$.

(iii) An ultrafilter refining the proper filter satisfies \eqref{eq:star}, and the characters of (ii)
make $G$ locally indicable.
\end{proof}

\paragraph{The covering estimate.} For a division ring $E$, a group $H$ and a finite $H$-set $X$, the
ring homomorphism $E[H]\to E^{X\times X}$, $ag\mapsto aP_g$, of \cref{sec:defs} is the
\emph{permutation representation}; applied entrywise to $A\in\Mat mn{E[H]}$ and flattened, it gives
$\Mx XA$.

\begin{proposition}\label{prop:window-cover}
Let $E$ be a division ring, $H$ a group and $X$ a finite $H$-set, with all objects in arbitrary
universes.
\begin{enumerate}[label=(\roman*)]
\item Let $K\le H$, $T\subseteq K$ finite, $A\colon K\to\Mat mnE$, $\chi\colon K\to\Z$ a
homomorphism, $C$ a finite group, $b\colon\Z\to C$ a homomorphism and $e,f$ bijections as in
\cref{def:cyclic}, and let $X\times C$ be the $K$-set with $h(x,c)=(hx,b(\chi h)c)$. Then
$\rx X{\cyc A\chi b}=\card C\,\rx{X\times C}{\sgs TA}$.
\item Let $X\ne\varnothing$, $A\in\Mat mn{E[H]}$, $F=\{g^{-1}:g\in\supp A_{ij}\text{ for some }i,j\}$,
$\delta\in\R$, $B$ a finite group, $p\colon H\to B$ and $\chi\colon H\to\Z$ homomorphisms such that
$(p,\chi,F,\delta)$ has a local height, $Y\subseteq X$ an $H$-invariant subset and
$\theta\colon X\to B$ a map with $\theta(hy)=p(h)\theta(y)$ for all $h\in H$, $y\in Y$. Then for every
finite group $C$ and every homomorphism $b\colon\Z\to C$, with $X\times C$ as in (i) for $K=H$,
\[
\abs{\rx{X\times C}A-\rx XA}\le\frac1{1+\delta}\Bigl(\delta n+m\,\frac{\card X-\card Y}{\card X}\Bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) After the bijections $e,f$ both arrays carry at $((i,c),x),((j,c'),y)$ the sum of $A_g(i,j)$ over
the $g\in T$ with $gy=x$ and $b(\chi g)c'=c$, and $\card{X\times C}=\card C\card X$; for
$X=\varnothing$ both sides vanish.

(ii) Let $(S,U,\beta)$ be the local height, so $\delta\ge0$, put $Z=X\setminus Y$, and for $z\in B$
let $S_z$ and $U_z$ be the sets of $x\in Y$ with $\theta(x)z^{-1}$ in $S$, respectively $U$. Every
point of $Y$ lies in exactly $\card S$ of the $S_z$ and $\card U$ of the $U_z$, and by the invariance
of $Y$ and the equivariance of $\theta$, whenever $x\in S_z$ and $g\in\supp A_{ij}$ has $gy=x$, the
point $\theta(y)z^{-1}$ lies in $U$ and $\beta(\theta(y)z^{-1})=\beta(\theta(x)z^{-1})-\chi(g)$; so the
rows of $M=\Mx XA$ over $S_z$ vanish at the columns outside $U_z$. Covering $X$ by the $S_z$ and $\card S$
copies of $Z$, respectively the $U_z$ and $\card U$ copies of $Z$, \cref{lem:masked-window}(iii) gives $\card SR\le w+\card Sm\card Z$ and $w\le\card UR$
for $R=\rr_E(M)$ and $w$ the sum over $z$ of the dimensions of the row spans over $S_z$, and the same
for $M'=\Mx{X\times C}A$, its rank $R'$ and its sum $w'$ over the $S_z\times C$, with $\card C\card Z$
in place of $\card Z$. For fixed $z$ and $\gamma(x)=b(\beta(\theta(x)z^{-1}))$, the row $(i,x,c)$ of
$M'$ with $x\in S_z$ is the row $(i,x)$ of $M$ placed at the columns $(j,y,\gamma(y)\gamma(x)^{-1}c)$,
and the placements for different values of $\gamma(x)^{-1}c$ have disjoint supports, so $w'=\card C\,w$.
With $\card U\le(1+\delta)\card S$ this gives $R\le(1+\delta)R'/\card C+m\card Z$ and
$R'/\card C\le(1+\delta)R+m\card Z$, and dividing by $\card X$, with both normalized ranks at most $n$,
gives the assertion.
\end{proof}

\begin{proof}[Proof of \cref{thm:C}(i)]
Let $\omega$ be an ultrafilter on $I$ along which \eqref{eq:star} holds. We first claim that,
for division rings $E_i$ ($i\in I$) and $E$ and a ring homomorphism $c\colon E\to E_\omega$, all in
$\mathcal U$, and for the permutation representations $\psi_i\colon E_i[G]\to E_i^{X_i\times X_i}$, the rank $A\mapsto p(\Psi A)$ of \cref{lem:ultraproduct} is locally
cyclically invariant. As $p$ is faithful by \cref{lem:ultraproduct}(ii), \cref{prop:hughes}(ii) then
makes $\Psi$ injective and \cref{prop:hughes}(iii) makes this rank that of a Hughes-free pair for
$E[G]$ whose division ring lies in $\mathcal U$.

Let $H\le G$ be nontrivial and finitely generated, $\chi$ the character of \cref{lem:selection}(ii),
and $C,b,T,A,e,f$ as in \cref{def:cyclic}. Choose representatives $(A_{i,g}(j,k))_i$ of the
$c(A_g(j,k))$, $g\in T$, and let $A_i\colon H\to\Mat mn{E_i}$ have these entries at $g\in T$ and
vanish outside $T$. The entries of
$\cyc A\chi b$ and $\sgs TA$ are sums of monomials $A_g(j,k)g$ over subsets of $T$, so by
\cref{lem:ultraproduct}(iii), as in the proof of its part (iv), $\Psi(\cyc A\chi b)$ and
$\Psi(\sgs TA)$ are the images of the matrices over $\Pi$ with coordinates $\psi_i(\cyc{A_i}\chi b)$
and $\psi_i(\sgs T{A_i})$. By \cref{lem:ultraproduct}(ii) and \cref{prop:window-cover}(i),
\[
p(\Psi(\cyc A\chi b))=\card C\lim_\omega\rx{X_i\times C}{\sgs T{A_i}},\qquad
p(\Psi(\sgs TA))=\lim_\omega\rx{X_i}{\sgs T{A_i}},
\]
with $\sgs T{A_i}$ read over $E_i[H]$ and $X_i$, $X_i\times C$ as $H$-sets. Given $\varepsilon>0$ put
$\delta=\varepsilon/(2(n+1))$ and $\eta=\varepsilon/(2(m+1))$. The inverses of the support elements of
the entries of $\sgs T{A_i}$ lie in $F=\{g^{-1}:g\in T\}$, and a local height for $F$ is one for every
subset, so \cref{lem:selection}(ii) for $F,\delta,\eta$ and \cref{prop:window-cover}(ii) give
$\abs{\rx{X_i\times C}{\sgs T{A_i}}-\rx{X_i}{\sgs T{A_i}}}\le(\delta n+m\eta)/(1+\delta)<\varepsilon$ for
$\omega$-almost every $i$, so the two limits agree, which is \eqref{eq:I}.

Now take $E_i=E$ for all $i$ and $c(a)=[a]$, the class of the constant family. Then $\Psi(ag)$ is the
class of $(aP_g)_i$, so for $A$ over $E[G]$ the matrix $\Psi A$ is the image of $(\psi_i(A))_i$, whose
flattenings are the $\Mx{X_i}A$, and $p(\Psi A)=\lim_\omega\rx{X_i}A$. With the claim this gives a
Hughes-free pair $(D_\omega,\psi_\omega)$ for $E[G]$ with $D_\omega$ in $\mathcal U$ and
$\rx{X_i}A\tendsto\omega\rr_{D_\omega}(\psi_\omega A)$ for all $m,n$ and $A$.

By \cref{lem:selection}(iii) $G$ is locally indicable. Properness of $l$ gives an ultrafilter refining
$l$, along which \eqref{eq:star} holds, hence a Hughes-free pair in $\mathcal U$. Any two Hughes-free
pairs, in any universes, have equal row ranks and exactly one isomorphism over $E[G]$ by
\cref{prop:hughes}(vii). So $E[G]$ has a unique Hughes-free division ring in
$\mathcal U$, and for a Hughes-free pair $(D,\phi)$ with $D$ in any universe and every ultrafilter
$\omega$ refining $l$, $\rr_D(\phi A)=\rr_{D_\omega}(\psi_\omega A)=\lim_\omega\rx{X_i}A$. A bounded
real family that has the same limit along every ultrafilter refining $l$ converges to it along $l$.
\end{proof}

\begin{proof}[Proof of \cref{thm:C}(ii)]
Fix $\mathcal V$, $T$, $m$, $n$ and $\varepsilon$, and suppose that the assertion fails. Then the set $J$
of those $i$ for which some division ring $E$ in $\mathcal U$, Hughes-free pair $(D,\phi)$ for $E[G]$
with $D$ in $\mathcal V$ and $A\in\Mat mn{E[G]}$ with entries supported in $T$ satisfy
$\abs{\rx{X_i}A-\rr_D(\phi A)}>\varepsilon$ meets every member of $l$, so some ultrafilter $\omega$
refines $l$ and contains $J$. Choose such witnesses $(E_i,D_i,\phi_i,A_i)$ for $i\in J$, and those of
a fixed $j_0\in J$ for $i\notin J$. As \eqref{eq:star} holds along $\omega$, $G$ is locally
indicable by \cref{lem:selection}(iii). Let $E_\omega$ be the division ultraproduct of the $E_i$,
$c$ its identity and $A_\omega$ as in \cref{lem:ultraproduct}(iv).

With $F_i=E_i$, $Q_i=X_i$ and the permutation representations, the claim in the proof of (i) gives a
Hughes-free pair $(D_1,\psi_1)$ for $E_\omega[G]$ with
$\rr_{D_1}(\psi_1A_\omega)=\lim_\omega\rx{X_i}{A_i}$ by \cref{lem:ultraproduct}(iv). With $F_i=D_i$,
one-point sets $Q_i$ and $\psi'_i(x)=\phi_i(x)I_1$, the flattening of $\psi'_i(M)$ is $\phi_iM$, so by
\cref{lem:ultraproduct}(ii), (iii) the rank $A\mapsto p'(\Psi'A)$ takes at a cyclic expansion and at a
subgroup sum the $\omega$-limits of $\rr_{D_i}\circ\phi_i$ at the corresponding matrices of
representatives, chosen as in the claim. As each $\phi_i$ is Hughes-free, \cref{prop:hughes}(i) makes
these limits cyclically invariant along every surjection $H\to\Z$ of a nontrivial finitely generated
$H\le G$. As $p'$ is faithful, \cref{prop:hughes}(ii), (iii)
give a Hughes-free pair $(D_2,\psi_2)$ for $E_\omega[G]$, with $D_2$ in the least universe containing
$\mathcal U$ and $\mathcal V$, and $\rr_{D_2}(\psi_2A_\omega)=\lim_\omega\rr_{D_i}(\phi_iA_i)$ by
\cref{lem:ultraproduct}(iv). By \cref{prop:hughes}(vii) the two pairs have the same rank, so
$\rx{X_i}{A_i}-\rr_{D_i}(\phi_iA_i)\tendsto\omega0$, against the gap on $J\in\omega$.
\end{proof}

\begin{proof}[Proof of \cref{thm:C}(iii), (iv)]
Let every finitely generated subgroup of $G$ be separable, $H\le G$ finitely generated and $K\le H$ of
finite index. There is a normal subgroup $N$ of finite index in $G$ with $H\cap N\le K$: $K$ is
finitely generated by Schreier's theorem, hence separable, so for each representative $r\notin K$
of a coset of $K$ in $H$ some subgroup $L_r$ of finite index in $G$ contains $K$ and not $r$, and $N$
is the normal core of the intersection of the $L_r$.

(iii) Let $1\ne H\le G$ be finitely generated and $a\in\N$. For $a=0$ take $K=H$ and $Y=\varnothing$
at every $i$. For $a>0$ reduce a surjection $H\to\Z$ modulo $a$ and let $K$ be the kernel; then
$[H:K]=a$ and $[H,H]\le K$. Take $N$ as above. As $1-1/a<1$, for $l$-almost every $i$ the proportion of
$x\in X_i$ with $\Stab_G(x)\le N$ exceeds $1-1/a$; let $Y$ be the set of these $x$. It is $H$-invariant,
since $\Stab_G(hx)=h\Stab_G(x)h^{-1}\le hNh^{-1}=N$, and $\Stab_H(y)\le H\cap N\le K$ for $y\in Y$. If
$X_i=\varnothing$ the counting condition holds trivially; otherwise $\card Y>(1-1/a)\card{X_i}$ gives
$a(\card{X_i}-\card Y)<\card{X_i}$.

(iv) The point $gV_i$ of $G/V_i$ has stabilizer $gV_ig^{-1}$, which lies in a normal subgroup $N$ of
finite index whenever $V_i\le N$, hence for $l$-almost every $i$. So the proportion in (iii) for the
nonempty sets $G/V_i$ tends to $1$, and (iii) applies.
\end{proof}

Let $G$ be locally indicable with every finitely generated subgroup separable, $l$ a proper filter on
a set $I$ in the universe of $G$, and $V_i\le G$ ($i\in I$) subgroups of finite index such that for
every normal subgroup $N$ of finite index in $G$, $V_i\le N$ for $l$-almost every $i$. Then the
nonempty $G$-sets $G/V_i$ satisfy \eqref{eq:star} by \cref{thm:C}(iv), so they satisfy the
conclusions of \cref{thm:C}(i) and (ii). If $(Q_i,\pi_i)_{i\in I}$ is a finite quotient family of $G$
with all $Q_i$ in the universe of $G$ such that for every such $N$, $\ker\pi_i\le N$ for $l$-almost
every $i$, then the family is growing along $l$, so that \cref{cor:regular} applies to it. Indeed,
for $1\ne H\le G$ finitely generated, $a\in\N$ and the kernel $K$ of a surjection $H\to\Z/(a+1)$, the
first paragraph of the proof of \cref{thm:C}(iii), (iv) gives a normal subgroup $N$ of finite index
in $G$ with $H\cap N\le K$; then $H\cap\ker\pi_i\le K$ for $l$-almost every $i$, so $\Z/(a+1)$ is a
quotient of $\ab{\pi_i(H)}$.

Compared with the lemma of Chen reported after the proof of \cref{cor:regular}, \cref{thm:C} uses the
condition \eqref{eq:star} on subgroups, allows arbitrary division coefficients and, in (ii), varying
matrices. Jaikin-Zapirain asks whether normalized ranks along sofic approximations converge and are
independent of the approximation, and proves both for amenable quotients and, over subfields of $\C$,
for the approximation by bisets carrying a free action of a sofic group with finitely many orbits
\cite[Conjecture~2.4\,(1)--(2), p.~8; Theorem~7.1, p.~25; Theorem~10.1, p.~32]{JZ19}. For free groups
of finite rank, Yin states uniformity over all fields for independent random permutations and
convergence in growing characteristic for asymptotically free sequences of actions
\cite[lines~18--46]{Yin1134}, and a uniform comparison of two permutation models in large
characteristic, also for the coefficient rings $\Z/m$ and truncated discrete valuation rings with
length-normalized ranks \cite[lines~20--44]{Yin1137}; he also states finite $p$-group tests with
explicit finite bounds, uniform over coefficient rings with a Sylvester matrix rank, whose target is
the greatest extension of the coefficient rank, a greatest extension for finite direct products of
free groups \cite[lines~19--68]{Yin1125}, and, for a free group $F$ acting on a nonzero ring $S$ and
a Sylvester matrix rank on $S$ invariant under the action, an extension to $S\rtimes F$ dominating
every extension \cite[lines~15--26]{Yin679}.

\begin{corollary}\label{cor:greatest-limit}
Let $G$ be a group and $l$ a filter on a set $I$, with $G$ and $I$ in one universe $\mathcal U$.
\begin{enumerate}[label=(\roman*)]
\item A finite quotient family $(Q_i,\pi_i)_{i\in I}$ of $G$ with all $Q_i$ in $\mathcal U$ is growing
along $l$ if and only if the $G$-sets $Q_i$ with $g\cdot q=\pi_i(g)q$ satisfy \eqref{eq:star} along
$l$. If it is growing along $l$, then for every universe $\mathcal V$, every finite $T\subseteq G$, all
$m,n\in\N$ and every $\varepsilon>0$, for $l$-almost every $i$,
$\abs{\regr{Q_i}{\push{\pi_i}A}-\rr_D(\phi A)}\le\varepsilon$ for every division ring $E$ in
$\mathcal U$, every Hughes-free pair $(D,\phi)$ for $E[G]$ with $D$ in $\mathcal V$ and every
$A\in\Mat mn{E[G]}$ whose entries are supported in $T$.
\item If $l$ is proper and nonempty finite $G$-sets $X_i$ ($i\in I$) in $\mathcal U$ satisfy
\eqref{eq:star} along $l$, then the homomorphisms $G\to\Perm(X_i)$ given by the actions form a finite
quotient family growing along $l$.
\item Let $l$ be proper, $E$ a division ring in $\mathcal U$ and $(X_i)_{i\in I}$ nonempty finite
$G$-sets in $\mathcal U$ satisfying \eqref{eq:star} along $l$, and suppose that for every Hughes-free
pair $(D,\phi)$ for $E[G]$ with $D$ in $\mathcal U$, $s(B)\le\rr_D(\phi B)$ for every Sylvester
matrix rank $s$ on $E[G]$, all $m,n\in\N$ and $B\in\Mat mn{E[G]}$. Then for all $m,n\in\N$ and
$A\in\Mat mn{E[G]}$ there is $r\in\N$ with $\rx{X_i}A\tendsto lr$ such that $s(A)\le r$ for every
Sylvester matrix rank $s$ on $E[G]$, and $r$ is the least upper bound of the $\rx YA$ over all
nonempty finite $G$-sets $Y$ in $\mathcal U$ and of the $\regr{G/N}{\push{q_N}A}$ over all normal
subgroups $N$ of finite index in $G$, with quotient maps $q_N\colon G\to G/N$.
\item Let $(X_i)_{i\in I}$ be nonempty finite $G$-sets in $\mathcal U$ satisfying \eqref{eq:star}
along $l$ and $\mathcal V$ a universe such that the inequality of the hypothesis of (iii) holds for
every division ring $E$ in $\mathcal U$ and every Hughes-free pair $(D,\phi)$ for $E[G]$ with $D$ in
$\mathcal V$. Then for every finite
$T\subseteq G$, all $m,n\in\N$ and every $\varepsilon>0$, for $l$-almost every $i$,
$0\le\rr_D(\phi A)-\rx{X_i}A\le\varepsilon$ for every division ring $E$ in $\mathcal U$, every
Hughes-free pair $(D,\phi)$ for $E[G]$ with $D$ in $\mathcal V$ and every $A\in\Mat mn{E[G]}$ whose
entries are supported in $T$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) For $1\ne H\le G$ finitely generated every point stabilizer in $H$ of the $G$-set $Q_i$ is
$H\cap\ker\pi_i$. If the family is growing, the kernel $K$ of $H\to\ab{\pi_i(H)}$ and $Y=Q_i$ satisfy
the conditions of \eqref{eq:star}. Conversely, \eqref{eq:star} with $\max(2,a)$ in place of $a$ gives
$K$ and $Y$ with $Y\ne\varnothing$, as $Q_i\ne\varnothing$; then $H\cap\ker\pi_i\le K$, so the
abelian group $H/K$ of order at least $a$ is a quotient of $\ab{\pi_i(H)}$. As
$\rx{Q_i}A=\regr{Q_i}{\push{\pi_i}A}$ by the identity in the proof of \cref{cor:regular}, the second
assertion is \cref{thm:C}(ii) for the $G$-sets $Q_i$.

(ii) This is the converse in (i), with the kernel of the action of $H$ on $X_i$, which lies in
$\Stab_H(y)\le K$ for a point $y$ of $Y\ne\varnothing$, in place of $H\cap\ker\pi_i$.

(iii) Take $r=\rr_D(\phi A)$ for the Hughes-free pair of \cref{thm:C}(i). The hypothesis bounds by $r$
the Sylvester matrix ranks $B\mapsto\rx YB$ and $B\mapsto\regr{G/N}{\push{q_N}B}$ (\cref{sec:defs}),
and $r$ is the limit of values of both kinds: of the $\rx{X_i}A$, and by (ii) and \cref{cor:regular}(i)
of the $\regr{G/\ker P_i}{\push{q_i}A}$ for the actions $P_i\colon G\to\Perm(X_i)$ and the quotient
maps $q_i\colon G\to G/\ker P_i\cong P_i(G)$.

(iv) By \cref{thm:C}(ii), $\abs{\rx{X_i}A-\rr_D(\phi A)}\le\varepsilon$ on a set of indices chosen as
there, and the hypothesis applied to the Sylvester matrix rank $B\mapsto\rx{X_i}B$ gives
$\rx{X_i}A\le\rr_D(\phi A)$.
\end{proof}

The hypothesis on ranks in (iii) holds when $\chr E=p$ for a prime $p$ and $G$ has a finite quotient family
$(Q_k,\pi_k)_{k\in J}$, with $J$ and all $Q_k$ in $\mathcal U$, growing along a proper filter $l'$ on
$J$ with $\pi_k(G)$ a $p$-group for $l'$-almost every $k$, by \cref{thm:B}(ii); the hypothesis on ranks in (iii) and,
for every $\mathcal V$, that in (iv) hold when $G$ is RFRS, by \cref{thm:rfrs}(iii).
Avramidi, Okun and Schreve show, for a field $F$, a residually torsion-free nilpotent group $G$ and a
free cocompact $G$-complex $Y$, that the Betti numbers of $Y$ with coefficients in the skew field
$D_{FG}$ are the infimum over subgroups $H$ of finite index of $b_*(Y/H;F)/[G:H]$
\cite[Theorem~3.6, p.~20]{AOS24}.

\paragraph{Orbits and fixed points.} For a finite $G$-set $X$ and $g\in G$ let $\orb Xg$ be the
number of $\langle g\rangle$-orbits in $X$ and $\fixc Xg$ the number of fixed points of $g$, with the
quotients $\orb Xg/\card X$ and $\fixc Xg/\card X$ read as $0$ for $X=\varnothing$, and for a division
ring $E$ let $[g-1]\in\Mat11{E[G]}$ have the entry $g-1$. For every $E$, $X$ and $g$, in arbitrary
universes, and every $k\in\N$,
\[
\rx X{[g-1]}\le1-\frac{\orb Xg}{\card X},\quad\text{with equality if }X\ne\varnothing,\qquad
\frac{\orb Xg}{\card X}\le\sum_{d=1}^k\frac{\fixc X{g^d}}{d\,\card X}+\frac1{k+1}.
\]
Indeed, for $X=\varnothing$ the first right side is $1$; otherwise $\Mx X{[g-1]}=P_g-I$, and the
columns $v$ with $(P_g-I)v=0$ are those constant on the $\langle g\rangle$-orbits, so
$\rr_E(P_g-I)=\card X-\orb Xg$. An orbit of size $d\le k$ consists of $d$ points fixed by $g^d$ and
contributes at least $1$ to $\sum_{d\le k}\fixc X{g^d}/d$, and at most $\card X/(k+1)$ orbits have size at least
$k+1$. Consequently, if $G$, $E$, a set $I$ and finite $G$-sets $X_i$ ($i\in I$) lie in one universe,
$l$ is a filter on $I$, $1\ne g\in G$, $\phi\colon E[G]\to D$ is an injective ring homomorphism to a
division ring in any universe and $\rx{X_i}{[g-1]}\tendsto l\rr_D(\phi[g-1])$, then
$\orb{X_i}g/\card{X_i}\tendsto l0$ and $\fixc{X_i}g/\card{X_i}\tendsto l0$: here
$\rr_D(\phi[g-1])=1$, as $\phi(g-1)\ne0$, and $\fixc Xg\le\orb Xg$.

For nonempty finite $G$-sets $X_i$ satisfying
\eqref{eq:star} along a proper filter $l$ on $I$, with $G$, $I$ and all $X_i$ in one universe,
$\orb{X_i}g/\card{X_i}\tendsto l0$ and $\fixc{X_i}g/\card{X_i}\tendsto l0$ for every $g\ne1$, and
$\card{X_i}\tendsto l\infty$ if $G$ is nontrivial. Indeed, \cref{thm:C}(i) with $E$ a copy of $\Q$ in
that universe gives a Hughes-free, hence injective, pair $(D,\phi)$ with
$\rx{X_i}{[g-1]}\tendsto l\rr_D(\phi[g-1])$, so the preceding paragraph applies, and
$\orb{X_i}g\ge1$ gives $1/\card{X_i}\le\orb{X_i}g/\card{X_i}$.

\section{Greatestness for RFRS groups}\label{sec:rfrs}


Throughout this section $R=E*G$ is a crossed product of a division ring $E$ by a group $G$ in the
notation of \cref{sec:defs}; on $E[G]$, $u_g=g$. For a Hughes-free pair $(D,\phi)$ we abbreviate $d_\phi(A)=\rr_D(\phi A)$. For a matrix $A$
over $R$ let $S(A)$ be the union of the supports of its entries and $b$ its number of columns.
Sylvester matrix ranks on a ring are ordered pointwise on all matrices. A Sylvester matrix rank $s$
is \emph{maximal} if every Sylvester matrix rank $t$ with $s\le t$ equals $s$, and \emph{greatest}
if $t\le s$ for every Sylvester matrix rank $t$. For a finite $G$-set $X$ let $\mathcal T_s(X)$ be
the assertion $s(\Tx XA)=\card X\,s(A)$ for all $m,n\in\N$ and $A\in\Mat mnR$; evaluating after
bijections from initial segments, $\mathcal T_s(X)$ gives $s(\Tx XM)=\card X\,s(M)$ for every matrix
$M$ over $R$ with finite sets of rows and columns. For $X\ne\varnothing$ let $s_X(A)=s(\Tx XA)/\card X$, a Sylvester matrix
rank by \cref{lem:crossed-twist}(ii).

\paragraph{Maximal ranks.}
On every ring every Sylvester matrix rank $s_0$ lies below a maximal one. A rank is at most $b$ at
$A$, as $A=AI_b$, so on a nonempty chain $c$ the supremum
$\bar s(A)=\sup_{t\in c}t(A)$ exists; the values at $0$ and $I_1$ and the laws of \cref{def:sylvester}
bounding a rank from above pass to $\bar s$ term by term, and those bounding it from below because
any $t,t'\in c$ lie below one $v\in c$. Zorn's lemma in the set of ranks $t\ge s_0$, with $s_0$
bounding the empty chain, gives $s\ge s_0$ maximal there, hence maximal.

\paragraph{A cyclic shift.}
Let $n\ge1$, represent the residues of $\Z/n$ by $0,\dots,n-1$, let $a\in\Z$ and
$\binom aq=a(a-1)\cdots(a-q+1)/q!$ for $q\in\N$. Let $B$, $U(a)$ and $P(a)$ be the integer matrices
with rows and columns $\Z/n$ and entries
\[
B_{jk}=\binom kj,\qquad U(a)_{ji}=\begin{cases}\binom a{j-i}&i\le j,\\0&i>j,\end{cases}\qquad
P(a)_{jk}=\ind{k+a\equiv j\bmod n}.
\]
Then $\det B=1$, so that $BB^{-1}=I$ for an integer matrix $B^{-1}$; $U(a)_{jj}=1$ and $U(a)_{ji}=0$ for
$i>j$; the set $W_n(a)$ of the $k$ with $k+a\notin[0,n)$ has at most $\abs a$ elements; and
$(BP(a))_{jk}=(U(a)B)_{jk}$ for all $j$ and all $k\notin W_n(a)$. Indeed, in the order $0,\dots,n-1$
the matrix $B$ is upper unitriangular, as $\binom kj=0$ for $k<j$, and $\binom a0=1$. For $a\ge0$ the
set $W_n(a)$ lies among the last $\min(n,a)$ residues and for $a<0$ among the first $\min(n,-a)$. For
$k\notin W_n(a)$ the representative of $k+a$ is $k+a$ itself, so $(BP(a))_{jk}=\binom{k+a}j$, while
$(U(a)B)_{jk}=\sum_{i=0}^j\binom a{j-i}\binom ki$, the terms with $i>j$ being zero; the two agree by
the Vandermonde identity $\binom{k+a}j=\sum_{i=0}^j\binom ki\binom a{j-i}$, which holds for all
integers $a$ since both sides are polynomials in $a$ that agree for $a\in\N$.

Jaikin-Zapirain and L\'opez-\'Alvarez show that the natural extension of a Sylvester matrix rank
on a regular ring to polynomial matrices is invariant under the translation $t\mapsto t+1$, and that
von Neumann ranks do not increase under the projection $\C[H\times\Z]\to\C[H]$
\cite[Lemmas~7.6 and~7.7, p.~38]{JLA20}.

\begin{lemma}\label{lem:rfrs-shift}
Let $Z$ be a finite set, $f\colon G\to\Perm(Z)$ any map, $n\ge1$, $s$ a Sylvester matrix rank on
$R$, $A$ a matrix over $R$ with finite sets of rows and columns and $S\subseteq G$ a finite set
containing $S(A)$.
\begin{enumerate}[label=(\roman*)]
\item For a function $c\colon G\times Z\to\Z$ and the permutations $F(g)(z,k)=(f(g)z,k+c(g,z))$ of
$Z\times\Z/n$,
\begin{equation*}\label{eq:rfrs-shift1}\tag{1}
n\,s(T^fA)\le s(T^FA)+b\sum_{z\in Z}\sum_{g\in S}\abs{c(g,z)}.
\end{equation*}
\item For $r\in\N$, functions $c_0,\dots,c_{r-1}\colon G\times Z\to\Z$ and the permutations
$F_r(g)(z,v)=(f(g)z,(v_j+c_j(g,z))_{j<r})$ of $Z\times(\Z/n)^r$,
\begin{equation*}\label{eq:rfrs-shift}\tag{2}
n^{r+1}s(T^fA)\le n\,s(T^{F_r}A)+b\,n^r\sum_{j<r}\sum_{z\in Z}\sum_{g\in S}\abs{c_j(g,z)}.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\iota$ and $\kappa$ be the sets of rows and columns of $A$. For finite sets $Y,Y'$ and integer
matrices $Q_g\in\Z^{Y\times Y'}$, $g\in G$, let $B_Q(A)$ be the matrix with rows $\iota\times Y$,
columns $\kappa\times Y'$ and entries
\[
B_Q(A)_{(i,y),(j,y')}=\sum_gQ_g(y,y')\,A_{ij}(g)\,u_g ,
\]
the integers acting through $\Z\to R$. With $P_\sigma(x,y)=\ind{\sigma y=x}$ and $P_g=P_{f(g)}$,
$B_P(A)=T^fA$. Expanding the sums, as integers are central in $R$, $B_Q(A)$ depends only on the
$Q_g$ with $g\in S(A)$, $B_{Q-Q'}(A)=B_Q(A)-B_{Q'}(A)$, and $(I_\iota\otimes W)B_Q(A)=B_{WQ}(A)$ and
$B_Q(A)(I_\kappa\otimes V)=B_{QV}(A)$ for integer matrices $W\in\Z^{Z'\times Y}$ and
$V\in\Z^{Y'\times Z'}$, where $I_\iota\otimes W$ has the entry $\ind{i=i'}W_{zy}$ at $((i,z),(i',y))$
and $(WQ)_g=WQ_g$.

(i) $F(g)$ is a permutation with inverse $(z,k)\mapsto(f(g)^{-1}z,k-c(g,f(g)^{-1}z))$. Let $\hat B$
and $\hat B'$ be the integer matrices on $Z\times\Z/n$ with diagonal blocks $B$ and $B^{-1}$ and
zero blocks off the diagonal of $Z$, so $\hat B\hat B'=I$, and let $U_g$ have the block
$\ind{f(g)z=z'}\,U(c(g,z))$ at $(z',z)$. As $U(c)$ is lower unitriangular, with the coordinate in
$\Z/n$ moved to the front and the residues ordered as $n-1,\dots,0$ the matrix $B_U(A)$ is block upper
triangular with $n$ diagonal blocks $B_P(A)$; the triangular law of \cref{def:sylvester} and
induction on the number of blocks give $n\,s(T^fA)=n\,s(B_P(A))\le s(B_U(A))$. The $(z',z)$ blocks of
$\hat BP_{F(g)}$ and $U_g\hat B$ vanish unless $z'=f(g)z$, where they are $BP(c(g,z))$ and
$U(c(g,z))B$. Hence, by the cyclic shift, $\Delta_g=\hat BP_{F(g)}-U_g\hat B$ vanishes outside the
columns
\[
J=\bigcup_{z\in Z,\ g\in S}\{z\}\times W_n(c(g,z)),\qquad
\card J\le\sum_{z\in Z}\sum_{g\in S}\abs{c(g,z)},
\]
for $g\in S$, and we may put $\Delta_g=0$ for $g\notin S$. Let
$M=B_{\hat BP_F\hat B'}(A)=(I\otimes\hat B)\,T^FA\,(I\otimes\hat B')$, so $s(M)\le s(T^FA)$, and
$M'=B_{U\hat B\hat B'}(A)=B_U(A)$. Then $M-M'=B_\Delta(A)(I\otimes\hat B')$, and $B_\Delta(A)$ vanishes
outside the columns $\kappa\times J$; a matrix vanishing outside a set $J'$ of columns is its
restriction to $J'$ followed by the insertion of these coordinates, so its rank is at most
$\card{J'}$, and $s(M-M')\le s(B_\Delta(A))\le b\card J$. Finally the rank of a sum is at most the sum
of the ranks, as the sum factors through the block sum, and $s(-X)\le s(X)$ by multiplication with
$-I$; so $M'=M+(-(M-M'))$ gives $n\,s(T^fA)\le s(M')\le s(M)+s(M-M')$, which is \eqref{eq:rfrs-shift1}.

(ii) If $f'\colon G\to\Perm(X')$ is a map and $e\colon X'\to X$ a bijection of finite sets with
$e(f'(g)x)=f(g)e(x)$ for all $g$ and $x$, reindexing by $e$ carries $T^{f'}A$ to $T^fA$, so
$s(T^{f'}A)=s(T^fA)$.
For $r=0$ the projection $Z\times(\Z/n)^0\to Z$ intertwines $F_0$ with $f$, and
\eqref{eq:rfrs-shift} reads $n\,s(T^fA)\le n\,s(T^fA)$. Assume \eqref{eq:rfrs-shift} for $r$ and
multiply it by $n$. By (i) for the base $Z\times(\Z/n)^r$, the map $F_r$ and the function
$((z,v),g)\mapsto c_r(g,z)$, whose sum over $Z\times(\Z/n)^r$ repeats every term $n^r$ times,
\[
n\,s(T^{F_r}A)\le s(T^{F'}A)+b\,n^r\sum_{z\in Z}\sum_{g\in S}\abs{c_r(g,z)},
\]
where $F'$ acts on $(Z\times(\Z/n)^r)\times\Z/n$. Appending the last coordinate is a bijection onto
$Z\times(\Z/n)^{r+1}$ intertwining $F'$ with $F_{r+1}$, so $s(T^{F'}A)=s(T^{F_{r+1}}A)$, and
substitution gives \eqref{eq:rfrs-shift} for $r+1$.
\end{proof}

\begin{lemma}\label{lem:rfrs-product}
Let $X,Y$ be finite sets, $\rho\colon G\to\Perm(X)$ a homomorphism, $H\le G$ and $f\colon
G\to\Perm(Y)$ a map with $f(gh)=f(g)f(h)$ for all $g,h\in H$, such that $f(h)=1$ for every $h\in H$
fixing a point of $X$. Then for every Sylvester matrix rank $s$ on $R$ and every matrix $A$ over $R$
with finite sets of rows and columns and all entries in $R_H$,
\begin{equation*}\label{eq:rfrs-product}\tag{3}
s(T^{f\times\rho}A)=\card Y\,s(\Tx XA).
\end{equation*}
\end{lemma}

\begin{proof}
Multiplicativity on $H$ gives $f(1)=1$ and $f(h^{-1})=f(h)^{-1}$ for $h\in H$. Choose for each
$x\in X$ an $a_x\in H$ carrying $x$ to a point $x_0$ of its $H$-orbit fixed once for the orbit. For
$h\in H$ the element $a_{hx}ha_x^{-1}$ fixes $x_0$, so $f(a_{hx})f(h)=f(a_x)$, and
$e(y,x)=(f(a_x)y,x)$ satisfies $e((f\times\rho)(h)(y,x))=(1\times\rho)(h)\,e(y,x)$. As only the $g$
in the supports of the entries occur, $T^{f\times\rho}A$ is $T^{1\times\rho}A$ after the reindexing
by $e$, which is the block sum of $\card Y$ copies of $\Tx XA$ with the index in $Y$ moved last, and
the block sum law gives \eqref{eq:rfrs-product}.
\end{proof}

\paragraph{Character kernels.}
A \emph{character} of a subgroup $K\le G$ is a homomorphism $K\to\Z$. For $N\in\N$ let
\[
K(N)=\{g\in K:\ N\mid\lambda(g)\text{ for every character }\lambda\text{ of }K\}.
\]

\begin{lemma}\label{lem:rfrs-kernel}
Let $K\le G$ be a subgroup and $N\in\N$.
\begin{enumerate}[label=(\roman*)]
\item $K(N)$ is a subgroup of $G$ contained in $K$, normal in $G$ if $K$ is, and $K(M)\le K(N)$ for
every $M\in\N$ with $N\mid M$.
\item If $K$ is finitely generated, there are characters $\lambda_0,\dots,\lambda_{r-1}$ of $K$
spanning the $\Z$-module of all characters, and an element $g\in K$ with $N\mid\lambda_j(g)$ for all
$j<r$ lies in $K(N)$.
\item If $K$ is finitely generated, $L\le K$ is a normal subgroup of $G$ and every $g\in K$ with
$g^a\in[K,K]$ for some integer $a>0$ lies in $L$, then $K(e)\le L$ for every $e\in\N$ with $x^e\in L$
for all $x\in K$, and, with $[K:L]\in\N$ the index of $L$ in $K$, taken to be $0$ if it is infinite,
\begin{equation*}\label{eq:rfrs-kernel}\tag{4}
K([K:L])\le L .
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Divisibility by $N$ is preserved by sums and negatives; normality holds as a character of a
normal $K$ composed with a conjugation of $K$ is a character, and the inclusion is transitivity of
divisibility.

(ii) Evaluation on a finite generating set $T$ of $K$ embeds the module of characters into $\Z^T$,
so it is finitely generated, as $\Z$ is Noetherian, and divisibility passes to integral combinations
of the $\lambda_j$.

(iii) Let $\eta\colon K\to B_K$ be the map to the quotient $B_K$ of $\ab K$ by its torsion, a finitely
generated torsion-free, hence free, $\Z$-module. If $\eta(k)=0$, then $k^a\in[K,K]$ for some integer
$a>0$, so $\ker\eta\le L$. For $g\in K(e)$ the coordinates of $\eta(g)$ in a basis of $B_K$ are values
of characters at $g$, so $\eta(g)=ey$ for some $y\in B_K$, with $y=0$ if $e=0$; for a lift $x\in K$
of $y$, $x^e\in L$ and $g(x^e)^{-1}\in\ker\eta\le L$, so $g\in L$. For \eqref{eq:rfrs-kernel} take
$e=[K:L]$: as $L$ is normal in $K$, $x^{[K:L]}\in L$ if the index is finite, and $x^0=1$.
\end{proof}

Agol observes after his definition that subgroups of RFRS groups are RFRS \cite[p.~2]{Agol08}.

\begin{lemma}\label{lem:rfrs-chain}
\begin{enumerate}[label=(\roman*)]
\item Every subgroup of an RFRS group is RFRS.
\item Let $G$ be a finitely generated group and $G=K_0\ge K_1\ge\cdots$ subgroups, each normal and of
finite index in $G$, with $\bigcap_iK_i=1$ and \eqref{eq:R}, and let $H\ne1$ be a subgroup of $G$. Then
there are $i\in\N$ with $H\le K_i$, a homomorphism $\lambda\colon K_i\to\Z$, an integer $d\ne0$ and a
surjective homomorphism $\chi\colon H\to\Z$ with $\lambda(h)=d\,\chi(h)$ for all $h\in H$.
\item Every RFRS group is locally indicable.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For a chain $(K_i)$ of $G$ and $H\le G$, $(K_i\cap H)$ is a chain of $H$: if $g\in K_i\cap H$
and $g^a\in[K_i\cap H,K_i\cap H]$ with $a>0$, then $g^a\in[K_i,K_i]$, so $g\in K_{i+1}\cap H$, and
the other conditions pass to intersections with $H$.

(ii) Let $i+1$ be the least index with $H\not\le K_{i+1}$, which exists as $H\ne1=\bigcap_iK_i$ and
$K_0=G$; $K_i$ is finitely generated, of finite index in $G$. If every
character of $K_i$ vanished on $H$, then $H\le K_i([K_i:K_{i+1}])\le K_{i+1}$ by \eqref{eq:rfrs-kernel}
for $K=K_i$ and $L=K_{i+1}$, whose hypothesis is \eqref{eq:R}. So some character $\lambda$ of $K_i$
does not vanish on $H$, and $\lambda(H)=d\Z$ for an integer $d\ne0$. Then $\chi(h)=\lambda(h)/d$ is a
homomorphism $H\to\Z$, onto as $d\in\lambda(H)$.

(iii) Let $H\le G$ be nontrivial and finitely generated. By (i) $H$ is RFRS; (ii) for the group $H$,
a chain of $H$ and the subgroup $H$ itself gives a surjection $H\to\Z$.
\end{proof}

\paragraph{An action above a coset space.}
Let $K\le G$ be a subgroup of finite index, $a_x\in G$ a representative of $x\in G/K$, fixed once for this section, and
$\lambda_0,\dots,\lambda_{r-1}$ characters of $K$. Put $w(g,x)=a_{gx}^{-1}ga_x$, an element of $K$ as
$ga_xK=a_{gx}K$, and $c_j(g,x)=\lambda_j(w(g,x))$. Cancellation gives $w(gh,x)=w(g,hx)\,w(h,x)$ and
$w(1,x)=1$, so $c_j(gh,x)=c_j(g,hx)+c_j(h,x)$, $c_j(1,x)=0$, and for $n\ge1$
\begin{equation*}\label{eq:rfrs-action}
g\cdot(x,v)=\bigl(gx,\ (v_j+c_j(g,x)\bmod n)_{j<r}\bigr)
\end{equation*}
is an action of $G$ on $X_n=(G/K)\times(\Z/n)^r$. If $K$ is normal, every $g\in K(n)$ acts trivially:
$gx=x$, and $w(g,x)=a_x^{-1}ga_x\in K(n)$ by normality of $K(n)$ (\cref{lem:rfrs-kernel}(i)), so $n\mid c_j(g,x)$. If moreover the
$\lambda_j$ span the characters of $K$, an element $g$ fixing a point $(x,v)$ satisfies $gx=x$ and
$n\mid\lambda_j(w(g,x))$ for all $j$, so $w(g,x)\in K(n)$ by \cref{lem:rfrs-kernel}(ii), and
$g=a_xw(g,x)a_x^{-1}\in K(n)$. Thus every stabilizer of the action is then $K(n)$.

\paragraph{Eventual rank laws.}
Let $\omega$ be an ultrafilter on a set $I$ and, for $i\in I$, let $t_i$ assign a real number to every
matrix over a ring $R$, with $0\le t_i(A)\le b$ for every $A$ with $b$ columns. Suppose that for all
matrices $A,B,C$ of fitting shapes each of $t_i(0)=0$, $t_i(I_1)=1$, $t_i(AB)\le t_i(A)$, $t_i(AB)\le
t_i(B)$, $t_i(A\oplus B)=t_i(A)+t_i(B)$ and $t_i(A)+t_i(B)\le
t_i\left(\begin{smallmatrix}A&C\\0&B\end{smallmatrix}\right)$ holds for $\omega$-almost every $i$, the
set of these $i$ depending on the instance. Then there is a Sylvester matrix rank $r$ on $R$ with
$t_i(A)\tendsto\omega r(A)$ for every matrix $A$. Indeed, $[0,b]$ is compact, so $t_i(A)$ has a limit
$r(A)$ along $\omega$; each law for fixed matrices is a closed condition holding on a member of
$\omega$, so it passes to the limits.

\begin{proposition}\label{prop:rfrs-transfer}
Let $s$ be a Sylvester matrix rank on $R$ and $K\le G$ a subgroup of finite index with
$\mathcal T_s(G/K)$.
\begin{enumerate}[label=(\roman*)]
\item For characters $\lambda_0,\dots,\lambda_{r-1}$ of $K$, the $G$-sets $X_n$ of the action above a coset space and
$M(A)=\sum_{j<r}\sum_{x\in G/K}\sum_{g\in S(A)}\abs{c_j(g,x)}$, every $n\ge1$, all $m,b\in\N$ and every
$A\in\Mat mbR$,
\begin{equation*}\label{eq:rfrs-lower}\tag{5}
s(A)-b\,M(A)/(n\,[G:K])\le s_{X_n}(A).
\end{equation*}
\item If $K$ is normal and finitely generated and $s$ is maximal, then $\mathcal T_s(Y)$ holds for every
$N\ge1$ and every finite $G$-set $Y$ on which every element of $K(N)$ acts trivially.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $q=\card{G/K}\ge1$ and apply \cref{lem:rfrs-shift}(ii) with $Z=G/K$, $f$ the action on cosets,
the functions $c_j$ of the action above a coset space and $S=S(A)$. Then $F_r$ is the action on $X_n$, and
$\mathcal T_s(G/K)$ gives $s(T^fA)=q\,s(A)$, so $n^{r+1}q\,s(A)\le n\,s(\Tx{X_n}A)+b\,n^rM(A)$;
dividing by $n^{r+1}q=n\card{X_n}$ gives \eqref{eq:rfrs-lower}.

(ii) The proof passes from $s$ to the twists $t_i=s_{X_{n_i}}$ along a fixed modulus sequence, from
these to an ultralimit $u\ge s$, which equals $s$ by maximality, and then obtains $\mathcal T_s(Y)$
from the product identity of \cref{lem:rfrs-product} for the $t_i$ and the fixed $Y$. With characters
spanning those of $K$, $n_i=N(i+1)$ and an ultrafilter $\omega$ on $\N$ containing the complements of
the finite sets, the eventual rank laws give $u$ with $t_i(A)\tendsto\omega u(A)$ for all $A$, and
\eqref{eq:rfrs-lower} gives $u\ge s$. An element fixing a point of $X_{n_i}$ lies in $K(n_i)\le
K(N)$ and so acts trivially on $Y$; \cref{lem:rfrs-product} with $H=G$, the actions $\rho_Y$ on $Y$
and $\rho$ on $X_{n_i}$, and \cref{lem:crossed-twist}(iii), by which $\Tx{X_{n_i}}(\Tx YA)$ is
$T^{\rho_Y\times\rho}A$ after reindexing, give $t_i(\Tx YA)=\card Y\,t_i(A)$, with $\Tx YA$ evaluated
after a fixed bijection from initial segments; in the limit $s(\Tx YA)=\card Y\,s(A)$.
\end{proof}

\begin{proposition}\label{prop:rfrs-local}\label{lem:rfrs-recognition}
In (i) to (iii) let $s$ be a maximal Sylvester matrix rank on $R$.
\begin{enumerate}[label=(\roman*)]
\item If $G$ is finitely generated and $G=K_0\ge K_1\ge\cdots$ are subgroups, each normal and of finite
index in $G$, satisfying \eqref{eq:R}, then $\mathcal T_s(G/K_i)$ holds for every $i\in\N$.
\item Let $K\le G$ be normal, finitely generated and of finite index with $\mathcal T_s(G/K)$, $H\le K$,
$\lambda\colon K\to\Z$ and $\chi\colon H\to\Z$ homomorphisms and $d\ne0$ an integer with
$\lambda(h)=d\,\chi(h)$ for all $h\in H$. Then $s$ is cyclically invariant in the sense of $(I_*)$
along $\chi$.
\item If $G$ is finitely generated and RFRS, then $s$ is locally cyclically invariant in the sense of
$(I_*)$.
\item If $G$ is finitely generated and RFRS, $R$ lies in a universe $w$ and $s_0$ is a Sylvester matrix
rank on $R$, then $R$ has a Hughes-free pair with division ring in the universe $w$, and
$s_0(A)\le\rr_D(\psi A)$ for every Hughes-free pair $(D,\psi)$ for $R$ with $D$ in any universe, all
$m,n\in\N$ and $A\in\Mat mnR$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $\mathcal T_s(G/K_0)$ holds as $G/K_0$ is a point. If $\mathcal T_s(G/K_i)$ holds, then $K_i$ is
finitely generated, as it has finite index in $G$, $N=[K_i:K_{i+1}]\ge1$, $K_i(N)\le K_{i+1}$ by
\eqref{eq:rfrs-kernel}, and $K_{i+1}$ fixes every coset of $K_{i+1}$;
so \cref{prop:rfrs-transfer}(ii) with $Y=G/K_{i+1}$ gives $\mathcal T_s(G/K_{i+1})$.

(ii) Fix $N\ge1$, $m,n\in\N$ and $A\in\Mat mn{R_H}$, choose characters spanning those of $K$ and let
$X=X_{\abs dN}$. Every element of $K(\abs dN)$ acts trivially on $X$, so $\mathcal T_s(X)$ holds by
\cref{prop:rfrs-transfer}(ii) with $Y=X$. An $h\in H$ fixing a point of $X$ lies in $K(\abs dN)$, so
$\abs dN\mid\lambda(h)=d\,\chi(h)$, $N\mid\chi(h)$ and $c_{\chi,N}(h)$ is the identity. As
$c_{\chi,N}$ is multiplicative on $H$, \cref{lem:rfrs-product} for $c_{\chi,N}$ on $\Z/N$ and the
action $\rho$ on $X$, \cref{lem:crossed-twist}(iii), by which $\Tx X(T_{\chi,N}A)$ is
$T^{c_{\chi,N}\times\rho}A$ after reindexing, and $\mathcal T_s(X)$ at $T_{\chi,N}A$ and at $A$ give
\[
\card X\,s(T_{\chi,N}A)=s(\Tx X(T_{\chi,N}A))=N\,s(\Tx XA)=N\card X\,s(A).
\]
Cancelling $\card X>0$ gives $s(T_{\chi,N}A)=N\,s(A)$.

(iii) Let $(K_i)$ be a chain for $G$ and $H\le G$ nontrivial and finitely generated.
\Cref{lem:rfrs-chain}(ii) gives $i$, $\lambda$, $d$ and a surjective $\chi\colon H\to\Z$ as in (ii), chosen
before $N$ and $A$. By (i), $\mathcal T_s(G/K_i)$ holds, $K_i$ is finitely generated, and (ii) applies.

(iv) By the maximal ranks paragraph there is a maximal Sylvester matrix rank $s\ge s_0$, locally
cyclically invariant in the sense of $(I_*)$ by (iii). \Cref{prop:hughes}(v) for $s$ gives the pair in
the universe $w$ and $s_0(A)\le s(A)=\rr_D(\psi A)$ for every pair.
\end{proof}

\begin{proposition}\label{prop:rfrs-majorant}
Let $G$ be a group all of whose finitely generated subgroups are RFRS, $R=E*G$ in a universe $w$ and $s_0$ a Sylvester matrix rank on $R$. There is a Sylvester
matrix rank $r\ge s_0$ on $R$ that is locally cyclically invariant in the sense of $(I_*)$.
Consequently $R$ has a Hughes-free pair with division ring in the universe $w$, and
$s_0(A)\le\rr_D(\phi A)$ for every Hughes-free pair $(D,\phi)$ for $R$ with $D$ in any universe, all
$m,n\in\N$ and $A\in\Mat mnR$.
\end{proposition}

\begin{proof}
For finitely generated $H\le G$, $H$ is RFRS and \cref{prop:rfrs-local}(iv), applied to $s_0$ on
$R_H$, gives a Hughes-free pair $(D_H,\psi_H)$ for $R_H$; $\rho_H(A')=\rr_{D_H}(\psi_HA')$ is a
Sylvester matrix rank on $R_H$ with $s_0\le\rho_H$, cyclically invariant in the sense of $(I_*)$
along every surjection onto $\Z$ of every finitely generated subgroup of $H$, by
\cref{prop:hughes}(i). Let $\omega$ be an ultrafilter on the finite subsets of $G$ containing every
set $\{F:F\supseteq F_0\}$, $H_F=\langle F\rangle$, and $t_F(A)=\rho_{H_F}(A')$ if all entries of $A$ lie in $R_{H_F}$, with $A'$
the same matrix over $R_{H_F}$, and $t_F(A)=0$ otherwise. As any finitely many matrices lie over
$R_{H_F}$ for $\omega$-almost every $F$ and $R_{H_F}\to R$ is a ring homomorphism, the eventual rank laws give a Sylvester matrix rank $r\ge s_0$ with
$t_F(A)\tendsto\omega r(A)$ for all $A$. For nontrivial finitely generated $K\le G$ with a
surjection $\chi\colon K\to\Z$ (\cref{lem:rfrs-chain}(iii)), $N\ge1$ and $A$ over $R_K$, for
$\omega$-almost every $F$ we have $K\le H_F$, the translation $c_{\chi,N}$ of $H_F$ is that of $G$
restricted, and by \cref{lem:crossed-twist}(iv) the twist $T_{\chi,N}A'$ formed in $R_{H_F}$ is
$T_{\chi,N}A$, evaluated after a fixed bijection from initial segments; so $t_F(T_{\chi,N}A)=N\,t_F(A)$
by the cyclic invariance of $\rho_{H_F}$. In the limit $r(T_{\chi,N}A)=N\,r(A)$, so $r$ is locally
cyclically invariant, and \cref{prop:hughes}(v) gives the pair in the universe $w$ and
$s_0(A)\le r(A)=\rr_D(\phi A)$ for every Hughes-free pair $(D,\phi)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:rfrs}]
(i) A Sylvester matrix rank on $R$ gives a Hughes-free pair in the universe of $R$ by
\cref{prop:rfrs-majorant}. Conversely, for a ring homomorphism $\phi$ from $R$ to a division ring $D$,
$A\mapsto\rr_D(\phi A)$ is a Sylvester matrix rank on $R$, as $\rr_D$ is one on $D$ (\cref{sec:defs}).

(ii) The first bound is \cref{prop:rfrs-majorant} with $s_0=s$, and the second is the first for the
Sylvester matrix rank $A\mapsto\rr_L(\theta A)$, for every ring homomorphism $\theta\colon R\to L$
to a division ring. For every Sylvester matrix rank $v$ on $R$ and $e\in\Mat nnR$ with $e^2=e$ we
have $v(e)+v(I_n-e)=n$, the complement argument: if $XY=0$ with inner size $n$, then
$\left(\begin{smallmatrix}I_n\\X\end{smallmatrix}\right)(Y\ \ I_n)=
\left(\begin{smallmatrix}Y&I_n\\0&X\end{smallmatrix}\right)$, so the triangular and product laws
and the width bound give $v(Y)+v(X)\le n$; apply this to $e(I_n-e)=0$, and subadditivity gives
$n\le v(e)+v(I_n-e)$. For $v=s$ and $v=d_\phi$ the first bound forces $s(e)=d_\phi(e)$. The twist
bound is the first bound for $s_X$ if $X\ne\varnothing$ and the width bound if $X=\varnothing$. For
a second pair $(D',\phi')$ the second bound, applied both ways, gives $\rr_D(\phi A)=\rr_{D'}(\phi'A)$
for all $A$; both division rings are generated by the images of $R$, so the criterion following
\cref{lem:comparison} gives exactly one ring isomorphism $f\colon D\to D'$ with $f\circ\phi=\phi'$,
also across universes. As (i) and (ii) use of $G$ only \cref{prop:rfrs-majorant}, they hold for
every group all of whose finitely generated subgroups are RFRS.

(iii) The group ring $E[G]$ is a crossed product with $\iota(a)=a1_G$, the units $u_g=g$, $\tau=1$
and the ordinary coefficients, so $\phi(u_t)^j=\phi(t^j)$ for $j\in\Z$ and its Hughes-free pairs in
the sense of \cref{def:hughes} and in the crossed-product reading coincide. The augmentation
$\varepsilon\colon E[G]\to E$ gives the Sylvester matrix rank $A\mapsto\rr_E(\varepsilon A)$, so (i) in the universe $\max(u,v)$ of
$E[G]$ gives a Hughes-free pair there. The comparisons are those of (ii), the last being the first
for the Sylvester matrix rank $A\mapsto t(\push fA)$.
\end{proof}

\paragraph{Maximal and greatest ranks.}
Let $G$ be RFRS, $R=E*G$, $(D,\phi)$ a Hughes-free pair for $R$ with $D$ in any universe and $s$ a
Sylvester matrix rank on $R$. Then $s$ is maximal if and only if it is greatest, if and only if
$s(A)=\rr_D(\phi A)$ for all $m,n\in\N$ and $A\in\Mat mnR$, if and only if $s$ is locally cyclically
invariant in the sense of $(I_*)$: $s\le d_\phi$ and $d_\phi$ is greatest by \cref{thm:rfrs}(ii),
$d_\phi$ is locally cyclically invariant by \cref{lem:rfrs-chain}(iii) and \cref{prop:hughes}(i),
and a locally cyclically invariant $s$ equals $d_\phi$ by \cref{prop:hughes}(v). With all division
rings in the universe of $R$, the following are equivalent for RFRS $G$: $R$ has a Sylvester matrix
rank; $R$ has a Hughes-free pair; $R$ has an injective ring homomorphism to a division ring; $R$ has
a ring homomorphism to a division ring, by \cref{thm:rfrs}(i), as each further condition forgets
data and the row rank pulls back along ring homomorphisms.

\paragraph{Finite comparisons.}
Let $G$ be RFRS, $E$ a division ring and $(D,\phi)$ a Hughes-free pair for $E[G]$, with $G$, $E$ and
$D$ in arbitrary universes, and $\varepsilon\colon E[G]\to E$ the augmentation. For every finite
group $Q$ in any universe with a homomorphism $\pi\colon G\to Q$ and every nonempty finite $G$-set $X$
in any universe, the Sylvester matrix ranks $A\mapsto\regr Q{\push\pi A}$, $A\mapsto\rr_E(\varepsilon
A)$ and $A\mapsto\rx XA$ on $E[G]$ (\cref{sec:defs}) are at most $\rr_D(\phi A)$ for all $m,n\in\N$ and
$A\in\Mat mn{E[G]}$, with equality for $e\in\Mat nn{E[G]}$ with $e^2=e$, by the first bound and the
idempotent clause of \cref{thm:rfrs}(iii). For a field $k$ and $E=k$, $\augr k(B)$ is
the row rank of $\aug B$, so $\augr k(B)\le\rr_D(\phi B)$ for all $m,n\in\N$ and
$B\in\Mat mn{k[G]}$.

\paragraph{Finitely generated groups and cofinal families.}
Let $G$ be a finitely generated RFRS group, $l$ a filter on a set $J$ and $(Q_j,\pi_j)_{j\in J}$ a finite
quotient family of $G$ such that for every normal subgroup $N$ of finite index in $G$ with $G/N$
solvable, $\ker\pi_j\le N$ for $l$-almost every $j$. Then the family is growing along $l$. Hence, if $l$ is
proper and $R=E*G$ is a crossed product with $E$ and $R$ in the universe of $G$, then for every
Sylvester matrix rank $s$ on $R$, every Hughes-free pair $(D,\phi)$ for $R$ with $D$ in that universe,
all $m,n\in\N$ and $A\in\Mat mnR$, $s(\Tx{\pi_j}A)/\card{Q_j}\tendsto l\rr_D(\phi A)$ and
$s(\Tx{\pi_j}A)/\card{Q_j}\le\rr_D(\phi A)$ for every $j$. To see the growth, fix a nontrivial
finitely generated $H\le G$ and $a\in\N$, take a chain $(K_i)$ for $G$ and $i$, $\lambda$, $d$, $\chi$
from \cref{lem:rfrs-chain}(ii), let $N=\max(1,a)$, and let $L$ be the kernel, normal of finite index, of the action of $G$ on
$X_{\abs dN}$ above $G/K_i$ for characters spanning those of $K_i$. By \eqref{eq:R} with $a=1$,
$[K_k,K_k]\le K_{k+1}$ for every $k$, so $G/K_i$ is solvable; $L\le K_i$ as $L$ fixes the coset $K_i$,
and $K_i$ acts by commuting translations in the second coordinate, so $[K_i,K_i]\le L$ and $G/L$ is
solvable. An element $h\in H\cap L$ fixes every point, so $h\in K_i(\abs dN)$ and $\abs dN\mid
\lambda(h)=d\,\chi(h)$: the surjection $h\mapsto\chi(h)\bmod N$ of $H$ onto $\Z/N$ vanishes on
$H\cap L$. For $l$-almost every $j$, $\ker\pi_j\le L$, so this surjection factors
through a surjection $\ab{\pi_j(H)}\to\Z/N$ and $\card{\ab{\pi_j(H)}}\ge N\ge a$. The convergence is then
\cref{thm:A}(i), and the bound is the twist bound of \cref{thm:rfrs}(ii) for the left action on
$Q_j$ through $\pi_j$.

Chen proves that for a finite connected CW complex with virtually RFRS fundamental group $\Gamma$
and a field $F$ the normalized homology dimensions of the finite covers, with coefficients in nonzero
finite-dimensional local systems over $F$, converge to the $L^2$-Betti numbers over $F$ uniformly in
the local system as the subgroups of finite index run by reverse inclusion \cite[Corollary~A.1,
p.~20]{Chen26}, and remarks that for RFRS $\Gamma$ chains cofinal among the normal subgroups with
finite solvable quotient suffice, or cofinal in the pro-$p$ topology when the witnessing RFRS chain
has indices powers of $p$ \cite[Remark~A.2, p.~21]{Chen26}.

\section{Greatestness for \texorpdfstring{$p$}{p}-group approximations}\label{sec:greatest}


In this section $p$ is a prime. A square matrix over a ring with rows and columns $\{0,\dots,N-1\}$ is
\emph{upper unitriangular} if its diagonal entries are $1$ and its entries below the diagonal vanish.

\begin{proposition}\label{prop:p-group}
Let $E$ be a division ring with $\chr E=p$ and $G$ a group, with all objects below in arbitrary
universes.
\begin{enumerate}[label=(\roman*)]
\item If $R=E*G$ is a crossed product and $X$ a nonempty finite $G$-set such that the image of $G$ in
the permutation group of $X$ is a $p$-group, then $s(A)\le s(\Tx XA)/\card X$ for every Sylvester
matrix rank $s$ on $R$, all $m,n\in\N$ and $A\in\Mat mnR$.
\item If $Q$ is a finite $p$-group and $\pi\colon G\to Q$ a homomorphism, then
$s(A)\le s(\Tx\pi A)/\card Q$ for every Sylvester matrix rank $s$ on $E[G]$, all $m,n\in\N$ and
$A\in\Mat mn{E[G]}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $K$ be the image of $G$ in the permutation group of $X$, $N=\card X$ and
$P(\sigma)_{x,y}=\ind{\sigma y=x}$ for $\sigma\in K$. By induction on $N$, every monoid homomorphism
$P$ from $K$ to the square matrices over $\Z/p$ on a set $\iota$ with $N$ elements admits
$Z\in(\Z/p)^{\iota\times\{0,\dots,N-1\}}$ and $W\in(\Z/p)^{\{0,\dots,N-1\}\times\iota}$ with
$WP(\sigma)Z$ upper unitriangular for every $\sigma\in K$: for $N\ge1$ the image of $K$ in the
finite general linear group is a finite $p$-group, by Cauchy's theorem, so, counting orbits modulo
$p$, it fixes some $v\ne0$,
and replacing a column $r$ with $v_r\ne0$ of the identity matrix by $v$ conjugates $P$ to the form
$\left(\begin{smallmatrix}1&*\\0&P'\end{smallmatrix}\right)$ with $P'$ on $\iota\setminus\{r\}$.
As $p\cdot1=0$ in $R$ there is a ring homomorphism $c\colon\Z/p\to R$ with central values; for
$\iota=X$ let $\hat W$ and $\hat Z$ have the entries $\ind{i=i'}\,c(W_{lx})$ at $((l,i),(i',x))$ and
$\ind{j=j'}\,c(Z_{yl'})$ at $((j',y),(l',j))$. As
$(\Tx XA)_{(i,x),(j,y)}=\sum_{gy=x}A_g(i,j)u_g$, with $P_g$ for $P$ of the image of $g$,
\[
(\hat W\,\Tx XA\,\hat Z)_{(l,i),(l',j)}=\sum_g c\bigl((WP_gZ)_{ll'}\bigr)A_g(i,j)u_g ,
\]
a block upper triangular matrix with $N$ diagonal blocks $A$, so the triangular law of
\cref{def:sylvester}, by induction on the number of blocks, and the product laws give
$\card X\,s(A)\le s(\hat W\,\Tx XA\,\hat Z)\le s(\Tx XA)$, and $\card X>0$.

(ii) The same argument runs for $E[G]$ with $u_g=g$ and the $G$-set $Q$ with $gx=\pi(g)x$, for which
$\Tx\pi A=\Tx QA$, with the $p$-group $Q$ acting on itself by left translation in place of $K$.
\end{proof}

For a field $k$ of characteristic $p$, a normal subgroup $\Lambda$ of $p$-power index in a group
$\Gamma$ and a $k[\Gamma]$-module $M$, Bergeron, Linnell, Lück and Sauer record the inequality
$\dim_k(k\otimes_{k[\Lambda]}M)\le[\Gamma:\Lambda]\dim_k(k\otimes_{k[\Gamma]}M)$
\cite[Lemma~4.1, pp.~9--10]{BLLS14}, and, for a finitely generated group $\Gamma$, identify the limit
of the normalized dimensions of a finitely presented module along the towers $\Gamma_i\Gamma^{p^i}$
attached to descending normal chains with torsion-free nilpotent quotients and trivial intersection
\cite[Proposition~4.5, pp.~11--12; Lemma~4.7, p.~12]{BLLS14}.

\begin{proof}[Proof of \cref{thm:B}]
(i) Let $s$ be a Sylvester matrix rank on $R$ and $A\in\Mat mnR$. By \cref{thm:A}(i),
$s(\Tx{\pi_i}A)/\card{Q_i}\tendsto l\rr_D(\phi A)$. For $l$-almost every $i$ the group $\pi_i(G)$ is a
$p$-group, hence so is its image under left translation, the image of $G$ in the permutation group
of $Q_i$, and \cref{prop:p-group}(i) gives $s(A)\le s(\Tx{\pi_i}A)/\card{Q_i}$. As $l$ is proper,
$s(A)\le\rr_D(\phi A)$. The second inequality is the first for the Sylvester matrix rank
$A\mapsto\rr_L(\theta A)$ (proof of \cref{thm:rfrs}(i)).

(ii) First let $Q_i$ be a $p$-group for $l$-almost every $i$. The same argument with \cref{thm:A}(ii)
and \cref{prop:p-group}(ii), for these $i$, gives both inequalities. In general, the family
$(\pi_i(G),\pi_i)_{i\in I}$, with each $\pi_i$ corestricted to its image, is a finite quotient family
growing along $l$, since every $\pi_i(H)$ is unchanged, and its targets are eventually $p$-groups;
the conclusions of (ii) do not involve the family. For a normal subgroup $N$ of finite index,
$A\mapsto\regr{G/N}{\push{q_N}A}$ is a Sylvester matrix rank on $E[G]$ (\cref{sec:defs}), so the first
inequality bounds it by $\rr_D(\phi A)$. For $e\in\Mat nn{E[G]}$ with $e^2=e$ the complement argument
in the proof of \cref{thm:rfrs}(ii), applied to $s$ and to $A\mapsto\rr_D(\phi A)$, gives
$s(e)=\rr_D(\phi e)$.
\end{proof}

\paragraph{Stable inner rank.} Let $R$ be a ring, $s$ a Sylvester matrix rank on $R$ and
$A\in\Mat mnR$. If $A\oplus I_k=UV$ with $U\in\Mat{m+k}dR$ and $V\in\Mat d{n+k}R$, then
$s(A)+k\le d$: the direct sum and product laws give $s(A)+k=s(UV)\le s(U)$, and $s(U)\le d$ as $U$
has $d$ columns. Hence $s(A)$ is at most the infimum of $d-k$ over all such factorizations, the
\emph{stable inner rank} of $A$.
Henneke and L\'opez-\'Alvarez prove that for $G$ free-by-$\Z$ every crossed product $E*G$ is a
pseudo-Sylvester domain whose universal division ring of fractions is the universal localization at
the stably full matrices \cite[Theorem~B, p.~3]{HL22}, and S\'anchez-Peralta proves that for
torsion-free virtually free-by-cyclic 3-manifold groups every crossed product $E*G$ is a
pseudo-Sylvester domain whose universal division ring of fractions is Hughes-free
\cite[Theorem~1.6, p.~5]{SP26}; for a pseudo-Sylvester domain this division ring is the universal
localization at the stably full matrices \cite[Proposition~1.16, pp.~9--10]{HL22}. By Cohn, if a
ring has a homomorphism to a division ring that preserves the stable inner rank, the division
subring generated by the image is a universal division ring of the ring \cite[Theorem~7.5.18\,(d),
p.~452; p.~421]{Cohn06}.

For a field $F$, a residually (locally indicable and amenable) group $G$ and a finitely presented
$F[G]$-module $M$, Fisher and Hughes show that the dimension of $D_{FG}\otimes_{F[G]}M$ over the
Hughes-free division ring $D_{FG}$ is the infimum of $\dim_F(F\otimes_{F[H]}M)/[G:H]$ over all
subgroups $H$ of finite index, normal or not \cite[Lemma~A.5, pp.~38--39]{HMV26}.

\paragraph{Idempotents in the crossed case.}
Under the hypotheses of \cref{thm:B}(i), $s(e)=\rr_D(\phi e)$ for every Sylvester matrix rank $s$ on
$R$, every $n\in\N$ and every $e\in\Mat nnR$ with $e^2=e$, by the complement argument in the proof of
\cref{thm:rfrs}(ii), which needs only the first inequality of \cref{thm:B}(i).

\section{Families, examples and consequences for homology}\label{sec:families}


In this section, unless another universe is named, $G$, the index set and the groups $Q_i$ of every finite
quotient family $(Q_i,\pi_i)_{i\in I}$ of $G$, the division ring $E$ and the division ring $D$ of every
Hughes-free pair lie in one universe, and $q_N\colon G\to G/N$ is the quotient map
of a normal subgroup $N$ of finite index.

If a finite quotient family $(Q_i,\pi_i)_{i\in I}$ of $G$ is growing along a filter $l$, then for
every $g\in G$, eventually along $l$, $\pi_i(g)=1$ if and only if $g=1$, since for $g\ne1$
\eqref{eq:G} gives $\card{\ab{\pi_i\langle g\rangle}}>1$ eventually.

In positive characteristic, limits depending on the chain are reported by Claude over every field of
characteristic $p$, for a finitely generated free group and two residual chains whose indices are
powers of $p$ \cite[Theorem~1.2, p.~1]{Cla26}, by Brende and Claude Opus~5.5 over $\mathbb F_3$
\cite[Theorem~A, p.~3]{BC26} and by Naik over $\mathbb F_2$ with a gap of at least $2^{-36}$
\cite[Theorem~B, p.~5]{Naik26}. Ganz constructs a finitely presented residually $p$ group $\Gamma$ and
one sequence of matrices over $\mathbb F_p[\Gamma]$ such that every point of $[0,1]^{\N}$ is the
sequence of their normalized nullity limits along some residual normal $p$-chain
\cite[Theorem~C, p.~3]{Ganz26}, and Li gives chain-dependent mod $p$ homology growth
\cite[Theorem~1.1, p.~2]{Li26}.

\begin{corollary}\label{cor:nested}
Let $(U_j)_{j\in\N}$, $(V_j)_{j\in\N}$ be sequences of normal subgroups of finite index with
$U_{j'}\le U_j$ for $j\le j'$ and $V_j\le U_j$, let $A\in\Mat mn{E[G]}$, and let $a\ne b$ be reals
with $\regr{G/U_j}{\push{q_{U_j}}A}\to a$ and $\regr{G/V_j}{\push{q_{V_j}}A}\to b$. Then some
nontrivial finitely generated $H\le G$ and $C\in\N$ satisfy $\card{\ab{(HU_j/U_j)}}\le C$ for all $j$.
\end{corollary}

\begin{proof}
If the conclusion fails, then for every nontrivial finitely generated $H$ the orders
$\card{\ab{(HU_j/U_j)}}$, nondecreasing in $j$ as the $U_j$ decrease, are
unbounded, hence tend to $\infty$, and so do the $\card{\ab{(HV_j/V_j)}}\ge\card{\ab{(HU_j/U_j)}}$.
Then \cref{cor:regular}, applied to both sequences along the cofinite filter, gives one limit, so
$a=b$.
\end{proof}

A group is RALI if it has a normal RALI-chain, a descending sequence of normal subgroups with trivial
intersection and amenable, locally indicable quotients \cite[Definition~4.6, p.~26]{AL26}; RALIRF, respectively RALIRF$_p$, asks for a descending normal chain with trivial
intersection and amenable, locally indicable, residually finite, respectively residually $p$-finite,
quotients. For a free $G$-CW-complex of finite type over a field $F$, Avramidi and Lück give an upper
bound on the division-ring Betti number by the infimum of normalized Betti numbers of finite regular
covers for residually finite RALI groups with simply connected complex, realizing normal residual
chains for countable RALIRF groups and normal $p$-chains for countable RALIRF$_p$ groups, and
convergence on every normal residual chain for amenable locally indicable residually finite groups
\cite[Theorem~4.18\,(i)--(iv), pp.~31--32]{AL26}.

\paragraph{Nullity and homology.} For $M\in E^{\iota\times\kappa}$ over a division ring $E$ let
$\rho(M)\colon E^\kappa\to E^\iota$ be the right $E$-linear map $v\mapsto Mv$, with dimensions of
right vector spaces written $\dim^{\mathrm r}$. Let $(Q_i,\pi_i)_{i\in I}$ be growing along a proper filter $l$,
$(D,\phi)$ a Hughes-free pair for $E[G]$ with $D$ in the universe of $G$, $A\in\Mat mn{E[G]}$,
$B\in\Mat ns{E[G]}$ with $AB=0$, $M_i=\regarr{Q_i}{\push{\pi_i}A}$ and
$M'_i=\regarr{Q_i}{\push{\pi_i}B}$. Then along $l$
\[
\frac{\dim^{\mathrm r}\ker\rho(M_i)}{\card{Q_i}}\to n-\rr_D(\phi A),\qquad
\frac{\dim^{\mathrm r}\bigl(\ker\rho(M_i)/\im\rho(M'_i)\bigr)}{\card{Q_i}}\to
n-\rr_D(\phi A)-\rr_D(\phi B),
\]
the first without $B$. Indeed, let $M^\circ$ be the transpose of $M$ over the opposite ring. A rank factorization $M=ST$, $US=TV=I_r$, $r=\rr_E(M)$, gives
$M^\circ=T^\circ S^\circ$ and $V^\circ M^\circ U^\circ=I_r$, so $\rr_{E^{\mathrm{op}}}(M^\circ)=r$; as
$Mv$ corresponds to the row vector $v^\circ M^\circ$, $\dim^{\mathrm r}\im\rho(M)=\rr_E(M)$, and
rank--nullity gives the kernel and, when $MM'=0$, the quotient. Regular arrays multiply, so $M_iM'_i=0$, and
$\rr_E(M_i)=\card{Q_i}\regr{Q_i}{\push{\pi_i}A}$ and \cref{cor:regular} give the limits. In the row
convention of \cite{JZ19,JS26} the array $L_i$ with rows $(a,x)$, columns $(b,y)$ and entries
$(\push{\pi_i}A)_{ab}(x^{-1}y)$ is $M_i$ with both group indices inverted, so
$\dim_E\{wL_i:w\in E^{\{0,\dots,m-1\}\times Q_i}\}/\card{Q_i}\to\rr_D(\phi A)$.

For the nonempty actions of \cref{thm:C} over a proper filter the two limits hold with
$\Mx{X_i}A,\Mx{X_i}B$, divisor $\card{X_i}$ and $D$ in any universe, with errors uniform for fixed
shapes and finite supports as in \cref{thm:C}(ii); the normalized dimensions are $n-\rx{X_i}A$ and
$n-\rx{X_i}A-\rx{X_i}B$, since the permutation arrays multiply. If $\phi\colon E[G]\to D$ is a ring
homomorphism to a division ring with $t(C)\le\rr_D(\phi C)$ for every Sylvester matrix rank $t$ on
$E[G]$ and every matrix $C$, with $G$, $E$ and $D$ in arbitrary universes, then for every nonempty
finite $G$-set $X$ in any universe these normalized dimensions for $X$ are at least $n-\rr_D(\phi A)$
and $n-\rr_D(\phi A)-\rr_D(\phi B)$, by the hypothesis for the rank $M\mapsto\rx XM$. The hypothesis holds for every Hughes-free pair under the
hypotheses of \cref{thm:B}(ii), by that theorem, and when $G$ is RFRS, by \cref{thm:rfrs}(iii).

For a subgroup $S$ of a topological group let $\bar S$ be its
closure and $S^\natural=\bar S/\overline{[\bar S,\bar S]}$.

\begin{proposition}\label{prop:detect}
Let $(Q_i,\pi_i)_{i\in I}$ be a finite quotient family of a group $G$ and $l$ a proper filter such
that for every $j$, eventually $\ker\pi_i\le\ker\pi_j$.
\begin{enumerate}[label=(\roman*)]
\item For $H\le G$, $\card{\ab{\pi_i(H)}}\tendsto l\infty$ if and only if $S^\natural$ is infinite
for the diagonal image $S$ of $H$ in $\prod_iQ_i$ with discrete factors. If this holds for all
nontrivial finitely generated $H$, the family is growing along $l$ and the conclusions of
\cref{cor:regular} hold for $G$ and every $E$.
\item If $G=K$ is a compact topological group, the kernels are open and $\bigcap_i\ker\pi_i=1$, then
for $H\le K$, $\card{\ab{\pi_i(H)}}\tendsto l\infty$ if and only if $H^\natural$ is infinite; if this
holds for all nontrivial finitely generated $H$, the conclusions of \cref{cor:regular} hold for $K$ and
every $E$.
\item If moreover every nontrivial finitely generated $S\le K$ has a continuous surjective homomorphism from $\bar
S$ onto an infinite abelian Hausdorff topological group, then for every injective homomorphism
$f\colon\Gamma\to K$ from a group $\Gamma$ in the universe of $K$ the family $(Q_i,\pi_i\circ f)$ is
growing along $l$ and the conclusions of \cref{cor:regular} hold for $\Gamma$, this family and every $E$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $p_i\colon X\to P_i$ be surjections onto finite groups from a topological group with closed
kernels such that, for every $x\in X$, $y_i\tendsto lx$ whenever $p_i(y_i)=p_i(x)$ for all $i$. Each
$p_i^{-1}[P_i,P_i]$ is closed and contains $[X,X]$, so $\ab{P_i}$ is a quotient of
$X/\overline{[X,X]}$. For $x\notin\overline{[X,X]}$, choosing $y_i\in[X,X]$ in the fibre of $p_i(x)$
where $p_i(x)\in[P_i,P_i]=p_i([X,X])$ and $y_i=x$ elsewhere gives $y_i\tendsto lx$, so eventually
$y_i\notin\overline{[X,X]}$ and $p_i(x)\notin[P_i,P_i]$; applied to the $x_a^{-1}x_b$, $a\ne b$, for
representatives $x_1,\dots,x_n$ of $n$ classes of $X/\overline{[X,X]}$, their images in $\ab{P_i}$
are eventually distinct. For (i) take $X=\bar S$ with the coordinates onto $P_i=\pi_i(H)$, surjective by density; a point of $\bar S$ agrees with
an element of $S$ at any two coordinates, so refinement gives convergence along $l$. For (ii) take $X=\bar H$
and $p_i=\pi_i$ onto $P_i=\pi_i(H)$, whose fibres are open; the diagonal map of $K$, a continuous injection from a compact to a
Hausdorff space, is an embedding. For (iii) apply (ii) to $f(H)$, since the surjection
kills $\overline{[\bar S,\bar S]}$.
\end{proof}

For a prime $p$, a topological group $F$ has the \emph{unique $p$-lifting property} if every $x\ne1$
has $q(x)\ne1$ for a homomorphism $q$ with open kernel to a finite $p$-group in the universe of $F$,
and for some set $X$ in the universe of $F$ some $b\colon X\to F$ with $b\to1$ along the cofinite
filter has the property: for every finite $p$-group $P$ in the universe of $F$, each $a\colon X\to P$ equal to $1$ off a finite set is $q\circ b$ for exactly one homomorphism
$q\colon F\to P$ with open kernel.

For a finitely generated free pro-$p$ group and a map of free modules over its completed group
algebra over $\mathbb F_p$, the normalized kernel dimensions along chains of open normal subgroups
with trivial intersection converge, independently of the chain \cite[Corollary~2.2, p.~3]{JZ17}, to
an integer \cite[Theorem~2.3, p.~4]{JZ17}. Jaikin-Zapirain and Souza prove the formula of
\cite[Conjecture~2\,(3)]{JS26} over $\mathbb F_p$ for finitely generated subgroups of free-by-$\Z_p$
pro-$p$ groups and the chains induced by descending open normal subgroups with trivial intersection
\cite[Theorem~8.1, p.~496]{JS26}.

\begin{corollary}\label{cor:free-prop}
In \cref{prop:detect}(ii) let $p$ be a prime, $q\colon K\to T$ a continuous homomorphism to a
torsion-free abelian Hausdorff topological group whose kernel has the unique $p$-lifting property,
and $f\colon\Gamma\to K$ an injective homomorphism from a group $\Gamma$ in the universe of $K$. Then
$\card{\ab{\pi_i(f(H))}}\tendsto l\infty$ for every nontrivial $H\le\Gamma$, and the conclusions of
\cref{cor:regular} hold for $\Gamma$, $(Q_i,\pi_i\circ f)$ and every $E$.
\end{corollary}

\begin{proof}
By \cref{prop:detect}(ii) it suffices to show that $L^\natural$ is infinite for $L=f(H)\ne1$; suppose
it is finite of order $n$. As $\ker q$ is closed, $q(\bar L)$ is a finite
quotient of $L^\natural$ in the torsion-free $T$, hence trivial, and $\bar L\le F=\ker q$. By the unique
$p$-lifting property (lift the values on $b$ and use uniqueness), every homomorphism with open kernel
from $F$ to a finite $p$-group lifts through every surjection of finite $p$-groups. Choose $q'\colon F\to P$ with open kernel to a finite $p$-group, nontrivial on $\bar L$, a
surjection $f_0$ of $S=q'(\bar L)$ onto $\Z/p$, representatives $r_y$ of the cosets $y\in P/S$ with
$r_S=1$, and let $t\colon F\to W_{\Z/p}$, for $W_A=A^{P/S}\rtimes P$, be $q'$ followed by the induced
homomorphism $a\mapsto((f_0(r_y^{-1}ar_{a^{-1}y}))_{y\in P/S},a)$. A lift $\tilde t\colon F\to
W_{\Z/p^n}$ of $t$ through reduction modulo $p$ gives at the coordinate of the coset $S$ a homomorphism
$\bar L\to\Z/p^n$ with open kernel whose reduction modulo $p$ is the surjection $f_0\circ q'|_{\bar L}$,
hence surjective, and $L^\natural$ maps onto a group of order $p^n>n$, a contradiction.
\end{proof}

\section{Matrix models and change of coefficients}\label{sec:models}\label{sec:ascent}


Let $G$ be a group, $k$ a field, $\rk_k$ the rank of matrices over $k$, $\aug(x)=\sum_gx(g)$ the augmentation of
$k[G]$ and $\augr k(A)=\rk_k(\aug A)$.

\begin{definition}\label{def:models}
Let $d\in\N$, $\sigma\colon G\to\Mat ddk$, $\phi\colon k[G]\to D$ a ring homomorphism to a division
ring and $A\in\Mat mn{k[G]}$. The \emph{model array} $\Mod\sigma A$ over $k$ and the \emph{twisted
model array} $\Tw\phi\sigma A$ over $D$ have rows $\{0,\dots,m-1\}\times\{0,\dots,d-1\}$, columns
$\{0,\dots,n-1\}\times\{0,\dots,d-1\}$ and entries
\[
\Mod\sigma A_{(a,x),(b,y)}=\sum_gA_{ab}(g)\,\sigma(g)_{xy},\qquad
\Tw\phi\sigma A_{(a,x),(b,y)}=\sum_g\phi\bigl((A_{ab}(g)\,\sigma(g)_{xy})\,g\bigr).
\]
A \emph{matrix model} of $G$ over $k$ consists of a set $I$, an ultrafilter $\omega$ on $I$,
$d\colon I\to\N$ and maps $\sigma_i\colon G\to\Mat{d_i}{d_i}k$ with
\begin{equation*}\label{eq:M}
d_i>0,\quad\sigma_i(1)=I_{d_i}\quad(i\in I),\qquad
\frac{\rk_k(\sigma_i(gh)-\sigma_i(g)\sigma_i(h))}{d_i}\tendsto{\omega}0\quad(g,h\in G).\tag{M}
\end{equation*}
Put $\Mod iA=\Mod{\sigma_i}A$ and $\Tw\phi iA=\Tw\phi{\sigma_i}A$.
\end{definition}

\begin{definition}\label{def:dominates}
For a function $f$ on all matrices over $k[G]$, $\Dom kf$ is the assertion: for every matrix model
$(I,\omega,d,\sigma)$ of $G$ over $k$ with $I$ in the universe of $G$, all $m,n\in\N$, every
$A\in\Mat mn{k[G]}$ and every $L\in\R$, if $\rk_k\Mod iA/d_i\tendsto\omega L$ then $L\le f(A)$.
\end{definition}

\begin{proof}[Proof of \cref{thm:D}(i)]
Fix a ring homomorphism $\phi\colon k[G]\to D$ to a division ring and a matrix model
$(I,\omega,d,\sigma)$ of $G$ over $k$. For $z\in k[G]$ let
$B_i(z)\in\Mat{d_i}{d_i}{k[G]}$ have entries $B_i(z)_{xy}=\sum_g(z(g)\,\sigma_i(g)_{xy})\,g$, and for
$A\in\Mat mn{k[G]}$ let $B_i(A)$ have rows $(a,x)$, columns $(b,y)$ and entries $B_i(A_{ab})_{xy}$.
Let $\Ult\omega X$ be the rank ultraproduct of \cref{lem:ultraproduct}(ii) over $D$ with
$Q_i=X_i=\{0,\dots,d_i-1\}$, $p$ its Sylvester matrix rank and $[y_i]$ the class of $(y_i)_{i\in I}$, and
put $\Phi(z)=[\phi B_i(z)]$. Then:
(a) $\aug B_i(A)=\Mod iA$ and $\phi B_i(A)=\Tw\phi iA$ entrywise;
(b) $\Phi\colon k[G]\to\Ult\omega X$ is a ring homomorphism;
(c) $\rr_D\Tw\phi iA/d_i\tendsto\omega p(\Phi A)$ for all $m,n\in\N$ and $A\in\Mat mn{k[G]}$, and
$r(A)=p(\Phi A)$ is a Sylvester matrix rank on $k[G]$.

For (a), $B_i$ is additive and $\aug$ maps $B_i(cg)_{xy}=(c\,\sigma_i(g)_{xy})\,g$ to
$c\,\sigma_i(g)_{xy}$. For (b), $\Phi$ is additive and unital as $\sigma_i(1)=I_{d_i}$, and for
monomials $ag,bh$, with $\Delta_i=\sigma_i(gh)-\sigma_i(g)\sigma_i(h)$ and the ring homomorphism
$\iota(c)=\phi(c\cdot1)$, the defect
\[
\phi B_i(ag\cdot bh)-\phi B_i(ag)\,\phi B_i(bh)=\bigl(\phi(ab\,gh)\,I_{d_i}\bigr)\,\iota(\Delta_i)
\]
has row rank at most $\rk_k\Delta_i$, so the classes coincide by \eqref{eq:M} and
\cref{lem:ultraproduct}(ii). Item (c) follows from (a) and \cref{lem:ultraproduct}(ii), induced ranks
being Sylvester matrix ranks (\cref{sec:descent}), and for $D=k$ and $\phi=\aug$, where
$\Tw\aug iA=\Mod iA$ by (a), it gives a Sylvester matrix rank $r$ on $k[G]$ with
$\rk_k\Mod iA/d_i\tendsto\omega r(A)$ for all $A$.
\end{proof}

\begin{proof}[Proof of \cref{thm:D}(ii)]
Let $\Phi$, $p$ and $r$ be as in the proof of (i), $H\le G$ finitely generated, $\psi\colon H\to\Z$
surjective, $C,b,T,A,e,f$ as in \cref{def:cyclic}, $i\in I$, and $A^\sigma_g$ the matrix over $k$ with
rows $(a,x)$, columns $(a',y)$ and entries $A_g(a,a')\,\sigma_i(g)_{xy}$. By (a), after
$((a,c),x)$ is rearranged as $((a,x),c)$, and likewise for columns, $\Tw\phi i{\cyc A\psi b}$ is
$(A^\sigma)^\sharp$ of \cref{prop:hughes}(i), and $\Tw\phi i{\sgs TA}=\phi(\sgs T{A^\sigma})$; as row rank is
invariant under these bijections, that item gives
\[
\rr_D\Tw\phi i{\cyc A\psi b}=\card C\,\rr_D\Tw\phi i{\sgs TA}\qquad(i\in I).
\]
Dividing by $d_i$, (c) gives $r(\cyc A\psi b)=\card C\,r(\sgs TA)$: the rank induced by $\Phi$ is
cyclically invariant along every such $\psi$. Apply \cref{thm:common} to $\Phi$ with the faithful rank
$p$ (\cref{lem:ultraproduct}(ii)) and to $\phi$ with $\rr_D$: by local indicability each nontrivial
finitely generated $H\le G$ maps onto $\Z$, and both induced ranks are cyclically invariant along this
map, by the above and \cref{prop:hughes}(i). Hence $p(\Phi A)=\rr_D(\phi A)$ for all $A$, and (c) gives
the assertion.
\end{proof}

\begin{proof}[Proof of \cref{thm:D}(iii)]
Suppose $\augr k(B)\le\rr_D(\phi B)$ for all matrices $B$, and let $(I,\omega,d,\sigma)$ be a matrix
model and $\rk_k\Mod iA/d_i\tendsto\omega L$. The hypothesis for $B_i(A)$ of the proof of (i),
relabelled by finite ordinals, and (a) give $\rk_k\Mod iA\le\rr_D\Tw\phi iA$ for every $i$.
Dividing by $d_i$, \cref{thm:D}(ii) gives $L\le\rr_D(\phi A)$. Conversely, the model on $I=G$ with
the principal ultrafilter at $1$, $d_i=1$ and $\sigma_i\equiv I_1$ has $\Mod iA=\aug A$ up to
relabelling, so $\Dom kf$ for $f(A)=\rr_D(\phi A)$ gives $\augr k(A)\le\rr_D(\phi A)$.
\end{proof}

For locally indicable $G$, a Hughes-free $\phi\colon k[G]\to D$, $d>0$ and $\sigma\colon G\to\Mat ddk$
with $\sigma(1)=I_d$ and $\sigma(gh)=\sigma(g)\sigma(h)$ for all $g,h$, the constant model on a
one-point set has vanishing defects, so \cref{thm:D}(ii) and the pointwise bound in the proof of
\cref{thm:D}(iii) give, for all $m,n\in\N$ and $A\in\Mat mn{k[G]}$, $\rr_D\Tw\phi\sigma A=d\,\rr_D(\phi A)$,
and $\rk_k\Mod\sigma A\le d\,\rr_D(\phi A)$ if $\augr k(B)\le\rr_D(\phi B)$ for every matrix $B$ over
$k[G]$.
For locally indicable $G$ and $\sigma\colon G\to\mathrm{GL}_d(\C)$, Kielak and Sun extend the tensor
of $\sigma$ with the natural map to the Linnell skew field to a homomorphism from that skew field to its
$d$ by $d$ matrix ring and obtain the factor $d$ for twisted $L^2$-Betti numbers
\cite[Theorems~4.3--4.4, pp.~26--27]{KS24}; Boschheidgen and Jaikin-Zapirain prove it, for sofic $G$,
for the von Neumann rank of twisted matrices over $\C[G]$ \cite[Conjecture~2 and Theorem~1.1]{BJ24}.

If $p$, $l$, $(Q_i,\pi_i)_{i\in I}$, $G$ and the Hughes-free pair $(D,\phi)$ for $k[G]$ are as in
\cref{thm:B}(ii) with $E=k$ a field and $Q_i$ a $p$-group for $l$-almost every $i$, and
$(J,\omega,d,\sigma)$ is a matrix model of $G$ over $k$ with $J$ in any universe, then the rank $r$ of
the proof of \cref{thm:D}(i), with $\rk_k\Mod jA/d_j\tendsto\omega r(A)$ for all $A$, satisfies
$r(A)\le\rr_D(\phi A)$ for all $m,n\in\N$ and $A\in\Mat mn{k[G]}$, by \cref{thm:B}(ii) applied to $r$.
In every characteristic the same holds for RFRS groups. Let $G$ be RFRS and $\phi\colon k[G]\to D$
Hughes-free, with $G$, $k$ and $D$ in arbitrary universes. Then $\augr k(B)\le\rr_D(\phi B)$ for every
matrix $B$ over $k[G]$ (\cref{sec:rfrs}), and for all $m,n\in\N$, $A\in\Mat mn{k[G]}$, every matrix
model $(I,\omega,d,\sigma)$ of $G$ over $k$ with $I$ in any universe and every $L\in\R$ with
$\rk_k\Mod iA/d_i\tendsto\omega L$, $L\le\rr_D(\phi A)$, so $\Dom kf$ holds for $f(A)=\rr_D(\phi A)$:
$L$ is the value at $A$ of the rank of the proof of \cref{thm:D}(i), which \cref{thm:rfrs}(iii) bounds
by $\rr_D\circ\phi$.


\paragraph{Consequences.} Let $i\colon E\to F$ and $i_*$ be as in \cref{cor:coefficient-change}. If
$E=k$ and $F=K$ are fields, $G$ is locally indicable, $\phi\colon k[G]\to D$ and
$\psi\colon K[G]\to L$ are Hughes-free and $(I,\omega,d,\sigma)$ is a matrix model of $G$ over $K$,
then $\rr_L\bigl(\Tw\psi j{i_*A}\bigr)/d_j\tendsto\omega\rr_D(\phi A)$ for all $m,n\in\N$ and
$A\in\Mat mn{k[G]}$, by \cref{cor:coefficient-change} and \cref{thm:D}(ii) for $\psi$. If
$(Q_j,\pi_j)_{j\in I}$ is a finite quotient family of $G$ growing along a proper filter $l$ on $I$,
with $G,E,F,I$ and the $Q_j$ in one universe, then for all $m,n\in\N$ and $A\in\Mat mn{E[G]}$ there
is $r\in\N$ with $\regr{Q_j}{\push{\pi_j}A}\tendsto lr$ and
$\regr{Q_j}{\push{\pi_j}{(i_*A)}}\tendsto lr$: \cref{cor:regular} over $E$ and over $F$ gives local
indicability and Hughes-free pairs whose ranks are these limits, and they agree by
\cref{cor:coefficient-change}. For such a family and a subfield $k\subseteq\C$,
$\regr{Q_j}{\push{\pi_j}A}\tendsto l\tauk k(A)$ for $A$ over $k[G]$ if $G$ lies in the smallest
universe, and in general for $A$ over the lift $k'$ of $k$ to the universe of $G$, with $\tauk k$
evaluated through $k'\cong k$, by \cref{cor:regular}, \cref{prop:analytic}(ii) and
\cref{cor:coefficient-change}.

For the finite actions of \cref{thm:C} along a proper filter the same holds with $r_{X_j}$ in both
coefficient rings, by \cref{thm:C} twice and \cref{cor:coefficient-change}, with the limit $\tauk k$
for $k\subseteq\C$ by \cref{prop:analytic}(ii) and the same universe convention.

\begin{proposition}\label{prop:ascent}
Let $k\to K$ be a homomorphism of fields, $G$ a locally indicable group, and $\phi\colon k[G]\to D$,
$\psi\colon K[G]\to F$ Hughes-free. If $\augr k(B)\le\rr_D(\phi B)$ for all $m',n'\in\N$ and
$B\in\Mat{m'}{n'}{k[G]}$, then $\augr K(A)\le\rr_F(\psi A)$ for all $m,n\in\N$ and
$A\in\Mat mn{K[G]}$.
\end{proposition}

\begin{proof}
Step 1 (finite compressions). Let $\omega$ be an ultrafilter on the pairs $i=(S,j)$, $S\subseteq
K^\times$ finite, $j\in\N$, containing all sets $\{(S,j):S\supseteq S_0,\ j\ge j_0\}$. The $k$-spans
$V_n$ of $\{\prod_{c\in S}c^{e_c}:0\le e_c<n\}$ have $0<\dim V_n\le n^{\card S}$ ($n>0$) and
$V_n+SV_n\subseteq V_{n+1}$, so by the box estimate in the proof of \cref{lem:windows} some $n>0$
has $d_i=\dim V_{n+1}\le(1+\delta)\dim V_n$, $\delta=1/(j+1)$. Let $u\colon k^{d_i}\cong V_{n+1}$ be
$k$-linear, let $v\colon K\to k^{d_i}$ be obtained by extending $u^{-1}$ from $V_{n+1}$ to $K$ as a
$k$-linear map, so that $vu=\mathrm{id}$, and let $s_i(a)$ be the matrix of $v(a\,u(\cdot))$. Then
$s_i$ is additive, $s_i(1)=I_{d_i}$, and for $b\in S$, $s_i(ab)-s_i(a)s_i(b)$ vanishes on
$v(V_n)\cong V_n$, as $uv$ fixes $x,bx$ for $x\in V_n$, so
$\rk_k(s_i(ab)-s_i(a)s_i(b))/d_i\le1-\dim V_n/d_i\le\delta/(1+\delta)$.
For $b=0$ the defect vanishes by additivity, and for $b\ne0$ the sets $S$ eventually contain $b$ along
$\omega$; so the normalized defect tends to $0$ along $\omega$ at all $a,b$.

Step 2 (induced ranks). Let $\theta\colon k[G]\to D_\theta$ be a ring homomorphism to a division ring,
$\beta_i(x)\in\Mat{d_i}{d_i}{k[G]}$ the matrix with entries $\sum_gs_i(x(g))_{yz}\,g$ for $x\in K[G]$,
and $\Theta(x)$ the class of $(\theta\beta_i(x))_i$ in the rank ultraproduct $\Ult\omega X$ of
\cref{lem:ultraproduct}(ii) with $F_i=D_\theta$ and $Q_i=X_i=\{0,\dots,d_i-1\}$. Since
$\beta_i(ag)\beta_i(bh)=s_i(a)s_i(b)\,gh$, the $i$-th representative of the multiplicative defect of
$\Theta$ at $ag,bh$ is the image under $\theta$ of $(s_i(ab)-s_i(a)s_i(b))\,gh$, of row rank at most
$\rk_k(s_i(ab)-s_i(a)s_i(b))$; so, as in (b) and (c) of the proof of \cref{thm:D}(i) with Step 1 in
place of \eqref{eq:M}, $\Theta$ is a ring homomorphism and the rank $p$ of $\Ult\omega X$ pulls back to
a Sylvester matrix rank $r_\theta$ on $K[G]$ with
\[
r_\theta(A)=p(\Theta A)=\lim_\omega\rr_{D_\theta}\bigl(\theta A^{(i)}\bigr)/d_i,\qquad
A^{(i)}_{(\mu,y),(\nu,z)}=\beta_i(A_{\mu\nu})_{yz}.
\]

Step 3 ($r_{\aug}=\augr K$). As $\aug\beta_i(ag)=s_i(a)=\aug\beta_i(a\cdot1)$, $\Theta(x)=\Theta(\aug(x)\cdot1)$
for $\theta=\aug$, so $r_{\aug}(A)=r(\aug A)$ for a Sylvester matrix rank $r$ on the field $K$. Factor
$M=\aug A$ as $M=BC$ with $B'B=I_\rho=CC'$, $\rho=\rk_KM$; then
$r(M)\le r(B)\le r(I_\rho)=\rho=r(B'MC')\le r(M)$.

Step 4 (the division side). Applying the hypothesis to the $A^{(i)}$ and passing to the limit gives
$r_{\aug}\le r_\phi$, as $\rr_k(\aug B)=\augr k(B)$. For $H$, $\chi$ and $C,b,T,A$ as in
\cref{def:cyclic}, $(\sgs TA)^{(i)}=\sgs T{A'}$ for $A'_g=[s_i(A_g(\mu,\nu))_{yz}]$ over $k$, and
$(\cyc A\chi b)^{(i)}$ is the cyclic expansion of $A'$ up to exchanging coordinates, so
\cref{prop:hughes}(i) for $\phi$ and $\psi$ gives \eqref{eq:I} for $r_\phi$ and $\rr_F\circ\psi$ along
every surjection $\chi$, which exists by local indicability. Both ambient ranks are faithful
(\cref{lem:ultraproduct}(ii) and elimination), so \cref{thm:common} gives $r_\phi=\rr_F\circ\psi$, and
$\augr K(A)=r_{\aug}(A)\le r_\phi(A)=\rr_F(\psi A)$.
\end{proof}

For a ring $R'$ and a
right amenable normal extension $S'$ of $R'$ preserving a Sylvester matrix rank function, Jiang and Li
obtain its extension to $S'$ as the limit of $\mathrm{rk}_W(A)/\dim W$ over the finitely generated
free $R'$-submodules $W$ of a finite approximation system \cite[Theorem~1.1, p.~3]{JL21}; for a field
extension $F_1/F_0$ and an $F_0$-algebra $R'$, $F_1\otimes_{F_0}R'$ is such an extension of $R'$,
preserving every Sylvester matrix rank function \cite[Example~5.5 and Section~9, p.~32]{JL21}.

\paragraph{Complex augmentation (step of the proof of \cref{thm:E}).} If $\augr k\le\tauk k$ on all
matrices over $k[G]$ for a subfield $k\subseteq\C$, then $G$ is locally indicable (\cref{sec:analytic}),
\cref{prop:analytic}(ii) gives Hughes-free $\phi,\psi$ on $k[G],\C[G]$ with $\tauk k=\rr\circ\phi$ and
$\vnr G=\rr\circ\psi$, \cref{prop:ascent} for $k\to\C$ gives $\augr\C\le\vnr G$ over $\C[G]$, and the
implication of \cref{thm:D}(iii), which holds with $D$ in any universe, gives $\Dom\C{\vnr G}$.

\section{Von Neumann ranks and quotient comparison}\label{sec:analytic}\label{sec:quotients}


\begin{definition}\label{def:vn}
For finite sets $\iota,\kappa$ and $A\in\C[G]^{\iota\times\kappa}$ let
$(\conv Ax)_{i,s}=\sum_{j\in\kappa}\sum_{h\in G}A_{ij}(h)\,x_{j,h^{-1}s}$ for $x\in\ltwo{\kappa\times
G}$, let $\proj A$ project $\ltwo{\iota\times G}$ orthogonally onto the closure of
$\conv A\ltwo{\kappa\times G}$, and let $\delta_{i,s}$ be the coordinate vectors. The \emph{von
Neumann rank} is $\vnr G(A)=\sum_{i\in\iota}\nrm{\proj A\delta_{i,1}}^2$. For a subfield
$k\subseteq\C$ and $A$ over $k[G]$, $\tauk k(A)=\tauk{k,G}(A)$ is $\vnr G(A)$ with $A$ read over
$\C$.
\end{definition}

For finite $\kappa$ and a subspace $V\subseteq\ltwo{\kappa\times G}$ let
$\dim_GV=\sum_{j\in\kappa}\nrm{P\delta_{j,1}}^2$, with $P$ the projection onto $\overline V$, so
$\vnr G(A)=\dim_G(\im\conv A)$; for $h\in G$ let $(\varrho_hv)_{j,s}=v_{j,sh}$.

\begin{lemma}\label{lem:analytic-facts}
Let $G$ be a group and $\iota,\kappa,\nu$ finite sets.
\begin{enumerate}[label=(\roman*)]
\item\label{facts:conv} For $A\in\C[G]^{\iota\times\kappa}$, $\conv A$ is bounded,
$\conv A\varrho_h=\varrho_h\conv A$ for $h\in G$, and $\conv{AB}=\conv A\conv B$ for
$B\in\C[G]^{\kappa\times\nu}$.
\item\label{facts:nullity} If $T\colon\ltwo{\kappa\times G}\to\ltwo{\iota\times G}$ is a bounded
linear operator commuting with every $\varrho_h$, then $\dim_G(\im T)+\dim_G(\ker T)=\card\kappa$;
in particular $\vnr G(A)+\dim_G(\ker\conv A)=n$ for $A\in\Mat mn{\C[G]}$.
\item\label{facts:sylvester} $\vnr G$ is a Sylvester matrix rank on $\C[G]$, and so is $\tauk{k,G}$
on $k[G]$ for every subfield $k\subseteq\C$.
\item\label{facts:reindex} If $e\colon\iota'\to\iota$, $f\colon\kappa'\to\kappa$ are bijections,
$M\in\C[G]^{\iota\times\kappa}$ and $M'_{p,q}=M_{e(p),f(q)}$, then $\vnr G(M')=\vnr G(M)$.
\item\label{facts:injective} If $q\colon F\to G$ is an injective homomorphism and
$A\in\Mat mn{\C[F]}$, then $\vnr G(\push qA)=\vnr F(A)$.
\item\label{facts:unitary} If $\pi\colon G\to\mathrm{GL}_d(\C)$ is a homomorphism with unitary
values, $M\in\C[G]^{\iota\times\kappa}$ and $M^\pi$ is the matrix with entries
$M^\pi_{(i,\alpha),(j,\beta)}=\sum_gM_{ij}(g)\,\pi(g)_{\alpha\beta}\,g$, $\alpha,\beta<d$, then
$\vnr G(M^\pi)=d\,\vnr G(M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts \ref{facts:conv}, \ref{facts:nullity}, \ref{facts:sylvester} and \ref{facts:injective} are
(a), (b), (e) and (f) of \cite[Lemma~2.6]{li2026maximal}, with $T=\conv A$ in \ref{facts:nullity}. In \ref{facts:reindex}, $\conv{M'}$ is $\conv M$
composed with the unitary coordinate permutations of $e$ and $f$, the first carrying
$\delta_{p,1}$ to $\delta_{e(p),1}$. For \ref{facts:unitary}, multiplying
the fibre at $x$ by $\pi(x)$, that is
$(Wy)_{(i,\alpha),x}=\sum_\gamma\pi(x)_{\alpha\gamma}y_{(i,\gamma),x}$, is unitary and satisfies
$\conv{M^\pi}W=W\conv{M\oplus\dots\oplus M}$ ($d$ summands) because $\pi(g)\pi(g^{-1}x)=\pi(x)$;
it fixes every $\delta_{(i,\alpha),1}$ because $\pi(1)=I_d$, so $\vnr G(M^\pi)$ is the rank of the
$d$-fold block sum, $d\,\vnr G(M)$ by \ref{facts:sylvester}.
\end{proof}

Lück proves the analogue of \cref{lem:analytic-facts}\ref{facts:unitary} for $L^2$-Betti
numbers of finite based free chain complexes twisted by finite-dimensional unitary representations
\cite[Theorem~4.1\,(2), p.~12]{Lue18}.

\paragraph{Indicability test (step of the proof of \cref{thm:E}).}
If $k\subseteq\C$ is a subfield and $\augr k(A)\le\tauk k(A)$ for all $m,n\in\N$ and
$A\in\Mat mn{k[G]}$, then $G$ is locally indicable.
If $1\ne H\le G$, generated by $g_0,\dots,g_{s-1}$, did not map onto $\Z$, then $\ab H$ would be
finite of order $N$, and for $q\colon F\to G$ sending free generators $x_i$ to $g_i$, $g_i^N=q(c_i)$
with $c_i\in[F,F]$. The Fox expansions $w_i-1=\sum_jC_{ij}(x_j-1)$ of $w_i=x_i^Nc_i^{-1}$ give
$M=(\push q{C_{ij}})\in\Mat ss{k[G]}$ and $V=(g_j-1)_j$ with $MV=0$ and $\aug M=NI_s$, so
$s=\augr k(M)\le\vnr G(M)$. But $\conv V\delta_{0,1}\ne0$ lies in $\ker\conv M$
(\cref{lem:analytic-facts}\ref{facts:conv}), whose projection commutes with every $\varrho_h$ and so
does not kill every $\delta_{j,1}$; thus $\dim_G(\ker\conv M)>0$ and $\vnr G(M)<s$ by
\cref{lem:analytic-facts}\ref{facts:nullity}, a contradiction.

\begin{proposition}\label{prop:analytic}
Let $G$ be a group in a universe $u$ and $k\subseteq\C$ a subfield; $m,n$ range over $\N$.
\begin{enumerate}[label=(\roman*)]
\item For every subgroup $H\le G$ and homomorphism $\chi\colon H\to\Z$, $\vnr G$ on $\C[G]$ and
$\tauk{k,G}$ on $k[G]$ are cyclically invariant along $\chi$.
\item If $G$ is locally indicable, there are a division ring $D$ in the universe $u+1$ and a
Hughes-free $\psi\colon\C[G]\to D$ with $\vnr G(A)=\rr_D(\psi A)$ for all $A\in\Mat mn{\C[G]}$,
and a division ring $D'$ in the universe $u+1$ and a Hughes-free $\psi'\colon k[G]\to D'$ with
$\tauk k(A)=\rr_{D'}(\psi'A)$ for all $A\in\Mat mn{k[G]}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For a finite group $C$ of order $d$, $b\colon\Z\to C$ and a bijection $\theta$ from
$\{0,\dots,d-1\}$ onto $C$, the permutation matrices
$\pi(h)_{\alpha\gamma}=\ind{b(\chi h)\theta(\gamma)=\theta(\alpha)}$ form a unitary representation of
$H$, and up to reindexing $\cyc A\chi b$ and $\sgs TA$ are the push-forwards along $H\le G$ of
$(\sum_{g\in T}A_gg)^\pi$ and $\sum_{g\in T}A_gg$. So \cref{lem:analytic-facts}\ref{facts:reindex},
\ref{facts:injective}, \ref{facts:unitary} give \eqref{eq:I} for $\vnr G$, and for $\tauk{k,G}$
after the inclusion $k\to\C$.

(ii) By local indicability, \cref{lem:analytic-facts}\ref{facts:sylvester} and (i), $\vnr G$ and
$\tauk{k,G}$ are locally cyclically invariant Sylvester matrix ranks; apply \cref{prop:hughes}(iv) with $E=\C$ and
$E=k$, whose universe is the smallest.
\end{proof}

\begin{proof}[Proof of \cref{cor:rfrs-vn}]
By \cref{lem:rfrs-chain}(iii) and \cref{prop:analytic}(ii), $\tauk k=\rr_{D'}\circ\psi'$ for a
Hughes-free $\psi'\colon k[G]\to D'$, so \cref{thm:rfrs}(iii) gives $s(A)\le\tauk{k,G}(A)$ for every
Sylvester matrix rank $s$ on $k[G]$; for $f\colon G\to Q$ the pullback $A\mapsto\tauk{k,Q}(\push fA)$
of the Sylvester matrix rank $\tauk{k,Q}$ (\cref{lem:analytic-facts}\ref{facts:sylvester}) is such an $s$.
\end{proof}

Since a greatest Sylvester matrix rank is maximal, \cref{cor:rfrs-vn} shows that $\tauk{k,H}$ is
maximal for every RFRS group $H$ and every subfield $k\subseteq\C$; \cite[Theorem~A]{li2026maximal}
proves this maximality for a class containing all virtually locally indicable groups. Hence, if
$q\colon\Gamma\to Q$ is a homomorphism with $q(\Gamma)$ RFRS, in particular if $Q$ is RFRS (\cref{lem:rfrs-chain}(i)), then
$\tauk{\C,q(\Gamma)}$ is maximal, and for every family $(\sigma_i)$ as in \cref{cor:quotient-filters}
for $q$ with $\rk_\C(\sigma_i(g)-I_{d_i})/d_i\tendsto l0$ for every $g\in\ker q$,
$\rk_\C\Mod iA/d_i\tendsto l\vnr Q(\push qA)$ for all $m,n\in\N$ and $A\in\Mat mn{\C[\Gamma]}$. This
condition concerns the image $q(\Gamma)$, whereas \cref{cor:rfrs-vn} concerns the source.


\begin{definition}\label{def:tests}
For $d\ge1$ and permutations $\sigma,\tau$ of $\{0,\dots,d-1\}$ let
$\dH(\sigma,\tau)=\card{\{x:\sigma(x)\ne\tau(x)\}}/d$. A group $Q$ satisfies \eqref{eq:S}, respectively
\eqref{eq:U}, if for every finite $S\subseteq Q$ and every real $\varepsilon>0$ there are $d>0$ in $\N$
and a map on all of $Q$ as follows.

\textup{(S)} \emph{Sofic test.} A map $\sigma\colon Q\to\Perm\{0,\dots,d-1\}$ with
\begin{equation*}\label{eq:S}\tag{S}
\begin{aligned}
\dH(\sigma(gh),\sigma(g)\sigma(h))&\le\varepsilon&\qquad&(g,h\in S),\\
\dH(\sigma(g),1)&\ge1-\varepsilon&&(1\ne g\in S).
\end{aligned}
\end{equation*}

\textup{(U)} \emph{Unitary test.} A map $u\colon Q\to\Mat dd\C$ with $u(g)$ unitary for every
$g\in Q$, $u(1)=I_d$ and
\begin{equation*}\label{eq:U}\tag{U}
\begin{aligned}
\rk_\C(u(gh)-u(g)u(h))&\le\varepsilon d&\qquad&(g,h\in S),\\
\abs{\tr u(g)}&\le\varepsilon d&&(1\ne g\in S).
\end{aligned}
\end{equation*}
\end{definition}

Let $P$ project a Hilbert space orthogonally onto a
closed subspace $K$. For all vectors $e$ and $y\in K$, since
$\ip{Pe}y=\ip ey$,
\begin{equation*}
2\operatorname{Re}\ip ey-\nrm y^2=\nrm{Pe}^2-\nrm{Pe-y}^2\le\nrm{Pe}^2 ,
\end{equation*}
where inner products are conjugate-linear in the first variable. We
write $[m]=\{0,\dots,m-1\}$ and $\sigma(x)=\sum_gx(g)\sigma(g)$ for $x\in\C[G]$ and
$\sigma\colon G\to\Mat dd\C$, so that $\Mod\sigma A$ has the blocks $\sigma(A_{ab})$; for a
homomorphism $q\colon G\to Q$ and $y\in\C[G]^m$ let $\hat y\in\ltwo{[m]\times Q}$ have entries
$\hat y_{a,s}=(q_*y_a)(s)$.

\begin{proposition}\label{prop:unitary-lower}
Let $q\colon G\to Q$ be a surjective homomorphism of groups and let $(I,\omega,d,\sigma)$ be a matrix
model of $G$ over $\C$ such that every $\sigma_i(g)$ is unitary and
$\tr\sigma_i(g)/d_i\tendsto\omega\ind{q(g)=1}$ for every $g\in G$.
Then there is a Sylvester matrix rank $r$ on $\C[G]$ such that for all $m,n\in\N$ and
$A\in\Mat mn{\C[G]}$
\[
\vnr Q(\push qA)\le r(A)\qquad\text{and}\qquad\rk_\C\Mod iA/d_i\tendsto\omega r(A).
\]
\end{proposition}

\begin{proof}
The rank $r$ of the proof of \cref{thm:D}(i) for $D=\C$ and $\phi=\aug$ satisfies the second
assertion.

\emph{Traces.} If $\nrm X\le C$, then $\abs{\tr X}\le C\rk X$ (take the trace over an orthonormal basis
of the image), so $\abs{\tr U-\tr V}\le2\rk(U-V)$ for unitary $U,V$. For $g,u\in G$ and $t=g^{-1}u$,
$\sigma_i(g)^*\sigma_i(u)-\sigma_i(t)=\sigma_i(g)^*(\sigma_i(gt)-\sigma_i(g)\sigma_i(t))$ has rank
$o(d_i)$ by \eqref{eq:M}. So $\tr(\sigma_i(g)^*\sigma_i(u))/d_i\tendsto\omega\ind{q(g)=q(u)}$, and by
sesquilinearity, with $x\delta_a$ the column with $x\in\C[G]$ at $a$ and zeros elsewhere,
$\tr(\sigma_i(x)^*\sigma_i(y_a))/d_i\tendsto\omega\ip{\widehat{x\delta_a}}{\hat y}$ for
$y\in\C[G]^m$. Taking $x=1$, and $x=y_a$ summed over $a$,
\begin{equation*}
\tr\sigma_i(y_a)/d_i\tendsto\omega\ip{\delta_{a,1}}{\hat y},\qquad
\textstyle\sum_a\tr(\sigma_i(y_a)^*\sigma_i(y_a))/d_i\tendsto\omega\nrm{\hat y}^2 .
\end{equation*}

\emph{Trace and rank.} For square complex $X$,
$2\operatorname{Re}\tr X-\operatorname{Re}\tr(X^*X)\le\rk X$: apply the opening inequality with
$K=\im X$, $e=e_a$, $y=Xe_a$ and sum over $a$, using $\sum_a\nrm{Pe_a}^2=\tr P=\rk X$. For $C\in\Mat mm{\C[G]}$ with columns
$c_b$, $\tr\Mod iC=\sum_a\tr\sigma_i(C_{aa})$ and
$\tr(\Mod iC^*\Mod iC)=\sum_{a,b}\tr(\sigma_i(C_{ab})^*\sigma_i(C_{ab}))$, so $X=\Mod iC$, divided
by $d_i$, gives in the limit with $y=c_b$
\begin{equation*}
\textstyle\sum_{b\in[m]}\bigl(2\operatorname{Re}\ip{\delta_{b,1}}{\hat c_b}-\nrm{\hat c_b}^2\bigr)\le r(C).
\end{equation*}

\emph{Projected columns.} These are the projected columns of
\cite[\S10, proof of Theorem~C]{li2026maximal}, where the models are exact homomorphisms. Let $A\in\Mat mn{\C[G]}$, $\varepsilon>0$, $\delta=\varepsilon/(m+1)$, and let $P$
project $\ltwo{[m]\times Q}$ onto the closure of the range of $\conv{\push qA}$. For each $j\in[m]$
choose a finitely supported column $x_j\in\C[Q]^n$ with
$\nrm{P\delta_{j,1}-\conv{\push qA}x_j}^2<\delta$, by density of finitely supported vectors. Lifting the coefficients of the $x_j$ through the surjection $q$ gives
$B\in\Mat nm{\C[G]}$ with columns $b_j$, $\push q{b_j}=x_j$, and the columns $c_j=Ab_j$ of $AB$ have $\hat c_j=\conv{\push qA}x_j$. The opening identity with $e=\delta_{j,1}$ and $y=\hat c_j$, summed over $j$, gives
$\sum_j\bigl(2\operatorname{Re}\ip{\delta_{j,1}}{\hat c_j}-\nrm{\hat c_j}^2\bigr)\ge
\sum_j\nrm{P\delta_{j,1}}^2-m\delta=\vnr Q(\push qA)-m\delta$. With the last display for $C=AB$ and
the Sylvester axiom $r(AB)\le r(A)$,
\[
\vnr Q(\push qA)-\varepsilon<\vnr Q(\push qA)-m\delta\le r(AB)\le r(A),
\]
and $\varepsilon>0$ is arbitrary.
\end{proof}

\begin{proof}[Proof of \cref{thm:E}]
Let $\augr k\le\tauk{k,G}$ on all matrices over $k[G]$. Then $G$ is locally indicable
(\cref{sec:analytic}), $\augr\C\le\vnr G$ and $\Dom\C{\vnr G}$ hold (\cref{sec:ascent}), and
$\Dom k{\tauk k}$ holds by \cref{thm:D}(iii) for $\psi'$ of \cref{prop:analytic}(ii). We prove
$\tauk{k,Q}(\push qA)\le\tauk{k,G}(A)$ for every surjection $q\colon G\to Q$ onto a group
satisfying \eqref{eq:S} or \eqref{eq:U}, and apply it to $q\colon G\to G/N$. Coefficient
inclusion commutes with $q_*$, so $\tauk{k,Q}(\push qA)=\vnr Q(\push q{A_\C})$ with $A_\C$ the matrix
$A$ over $\C$.

\emph{\eqref{eq:S} implies \eqref{eq:U}.} Apply \eqref{eq:S} to $S\cup\{1\}$ and
$\varepsilon/2$ and set $\sigma(1)=1$, which by the test at $(1,1)$ moves every defect by at most
$\varepsilon/2$. The permutation matrices $u(g)$ of the $\sigma(g)$ are unitary, $u(1)=I_d$, the
difference of two of them has rank at most the number of points where they differ, and $\tr u(g)$, the
number of fixed points of $\sigma(g)$, is at most $\varepsilon d/2$ for $1\ne g\in S$.

\emph{Case \eqref{eq:U}.} For $i=(S,j)$, $S\subseteq G$ finite, $j\in\N$, let $\sigma_i=u_i\circ q$
with $u_i$ a map as in \eqref{eq:U} for $q(S)$ and $1/(j+1)$, and $\omega$ an ultrafilter
refining the tails of the componentwise order; fixed $g,h$ eventually lie in $S$, and
$\sigma_i(g)=I$ if $q(g)=1$, so \cref{prop:unitary-lower}, with an index set in the universe of $G$,
and $\Dom\C{\vnr G}$ give $\vnr Q(\push q{A_\C})\le r(A_\C)=\lim_\omega\rk_\C\Mod i{A_\C}/d_i\le\vnr G(A_\C)=\tauk k(A)$.
\end{proof}

A group $L$ is \emph{amenable} if for all finite $S\subseteq L$ and $\eta>0$ a nonempty finite
$F\subseteq L$ has $\card{sF\mathbin{\triangle}F}\le\eta\card F$ for all $s\in S$.

\begin{corollary}\label{cor:quotient-filters}
Let $G$ be a group, $q\colon G\to Q$ a homomorphism, $l$ a filter on a set $I$, $d\colon I\to\N$ and
$\sigma_i\colon G\to\Mat{d_i}{d_i}\C$ with $d_i>0$, $\sigma_i(1)=I_{d_i}$, every $\sigma_i(g)$
unitary, $\rk_\C(\sigma_i(gh)-\sigma_i(g)\sigma_i(h))/d_i\tendsto l0$ for all $g,h$, and
$\tr\sigma_i(g)/d_i\tendsto l\ind{q(g)=1}$ for all $g$. Let $A\in\Mat mn{\C[G]}$. Every real
$a<\vnr Q(\push qA)$ satisfies $a<\rk_\C\Mod iA/d_i$ eventually along $l$. If moreover
$\rk_\C(\sigma_i(g)-I_{d_i})/d_i\tendsto l0$ for every $g\in\ker q$, and $q(G)$ is amenable or
$\tauk{\C,q(G)}$ is maximal, then $\rk_\C\Mod iA/d_i\tendsto l\vnr Q(\push qA)$.
\end{corollary}

\begin{proof}
Along every ultrafilter $\omega\le l$, \cref{prop:unitary-lower} applies to the corestriction
$q'\colon G\to q(G)$, and $\vnr{q(G)}(\push{q'}A)=\vnr Q(\push qA)$ by
\cref{lem:analytic-facts}\ref{facts:injective}; an ultrafilter containing the $i$ with
$\rk_\C\Mod iA/d_i\le a$ would give $\vnr Q(\push qA)\le a$. For convergence, the rank $r$ of
\cref{prop:unitary-lower} vanishes at $g-1$ for $g\in\ker q$, whose model array is $\sigma_i(g)-I$,
so it descends to a rank on $\C[q(G)]$ dominating $\vnr{q(G)}$, equal to it by maximality, which
amenability gives by \cite[Lemma~3.1\,(b), (c)]{li2026maximal} for the trivial subgroup. This
identifies the limit along every ultrafilter refining $l$, hence along $l$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Does every crossed product $E*G$ of a division ring $E$ by a group $G$ admitting a finite
quotient family that is growing along a proper filter have a Sylvester matrix rank? By
\cref{thm:A}(i) such a rank gives a Hughes-free division ring, the conclusion of
\cite[Conjecture~1\,(A), p.~2]{JZ21} for such $G$. The question concerns crossed products only: a
group ring $E[G]$ with $E$ in the universe of $G$ has the augmentation rank, and \cref{cor:regular}(ii)
gives its Hughes-free pair. Yin states that a nonzero ring $R$ has a Sylvester matrix rank if and only
if it satisfies the rank condition, that is, $I_a=UV$ with $U\in\Mat abR$ and $V\in\Mat baR$ forces
$b\ge a$ \cite[lines~15--24]{Yin662}. For RFRS $G$, \cref{thm:rfrs}(i) shows without a family that
$E*G$ has a Sylvester matrix rank if and only if it has a Hughes-free pair.
\item Let $G$ be a group and $k\subseteq\C$ a subfield with $\augr k(A)\le\tauk k(A)$ for all
matrices $A$ over $k[G]$. Does $\tauk{k,G/N}(\push qA)\le\tauk{k,G}(A)$ hold for every normal
subgroup $N\le G$, with $q\colon G\to G/N$ the quotient map, and every matrix $A$ over $k[G]$,
without assuming that $G/N$ satisfies \eqref{eq:S} or \eqref{eq:U} as in \cref{thm:E}? This is
\cite[Conjecture~3, p.~18]{JZ21}. For RFRS $G$ the answer is affirmative by \cref{cor:rfrs-vn},
without the hypothesis on $\augr k$, and the inequality holds with $\push fA$ and $\tauk{k,Q}$ for
every homomorphism $f\colon G\to Q$.
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\clearpage
\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. A path such as \texttt{B0205/Statements/Main.lean} denotes the file
\path{batches/B0205/B0205/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the
tag \texttt{B0205}, and the names in it are relative to the namespace \texttt{B0205}. A path such as
\texttt{B0194/Statements/Main.lean} denotes the file \path{batches/B0194/B0194/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0194}, and the names in it are relative to the namespace \texttt{B0194}; batch
\texttt{B0205} contains an unchanged copy of the files of \texttt{B0194} that it uses. A path such as
\texttt{B0220/Statements/Main.lean} denotes the file \path{batches/B0220/B0220/Statements/Main.lean}
of \cite{clarelab2027math} at commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}}, and the names in it
are relative to the namespace \texttt{B0220}; batch \texttt{B0220} contains unchanged copies of the
files of \texttt{B0205} and \texttt{B0194} that it uses, and paths beginning with \texttt{B0205/} or
\texttt{B0194/} always denote the files of the original batches. A path such
as \texttt{P0073/Theorems.lean} denotes the file \path{papers/P0073/lean/P0073/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0073}; this Lake
project requires Mathlib and batch \texttt{B0194} at commit \texttt{\StrLeft{\rev}{8}}. A path such
as \texttt{P0073Actions/Theorems.lean} denotes the file
\path{papers/P0073/lean-actions/P0073Actions/Theorems.lean} of \cite{li2026math}, and the names in
it are relative to the namespace \texttt{P0073Actions}; this Lake project requires Mathlib and batch
\texttt{B0205} at commit \texttt{\StrLeft{\revB}{8}}. A path such as
\texttt{P0073Rfrs/Theorems.lean} denotes the file
\path{papers/P0073/lean-rfrs/P0073Rfrs/Theorems.lean} of \cite{li2026math}, and the names in it are
relative to the namespace \texttt{P0073Rfrs}; this Lake project requires Mathlib and batch
\texttt{B0220} at commit \texttt{\StrLeft{\revC}{8}} only. Mathlib, at the commit \texttt{fc4f59e5}
with Lean~4 version~4.36.0, is the only dependency of the three batches.
The row for \cref{thm:A} lists the declarations for its three clauses. The declarations in the files of \texttt{P0073},
\texttt{P0073Actions} and \texttt{P0073Rfrs} are proved in the projects \texttt{papers/P0073/lean}
from \texttt{B0194}, \texttt{papers/P0073/lean-actions} from \texttt{B0205} and
\texttt{papers/P0073/lean-rfrs} from \texttt{B0220}, respectively; the rows naming these files are
the statements that each project proves.

In \cref{thm:D,thm:E} all groups, index sets and rings lie in one universe, and subfields of $\C$
are subsets of $\C$; the other statements name the universes that their declarations restrict. The
words ``in any universe'' mean that the declaration has a separate universe variable for that
object, and a ring constructed in a proof may lie in a larger universe than the data of the
statement. \Cref{thm:D}(ii) and the implication from augmentation domination in \cref{thm:D}(iii)
hold with $D$ in any universe. In \cref{thm:rfrs,cor:rfrs-vn} every object named with ``in any
universe'' or ``in arbitrary universes'' has its own universe variable in the paper declarations
\texttt{thm\_rfrs\_exists}, \texttt{thm\_rfrs\_crossed}, \texttt{thm\_rfrs\_groupRing} and
\texttt{cor\_rfrs\_vn}.

\input{leanmap}

\end{document}